\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Attainable lattices after a counterexample to the invariant subspace problem},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cKK}{\mathfrak{K}}
\newcommand{\Lat}{\operatorname{Lat}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\Wh}{\widehat{W}}
\newcommand{\gr}{\mathcal{G}}
\newcommand{\NF}{N_5}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Attainable lattices]{Attainable lattices after a counterexample to the invariant subspace problem}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
A lattice is attainable if it is isomorphic to the lattice $\Lat T$ of closed invariant subspaces of a bounded operator $T$
on a complex Hilbert space. If no operator on an infinite-dimensional separable Hilbert space is transitive, then every
finite attainable lattice is a finite product of finite chains. Using the construction of a recent preprint that produces a
transitive operator on $\ell^2$, we realize every finite product of chains with all gaps infinite-dimensional and the
pentagon with gap dimensions $(\infty,1,\infty)$. Every gap of a finite $\Lat T$ has dimension $1$ or $\infty$. A
one-dimensional gap splits every interval above and below it; on semimodular lattices the resulting admissible patterns are
generated by Day's doubling of convex sets, while a twisted doubling gives a fourteen-element counterexample. For a
countable well-founded poset $P$ and $\delta:P\to\{1,\infty\}$, the lattice of down-sets of $P$ is attained by a
quasinilpotent operator on $\ell^2$ with gap dimensions $\delta$ if and only if $\delta^{-1}(1)$ is a chain and either $P$
is infinite or $\delta^{-1}(\infty)\ne\emptyset$; the general well-founded case uses a unicellularity theorem of Aleman and
Bergman.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a bounded operator $T$ on a complex Hilbert space $\HH$, let $\Lat T$ be the lattice of closed $T$-invariant
subspaces, ordered by inclusion. A lattice is \emph{attainable} if it is isomorphic to $\Lat T$ for some $T$. The term is also
used for the lattices of invariant subspaces of operator algebras \cite{Hal71,Arv74,Fro92}; in that sense the attainable
complete distributive lattices on separable Hilbert space were characterized by Arveson \cite[Section~3.4]{Arv74}, see also
\cite{Fro92}. Which lattices are attainable by a single operator is an old question. Classical examples include the chain $\omega+1$ of a Donoghue weighted shift
\cite{Don57} and the chain $[0,1]$ of the Volterra operator. Radjavi and Rosenthal \cite{RR73} collect such examples in
their chapter ``Examples of invariant subspace lattices''. Rosenthal asked whether $L+1$ is attainable whenever $L$ is an attainable chain, and
Hou answered this affirmatively \cite{Hou85}. Barr\'ia and Davidson \cite{BD84} construct unicellular operators on
$\ell^p$ and $c_0$ whose lattices are ordinal sums $\alpha+X+\beta^*$, with $\alpha,\beta$ countable ordinals and $X$ any of
the few nests then known to be the lattice of a unicellular operator. According to the zbMATH review of \cite{BD84}, the construction gives, for every operator
$A$ on $\ell^p$ ($1\le p<\infty$) or $c_0$ such that $A$ and $A^*$ have cyclic vectors, an operator $B$ with
$\Lat B\cong\alpha+\Lat A+\beta^*$. An operator is \emph{transitive} if $\Lat T=\{0,\HH\}$.

\subsection*{Finite attainable lattices and transitive operators}
In finite dimensions the answer is classical \cite{BF67}: if $\Lat T$ is finite, then $T$ is cyclic and $\Lat T$ is a
finite product of finite chains, and every such product occurs (Proposition~\ref{prop:matrices}). In infinite
dimensions, consider a finite $\Lat T$ and a maximal chain $0=M_0\subset M_1\subset\dots\subset M_r=\HH$ in it. The
compression of $T$ to each gap $M_i\ominus M_{i-1}$ is transitive. A transitive operator on a space of finite dimension at
least two has an eigenvector, and a transitive operator acts on a separable space. Hence
(Proposition~\ref{prop:dichotomy}):

\begin{quote}
\emph{If no operator on an infinite-dimensional separable Hilbert space is transitive, then the finite attainable
lattices are exactly the finite products of finite chains, and they are attained only in finite dimensions.}
\end{quote}

The invariant subspace problem asks whether transitive operators on an infinite-dimensional separable Hilbert space
exist. On Banach spaces such operators were constructed by Enflo \cite{Enf87} and Read \cite{Rea84,Rea85}. A recent
preprint \cite{A5} constructs one on Hilbert space: a bounded operator on $\ell^2$ whose only closed invariant subspaces
are $\{0\}$ and $\ell^2$. Badea \cite{BadHex,Bad26} explains the construction and gives quasinilpotent and quasidiagonal
variants, and Chen, Cheng, Fang and Hou \cite{CCFH26} use the method of \cite{A5} to produce infinite-dimensional gaps in
the invariant subspace lattice of the Bergman shift. This paper asks which finite lattices, and which lattices of down-sets of countable posets, become attainable.

In preprints inspired by \cite{A5}, Liu and Guo \cite{LG26} have announced that every finite lattice with at least two
elements is isomorphic to $\Lat T$ for a quasinilpotent strict contraction $T$ on $\ell^2$ whose gaps are all
infinite-dimensional, and Liu, Guo and Deng \cite{LG26b} have announced that $\cO(Q)$ is attainable on $\ell^2$ with all
gaps infinite-dimensional for every countable poset $Q$, including every countable complete chain such as $\omega+1$, by
operators that are not quasinilpotent; we have not checked these proofs. Those constructions do not prescribe finite gap
dimensions, and in the countable case the operators are not quasinilpotent. Most of our results concern prescribed gap
dimensions and quasinilpotent realizations.

Our results concern Hilbert space, and our constructions use the operators of \cite{A5}, with additional upper bounds on
the parameters (see Section~\ref{sec:a5}).

\subsection*{Results}
Let $A$ denote the operator of \cite{A5} built under the bound (S). For $n\ge1$ let $J_n$ be the $n\times n$ nilpotent
Jordan block ($J_ne_1=0$, $J_ne_{k+1}=e_k$) and $\cJ_n(A)=A\otimes I+I\otimes J_n$ on $\HH\otimes\C^n$.

\begin{mainthm}[chains and products]\label{thmA}
For every $n\ge1$, $\Lat\cJ_n(A)$ is the $(n+1)$-element chain $\{\HH\otimes\spn(e_1,\dots,e_k):0\le k\le n\}$, all of
whose gaps are infinite-dimensional. If in addition $A$ is quasinilpotent, as (Q) ensures, then
$\Lat(A\otimes I+I\otimes N)=\{\HH\otimes V:V\in\Lat N\}$ for every cyclic matrix $N$. Hence every finite product of
finite chains is attainable on $\ell^2$ with all gaps infinite-dimensional.
\end{mainthm}

The second part follows from the first by spectral separation, and the lattice $2^2$ was attained earlier
\cite{Bad26}. Our proof of the first part uses persistent powers, a property used in addition to transitivity
(Question~\ref{q:persistent}).

The pentagon $\NF$ is the five-element lattice $\{0<a<b<1,\ 0<c<1\}$ with $c$ incomparable to $a$ and $b$. It is the
smallest non-modular lattice; $\NF$ and the diamond $M_3$ are the two five-element non-distributive lattices.

\begin{mainthm}[the pentagon]\label{thmC}
There is an operator $T$ on $\ell^2=\HH_0\oplus\C\oplus\HH_0$, written down explicitly in terms of $A$ and the data
of Lemma~\ref{lem:hotel} in Theorem~\ref{thm:pentagon}, with $\Lat T=\{0,\cA,\cB,\cC,\ell^2\}\cong\NF$, where
$\cA=\HH_0\oplus0\oplus0$, $\cB=\HH_0\oplus\C\oplus0$, and $\cC=\{(k,Gk):k\in\HH_0\oplus\C\}$ is the graph of a bounded
operator $G$ from the first two summands to the third (namely $G=U^*[A,\ x_1]$). The gaps along
$0\subset\cA\subset\cB\subset\ell^2$ have dimensions $(\infty,1,\infty)$, and along $0\subset\cC\subset\ell^2$ dimensions
$(\infty,\infty)$.
\end{mainthm}

\begin{mainthm}[constraints]\label{thmD}
Let $T$ act on any Hilbert space with $\Lat T=\{0,\cA,\cB,\cC,\HH\}\cong\NF$, $\cA\subset\cB$. Then $\cA$, $\cB^\perp$, $\cC$
and $\cC^\perp$ are infinite-dimensional, $\dim(\cB\ominus\cA)\in\{1,\infty\}$, the sums $\cA+\cC$ and $\cB+\cC$ are
dense and not closed, and $T|_{\cA}$ is a transitive operator on an infinite-dimensional separable space. In particular
$\NF$ is not the invariant subspace lattice of an operator on a finite-dimensional space.
\end{mainthm}

Theorem~\ref{thmD} explains why the pentagon could not be exhibited before \cite{A5}. To our knowledge,
Theorem~\ref{thmC} gives the first non-distributive finite lattice attained by a single operator on a Hilbert space, and
Theorem~\ref{thmA} the first finite chains with two or more infinite-dimensional gaps. On Banach spaces, a transitive
operator $R$ gives by elementary means the chains obtained by adding one-dimensional gaps as in
Remark~\ref{rem:mixed2} and, by spectral separation as in Remark~\ref{rem:noQ}, direct sums such as
$R\oplus(R+c)\oplus\dots\oplus(R+(k-1)c)$ with $|c|>2\|R\|$, whose lattice is $2^k$ (for $2^2$ on $\ell^1$ see
\cite{Bad26}). We are not aware of a Banach-space precedent for prescribed finite lattices of the kinds in
Theorems~\ref{thmA} and~\ref{thmC}, for instance a chain with two or more infinite-dimensional gaps, or $\NF$. Pentagon
\emph{subspace lattices}, that is, families $\{0,K,L,M,\HH\}$ of subspaces considered together with the algebra leaving
them invariant, have been studied for a long time, see \cite{LL97} and the references there. Here a single operator has
exactly these invariant subspaces.

Section~\ref{sec:mixed} realizes, with explicit gap dimensions, the lattices $\cO(P)$ of down-sets for the posets $P$ of
a class $\cKK$ (Definition~\ref{def:K}), for example $\cO(\{a<b,\ a<c\})=1\oplus2^2$, which is not a product of chains, with gap dimensions
$(1;1,\infty)$ and $(1;\infty,\infty)$, using Proposition~\ref{prop:disjoint}, which gives for instance $\Lat(A\oplus cA)=\Lat A\times\Lat(cA)$ for $0<c\ne1$ even
for quasinilpotent $A$. Several of these lattice types also follow from Theorem~\ref{thmA}, spectral separation and the
general Barr\'ia--Davidson construction quoted above (applied to $A\oplus\lambda$ it gives $1\oplus2^2$).
Section~\ref{sec:mixed} gives an elementary quasinilpotent construction with explicit gap dimensions and supplies the
equal-spectrum disjointness used again for the pentagon.

\subsection*{Gap dimensions}
Every gap of a finite $\Lat T$ is one-dimensional or infinite-dimensional (Lemma~\ref{lem:gaps}). For a finite poset $P$
the gaps of $\cO(P)$ are labelled by the elements of $P$, and in every realization the dimension of a gap depends only on
its label (Corollary~\ref{cor:nec}(e)).

\begin{mainthm}[distributive lattices]\label{thmDist}
Let $P$ be a finite poset and $\delta:P\to\{1,\infty\}$. The lattice $\cO(P)$ is isomorphic to $\Lat T$ for a
quasinilpotent operator $T$ on $\ell^2$ whose gaps with label $p$ have dimension $\delta(p)$ for all $p\in P$ if and only
if $\{p:\delta(p)=1\}$ is a chain and $\delta(p)=\infty$ for some $p$.
\end{mainthm}

In particular every finite chain whose gaps have dimensions $1$ or $\infty$, not all equal to $1$, is attainable on
$\ell^2$, for instance the four-element chain with gaps $(\infty,1,\infty)$. Without quasinilpotence the chain condition fails (see after
Theorem~\ref{thm:distributive}). Necessity follows from the next theorem, which concerns all finite lattices and all
operators, together with the fact that gap dimensions add up along maximal chains. If a gap $x'\ominus x$ of $\Lat T$ is one-dimensional, $T$
acts on it as a scalar, its \emph{eigenvalue}.

\begin{mainthm}[one-dimensional gaps]\label{thmNec}
Let $T\in B(\HH)$ with $\Lat T$ finite, and let $x\subset x'$ be a covering pair in $\Lat T$ with $\dim(x'\ominus x)=1$
and eigenvalue $\lambda$. If $y\in\Lat T$ satisfies $x\le y$ and $x'\not\le y$, then $[x,x'\vee y]$ is isomorphic to
$[x,y]\times2$ via $w\mapsto w$ and $w\mapsto w\vee x'$, and no one-dimensional gap of $[x,y]$ has eigenvalue $\lambda$.
The dual statement holds for $z\le x'$ with $z\not\le x$. Consequently, all gaps in an interval of $\Lat T$ isomorphic to
$M_k$, $k\ge3$, are infinite-dimensional, and if $T$ is quasinilpotent, no element of $\Lat T$ has two distinct
one-dimensional gaps above it or below it.
\end{mainthm}

Theorem~\ref{thmNec} also recovers the dimension statements of Theorem~\ref{thmD}. Beyond distributive lattices we realize
the seven-element non-modular lattice $L_7$ with three one-dimensional gaps by an explicit quasinilpotent operator
(Proposition~\ref{prop:L7}), and we ask whether the constraints of Theorem~\ref{thmNec} suffice for quasinilpotent
realizations of all finite lattices (Question~\ref{q:gaps}).

\subsection*{Countable posets}
For a countable poset $P$ we again write $\cO(P)$ for its lattice of down-sets and label the gaps by the elements of $P$.
A poset is \emph{well-founded} if every nonempty subset has a minimal element.

\begin{mainthm}[countable posets]\label{thmWF}
Let $P$ be a countable well-founded poset and $\delta:P\to\{1,\infty\}$. The lattice $\cO(P)$ is isomorphic to $\Lat T$ for
a quasinilpotent operator $T$ on $\ell^2$ whose gaps with label $p$ have dimension $\delta(p)$ if and only if
$\{p:\delta(p)=1\}$ is a chain and either $P$ is infinite or $\delta(p)=\infty$ for some $p$. The same holds when every
nonempty subset of $P$ has a maximal element.
\end{mainthm}

For well-founded posets, Theorem~\ref{thmWF} provides quasinilpotent realizations with prescribed finite gap dimensions.
When $\{p:\delta(p)=1\}$ has order type less than $\omega\cdot2$, for instance when every principal ideal of $P$ is finite,
the proof does not use \cite{AB25} (Theorems~\ref{thm:countable} and~\ref{thm:wellfounded}); in general it uses canonical
systems and a unicellularity theorem of Aleman and Bergman \cite{AB25} (Theorem~\ref{thm:wfiff}). In particular, every gap
pattern on the chain $\omega+2$ is attained by a quasinilpotent operator (Corollary~\ref{cor:omega2}), every countable
ordinal chain $\alpha+1$ with all gaps infinite-dimensional is attained by a quasinilpotent operator, and every chain
$\alpha+1$ with all gaps one-dimensional is attained by a compact quasinilpotent operator (Lemma~\ref{lem:runblock},
following \cite{He26} and using \cite{AB25}).

\subsection*{Doubling}
Call an assignment of gap dimensions to the covers of a finite lattice admissible if it satisfies the constraints of
Theorem~\ref{thmNec} and Corollary~\ref{cor:nec}(a) for quasinilpotent operators. Day's doubling $M[C]$ of a convex subset
$C$ of a lattice $M$ adds a one-dimensional gap at each element of $C$. We give the exact conditions under which doubling
preserves admissibility (Theorem~\ref{thm:F3}), and show that on upper or lower semimodular lattices, for
instance modular ones, and by a computer search on lattices with at most thirteen elements, every admissible assignment
arises by doubling from the constant assignment $\infty$ (Theorem~\ref{thm:doubling}).
A twisted form of doubling produces an admissible assignment on a fourteen-element lattice that does not
(Example~\ref{ex:H2}).

\subsection*{Method}
The tool behind Theorem~\ref{thmA} is a \emph{persistent power} property of $A$: along a sequence $m_n\to\infty$, the
normalized powers $A^{m_n}/\|A^{m_n}\|$ have nonzero weak-operator cluster points $W$ (Lemma~\ref{lem:persistent} and
Corollary~\ref{cor:W}). Extra invariant subspaces of block-triangular operators are graphs of closed operators $\Gamma$
solving Sylvester-type equations; iterating the equation, normalizing by the persistent powers and using that graphs are
weakly closed forces $W=0$.

For the pentagon, prescribing three subspaces and controlling all graphs directly seems out of reach. Instead
Theorem~\ref{thm:visibility} shows that if $\ran T\subseteq\cB+\cC$ and a few side conditions hold, then $\Lat T$ is
determined by $\Lat(T|_\cB\oplus T|_\cC)$. To arrange $\ran T\subseteq\cB+\cC$ we need a coupling that cancels an
unbounded term exactly. This comes from Lemma~\ref{lem:hotel}: for every injective operator $A$ with dense non-closed
range there are $x_1\notin\ran A$ and a unitary $U$ with $U(\ran A)=\ran A+\C x_1$.
For Theorem~\ref{thmDist} the gaps carry operators $\beta B'$ built from \cite{A5} whose powers decay at very different
rates, coupled by rank-one operators; commuting couplings cannot work (Proposition~\ref{prop:split}). The finite blocks of the
construction provide explicit \emph{test vectors} $\psi_n^{(t)}$ (Lemma~\ref{lem:testvectors}), and under a further bound
$(\mathrm S_u)$ on the parameters they have the estimates of Lemma~\ref{lem:W2}. Normalizing an extra invariant graph by the powers of its dominant block yields an identity
$W\Gamma z=-\sum_s\gamma_sW_{(s)}u$, and pairing with the test vectors shows that all coefficients $\gamma_s$ vanish
(Lemma~\ref{lem:W2} and Theorem~\ref{thm:hetero}). Theorem~\ref{thmNec} is elementary. For Theorem~\ref{thmWF} the
blocks are chosen along a well-order extending $P$, and each block decays faster than every earlier one from some
exponent on, measured by an enumeration of $P$ (Lemma~\ref{lem:wfpath}); the proof is a transfinite induction. Above an
infinite chain of one-dimensional gaps the dominant block is the top block, and the argument needs test vectors for the
adjoint orientation, which Lemma~\ref{lem:W2star} provides.

\subsection*{Dependence on \texorpdfstring{\cite{A5}}{[A5]}}
All existence results for operators with infinite-dimensional gaps, and the lemmas about blocks built from \cite{A5}, use
the recursion of \cite{A5} (Section~\ref{sec:a5}), properties (P1)--(P4), condition (S) (and (Q) where stated), and the
transitivity theorem \cite[Theorem~1.1]{A5}; Sections~\ref{sec:hetero}, \ref{sec:gaps}, \ref{sec:countable}
and~\ref{sec:wellfounded} also use (P6) and (P7), read off the proof of \cite[Lemma~3.2]{A5}. Within this group,
Lemmas~\ref{lem:persistent}, \ref{lem:ratios}, \ref{lem:testvectors}, \ref{lem:W2}, \ref{lem:kerTn} and~\ref{lem:W2star}
rely only on the finite-block recursion and its parameter bounds, not on transitivity. The results that do not use \cite{A5}
are: Section~\ref{sec:prelim} before Section~\ref{sec:a5}; the general criteria (Lemma~\ref{lem:graph},
Proposition~\ref{prop:jordan}, Proposition~\ref{prop:V} except its last sentence, Proposition~\ref{prop:addtop},
Lemma~\ref{lem:disjoint} except its example, Theorem~\ref{thm:visibility}, Lemma~\ref{lem:hotel}, and
Propositions~\ref{prop:split} and~\ref{prop:certificate}); all constraints and necessity statements
(Proposition~\ref{prop:constraints}, Theorem~\ref{thm:nec}, Corollary~\ref{cor:nec}, Theorems~\ref{thmD} and~\ref{thmNec},
and the necessity parts of Theorems~\ref{thmDist}, \ref{thm:distributive}, \ref{thm:countable}, \ref{thm:wfiff}
and~\ref{thmWF}); all of Section~\ref{sec:doubling}; and Lemma~\ref{lem:runblock}. Lemma~\ref{lem:runblock},
Theorem~\ref{thm:wfiff} and the general case of Theorem~\ref{thmWF} use results of \cite{AB25} on canonical systems listed in
Subsection~\ref{ss:runblock}.

All lemmas, propositions, theorems and corollaries of Sections~\ref{sec:prelim}--\ref{sec:pentagon}, \ref{sec:gaps}
and~\ref{sec:limits}, except the sufficiency part of Theorem~\ref{thm:distributive} and Proposition~\ref{prop:L7}, are
formalized in Lean~4 in \cite{ISPLean}, as are Theorems~\ref{thmA}, \ref{thmC}, \ref{thmD} and~\ref{thmNec}, the necessity
part of Theorem~\ref{thmDist}, and Example~\ref{ex:K}(i) and~(iii); the results whose proofs use \cite{A5} are formalized
relative to the ingredients from \cite{A5} listed in the previous paragraph (without (P6) and (P7)) as named premises.
Section~\ref{sec:hetero},
Sections~\ref{sec:doubling}--\ref{sec:wellfounded} and the remarks are not formalized.

\subsection*{Organization}
Section~\ref{sec:prelim} collects elementary facts: gap compressions, the finite-dimensional case, the dichotomy, and the
results used from \cite{A5}. Section~\ref{sec:powers} proves the persistent power property and a bounded-ratio lemma.
Section~\ref{sec:chains} proves Theorem~\ref{thmA} and Section~\ref{sec:mixed} treats the class $\cKK$.
Section~\ref{sec:pentagon} proves Theorems~\ref{thmC} and~\ref{thmD}. Section~\ref{sec:hetero} constructs operators with
prescribed decay of powers and the test vectors in both orientations, and proves a heterogeneous three-element chain.
Section~\ref{sec:gaps} proves Theorems~\ref{thmNec} and~\ref{thmDist} and treats $L_7$. Section~\ref{sec:doubling} treats
doubling. Sections~\ref{sec:countable} and~\ref{sec:wellfounded} prove Theorem~\ref{thmWF}. Section~\ref{sec:limits}
discusses the limits of the methods, and Section~\ref{sec:open} lists open problems.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}
Hilbert spaces are complex, operators are bounded unless said otherwise, and subspaces in $\Lat T$ are closed. For
vectors $x,y$, $x\otimes y$ is the rank-one operator $z\mapsto\ip{z}{y}x$. If $M\subseteq N$ are in $\Lat T$, the
\emph{compression} $T_{N\ominus M}=P_{N\ominus M}T|_{N\ominus M}$ satisfies $(T^m)_{N\ominus M}=(T_{N\ominus M})^m$, and
$L\mapsto L\ominus M$ is a lattice isomorphism from the interval $[M,N]$ of $\Lat T$ onto $\Lat T_{N\ominus M}$. If
$M\subset N$ is a covering pair in $\Lat T$ (no element of $\Lat T$ lies strictly between $M$ and $N$), we call $N\ominus M$ a
\emph{gap}; along a maximal chain of a finite $\Lat T$ the gap dimensions add up to $\dim\HH$.

For a linear operator $\Gamma$ from a subspace $D(\Gamma)\subseteq\HH_2$ into $\HH_1$ we write
$\gr(\Gamma)=\{(\Gamma y,y):y\in D(\Gamma)\}\subseteq\HH_1\oplus\HH_2$; $\Gamma$ is closed if $\gr(\Gamma)$ is. A closed
subspace is weakly closed, and on a separable space every bounded sequence of operators has a subsequence converging in
the weak operator topology (WOT). We use these two facts repeatedly.

For positive operators, $P\asymp Q$ means $cQ\le P\le CQ$ for some $0<c\le C$. By \emph{Douglas' lemma} \cite{Dou66}, for $X\in B(\HH_1,\HH)$ and $Y\in B(\HH_2,\HH)$ we have $\ran X\subseteq\ran Y$
if and only if $XX^*\le\lambda YY^*$ for some $\lambda\ge0$. In particular $XX^*\asymp YY^*$ implies $\ran X=\ran Y$, and $\ran P^{1/2}=\ran X$ when $P=XX^*$. See
\cite{FW71} for operator ranges.

\subsection{Elementary facts}

\begin{lemma}\label{lem:gaps}
Let $T\in B(\HH)$.
\begin{enumerate}[label=(\alph*)]
\item If $T$ is transitive and $\dim\HH\ge2$, then $T$ is injective with dense range, $T$ and $T^*$ have no
eigenvectors, and $\HH$ is separable.
\item If $N\ominus M$ is a gap of $\Lat T$, then $T_{N\ominus M}$ is transitive, and $\dim(N\ominus M)$ is $1$ or
infinite.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\ker T$ and $\overline{\ran T}$ are invariant; $\ker T=\HH$ would make every subspace invariant, so $\ker T=0$, and
$\overline{\ran T}\ne0$, so $\ran T$ is dense. An eigenvector spans an invariant line, which is proper when
$\dim\HH\ge2$; since $\Lat T^*=\{L^\perp:L\in\Lat T\}$, $T^*$ is also transitive. For $x\ne0$ the closed span of
$\{T^kx\}$ is a nonzero invariant subspace, hence $\HH$, and it is separable. (b) The interval $[M,N]$ has two elements.
A transitive operator on a space of finite dimension at least two would have an eigenvector.
\end{proof}

\begin{proposition}[finite dimensions; cf.\ \cite{BF67}]\label{prop:matrices}
Let $T$ be an operator on a finite-dimensional space $V$ with $\Lat T$ finite. Then $T$ is cyclic and
$\Lat T\cong\prod_\lambda C_{n_\lambda+1}$, where $\lambda$ runs over the eigenvalues, $n_\lambda$ is the algebraic
multiplicity, and $C_k$ is the $k$-element chain. Every finite product of finite chains arises in this way. In particular
$\Lat T$ is distributive, so $\Lat T\not\cong\NF$, and $\Lat T\not\cong1\oplus2^2$.
\end{proposition}

\begin{proof}
If $\dim\ker(T-\lambda)\ge2$ for some $\lambda$, every line in $\ker(T-\lambda)$ is invariant, so $\Lat T$ is infinite.
Hence every eigenvalue has geometric multiplicity one and $T$ is cyclic, with one Jordan block $J_{n_\lambda}(\lambda)$
for each eigenvalue. The projections onto the generalized eigenspaces $V_\lambda$ are polynomials in $T$, so every
$M\in\Lat T$ equals $\bigoplus_\lambda(M\cap V_\lambda)$, and $\Lat T\cong\prod_\lambda\Lat(T|_{V_\lambda})$. For
$N=J_n(0)$ with cyclic vector $e$, a nonzero invariant $M$ contains some $v=N^kp(N)e$ with $p(0)\ne0$ and $k$ minimal
among the vectors of $M$; as $p(N)$ is invertible in $\C[N]$, $M\ni N^ke$, so $M\supseteq\ran N^k$, and minimality of $k$
gives $M=\ran N^k$. Thus $\Lat J_n(\lambda)$ is the chain $\{\ran(J_n(\lambda)-\lambda)^k\}\cong C_{n+1}$. Conversely
$\bigoplus_iJ_{n_i}(\lambda_i)$ with distinct $\lambda_i$ realizes $\prod_iC_{n_i+1}$. A product of chains is
distributive, while in $\NF$ we have $a\vee(c\wedge b)=a\ne b=(a\vee c)\wedge b$. Finally $1\oplus2^2$ has five elements
and is not a chain; since $5$ is prime, it is not a product of two or more nontrivial chains.
\end{proof}

Brickman and Fillmore \cite{BF67} prove more: $\Lat T$ is distributive if and only if $T$ is cyclic.

\begin{proposition}[dichotomy]\label{prop:dichotomy}
Let $T\in B(\HH)$ with $\Lat T$ finite. Then either $\dim\HH<\infty$ and $\Lat T$ is a finite product of finite chains, or
some gap of $\Lat T$ is infinite-dimensional and separable and the compression of $T$ to it is transitive.
\end{proposition}

\begin{proof}
Take a maximal chain $0=M_0\subset\dots\subset M_r=\HH$ in $\Lat T$; each $M_i\ominus M_{i-1}$ is a gap. If all are
finite-dimensional, Lemma~\ref{lem:gaps}(b) gives $\dim\HH=r$ and Proposition~\ref{prop:matrices} applies. Otherwise
Lemma~\ref{lem:gaps} applies to an infinite-dimensional gap.
\end{proof}

Grivaux and Roginskaya \cite[Proposition~1.4]{GR08} prove an analogous dichotomy for operators without invariant closed
subsets.

\begin{corollary}\label{cor:needtransitive}
If $\Lat T\cong\NF$ or $\Lat T\cong1\oplus2^2$, then $T$ has a gap carrying a transitive operator on an
infinite-dimensional separable Hilbert space.
\end{corollary}

\begin{remark}[Halmos's third problem]\label{rem:halmos3}
Halmos \cite[Problem~3]{Hal70} asked whether the inverse of an invertible intransitive operator must be intransitive.
Partial results are in \cite{FHJZ26,JJW26}, and recent drafts \cite{CoolRmal,NK26} claim a negative answer on Hilbert
space.
By \cite[Lemma~5.5]{FHJZ26}, $T^{-1}$ is intransitive whenever the invertible operator $T$ has a nontrivial invariant
subspace $M$ with $TM=M$. If $\Lat T$ contains no infinite strictly decreasing chain, in particular if $\Lat T$ is finite,
then every $M\in\Lat T$ satisfies $TM=M$, since otherwise $T^{n+1}M\subsetneq T^nM$ for all $n$. So a counterexample $T$
needs a chain $\{T^kM\}_{k\in\mathbb Z}$ in $\Lat T$, and the operators of this paper, made invertible by adding a scalar,
are not counterexamples.
\end{remark}

\subsection{The construction of \texorpdfstring{\cite{A5}}{[A5]} and the extra bounds}\label{sec:a5}
We use the notation of \cite{A5}. The construction produces blocks $(K_n,T_n)$, $n\ge0$: $K_0=\C$, $T_0=0$,
$K_n=K_{n-1}^{D_n}$ is the orthogonal sum of $D_n\ge3$ copies (\emph{slots}) of $K_{n-1}$, $d_n=\dim K_n=d_{n-1}D_n$, and
$T_n$ is nilpotent with a cyclic vector, so $T_n^k\ne0$ for $k<d_n$. Here $T_n$ is the operator $S$ produced in the proof
of \cite[Lemma~3.2]{A5} from the block $(K_{n-1},T_{n-1})$ and $\tau=\tau_n$. In that proof, $x=T_{n-1}\otimes1$ acts in
every slot, $(y_nv)_j=u_jT_{n-1}v_j+\tau_nv_{j-1}$ for multipliers $u_j$ with $u_0=-1$, $u_{D_n-1}=1$ and $|u_j|\le\tau_n$
otherwise, $E_-$ and $E_+$ are the projections onto slots $0$ and $D_n-1$, $\sigma=E_+-E_-$, and $Z_n=x\sigma$. We use the
following facts, all established in \cite[Sections~3--4]{A5}:
\begin{enumerate}[label=(P\arabic*)]
\item $T_n^{d_{n-1}}=\varepsilon_ny_n$ for some $\varepsilon_n>0$.
\item $\|T_n-x\|\le\tau_n$, $\|T_n\|\le1$ and $\|x\|\le1$.
\item $\|y_n\|\le2$ and $\|y_n^2-Z_n^2\|\le6\tau_n$; moreover $Z_n^2=x^2(E_++E_-)$.
\item The embedding $K_{n-1}\to K_n$, $b\mapsto([b]_0+[b]_{D_n-1})/\sqrt2$, is isometric; identifying $K_0\subset
K_1\subset\cdots\subset\ell^2$, each $B\in B(K_n)$ extends to $\widehat B\in B(\ell^2)$, the map $B\mapsto\widehat B$ is an
isometric unital homomorphism, and the operator $A$ of \cite{A5} satisfies $\|A\|\le1$ and $\|A-\widehat T_n\|\le2\tau_{n+1}$
\cite[(4)]{A5}.
\item The recursion of \cite[Section~4]{A5} chooses, given $(K_n,T_n)$ and numbers $L_n,\mu_0,\dots,\mu_n>0$ computed from
earlier data, any $\tau_{n+1}$ with $0<\tau_{n+1}\le\tau_n/2$ and $24L_n\tau_{n+1}\le2^{-n-3}\min(\mu_0,\dots,\mu_n)$;
\cite[Theorem~1.1]{A5} holds for every choice of parameters allowed by the recursion.
\item In the proof of \cite[Lemma~3.2]{A5}, which produces $T_n$ from $(K_{n-1},T_{n-1})$ and $\tau_n$, the number
$\varepsilon_n$ of (P1) may be any number in $(0,\tau_n/\|R^{(n)}\|]$, where $R^{(n)}\ne0$ is the operator $R$ defined there
before $\varepsilon$ is chosen: the proof chooses some $\varepsilon>0$ with $\varepsilon\|R\|\le\tau$, and no later step uses a
lower bound on $\varepsilon$.
\item Also from that proof: let $e$ be the cyclic vector of $T_{n-1}$ used there, $d=d_{n-1}$, and
$g_{ij}=x^iy_n^j[e]_0$ for $0\le i<d$ and $0\le j<D_n$. These vectors form a basis of $K_n$; $T_ng_{ij}=g_{i+1,j}$ for
$i<d-1$ and $T_ng_{d-1,j}=\varepsilon_ng_{0,j+1}$ (with $g_{0,D_n}=0$); and $g_{00}=[e]_0$ is the cyclic vector of $T_n$
used at the next level. Moreover the last slot $[K_{n-1}]_{D_n-1}$ is contained in $\ran T_n$
\cite[proof of Lemma~3.2(b)]{A5}.
\end{enumerate}
The proof of \cite[Theorem~1.1]{A5} uses only upper bounds on $\tau_{n+1}$, so it remains valid when each $\tau_{n+1}$
also satisfies further upper bounds computed from data built before $\tau_{n+1}$ is chosen; by (P6), the same holds for
upper bounds on $\varepsilon_n$ computed from data built before $\varepsilon_n$ is chosen. Items (P1)--(P4), (P6) and
(P7) come from the proof in \cite{A5}. We use that proof, not only the Lean formalization of \cite{A5}: the latter states
the existence of one transitive operator, while we need all admissible parameters, with further bounds.

\begin{definition}\label{def:SQ}
Let $\kappa_n=\min_{1\le k<d_n}\|T_n^k\|>0$ and fix $\eta_n>0$ ($n\ge2$) with $\sum_{n\ge2}\eta_n\le1/8$. Consider the
conditions
\begin{align*}
&\text{(S)}\qquad \tau_n\le\frac{\eta_n\kappa_{n-1}}{4d_{n-1}+6}\quad(n\ge2),\\
&\text{(Q)}\qquad 2\tau_{n+1}R_n\le\tfrac12,\qquad R_n=\sum_{k<d_n}n^{k+1}\|T_n^k\|\quad(n\ge1).
\end{align*}
Both bound $\tau_n$ (resp.\ $\tau_{n+1}$) from above by quantities known when it is chosen, so by (P5) the parameters can be
chosen so that (S), or (S) and (Q), hold, and the resulting operators $A$ are transitive on $\ell^2$. Throughout, $A$ denotes
such an operator built under (S), and results that also need (Q) state this.
\end{definition}
\section{Persistent powers}\label{sec:powers}

Let $A$ be built under (S). We write $\xi^{(n)}$ for the image in $K_n$ of a vector $\xi\in K_1$ under the embeddings of
(P4).

\begin{lemma}[persistent powers]\label{lem:persistent}
There are unit vectors $\xi,\zeta\in K_1\subset\ell^2$ and integers $m_n\to\infty$ such that
$\operatorname{Re}\ip{A^{m_n}\xi}{\zeta}\ge\frac12\|A^{m_n}\|>0$ for all $n\ge1$.
\end{lemma}

\begin{proof}
Since $d_1=D_1\ge3$, $T_1^2\ne0$. Choose a unit vector $\xi\in K_1$ with $\|T_1^2\xi\|=\|T_1^2\|$ and put
$\zeta=T_1^2\xi/\|T_1^2\xi\|$. Let $m_1=2$ and $m_n=m_{n-1}-2+2d_{n-1}$ for $n\ge2$. By induction $2\le m_n<3d_{n-1}\le
d_n$, so $T_n^{m_n}\ne0$. Put $a_n=\ip{T_n^{m_n}\xi^{(n)}}{\zeta^{(n)}}$ and $b_n=\|T_n^{m_n}\|$; thus $a_1=b_1$.

Fix $n\ge2$ and write $t=T_{n-1}$, $S=T_n$, $y=y_n$, $Z=Z_n$, $i=m_{n-1}-2$ and $d=d_{n-1}$, so that $m_n=i+2d$ and, by
(P1), $S^{m_n}=\varepsilon_n^2S^iy^2$. By (P3), $x^iZ^2=x^{i+2}(E_++E_-)=(t^{i+2}\otimes1)(E_++E_-)$. Hence
$\|x^iZ^2\|=\|t^{m_{n-1}}\|=b_{n-1}$, and since $\xi^{(n)}$ and $\zeta^{(n)}$ have copies of $\xi^{(n-1)}$ and
$\zeta^{(n-1)}$, each with factor $2^{-1/2}$, in slots $0$ and $D_n-1$ only,
\[
\ip{x^iZ^2\xi^{(n)}}{\zeta^{(n)}}=\tfrac12\bigl(\ip{t^{m_{n-1}}\xi^{(n-1)}}{\zeta^{(n-1)}}+\ip{t^{m_{n-1}}\xi^{(n-1)}}{\zeta^{(n-1)}}\bigr)=a_{n-1}.
\]
For contractions, $\|S^i-x^i\|\le i\|S-x\|$. Using (P2), (P3), $i<d$, (S) and $\kappa_{n-1}\le b_{n-1}$, we obtain
\[
\|S^iy^2-x^iZ^2\|\le\|S^i-x^i\|\,\|y\|^2+\|x^i\|\,\|y^2-Z^2\|\le(4i+6)\tau_n\le\eta_n\kappa_{n-1}\le\eta_nb_{n-1}.
\]
Therefore $|\varepsilon_n^{-2}a_n-a_{n-1}|\le\eta_nb_{n-1}$ and $|\varepsilon_n^{-2}b_n-b_{n-1}|\le\eta_nb_{n-1}$. Since
$|a_{n-1}|\le b_{n-1}$ and $\eta_n\le1/8$, the ratios $\rho_n=a_n/b_n$ satisfy
\[
|\rho_n-\rho_{n-1}|\le\frac{2\eta_n}{1-\eta_n}\le3\eta_n,\qquad\rho_1=1.
\]
Finally, by (P4), $\|A^{m_n}-\widehat T_n^{\,m_n}\|\le m_n\|A-\widehat T_n\|\le2m_n\tau_{n+1}\le\eta_{n+1}\kappa_n\le\eta_{n+1}b_n$,
using (S) for $\tau_{n+1}$ and $2m_n\le 4d_n+6$. As $\ip{\widehat T_n^{\,m_n}\xi}{\zeta}=a_n$ and
$\|\widehat T_n^{\,m_n}\|=b_n$, we get $\bigl|\ip{A^{m_n}\xi}{\zeta}/\|A^{m_n}\|-\rho_n\bigr|\le3\eta_{n+1}$. Hence
$\operatorname{Re}\ip{A^{m_n}\xi}{\zeta}/\|A^{m_n}\|\ge1-3\sum_{k\ge2}\eta_k\ge\frac12$.
\end{proof}

\begin{corollary}\label{cor:W}
Let $W$ be a WOT cluster point of $(A^{m_n}/\|A^{m_n}\|)_n$. Then $\operatorname{Re}\ip{W\xi}{\zeta}\ge\frac12$, so
$W\ne0$; $AW=WA$; and $\ker W=0$ and $\ran W$ is dense.
\end{corollary}

\begin{proof}
The first two claims pass to the limit. $\ker W$ and $\overline{\ran W}$ are $A$-invariant because $W$ commutes with
$A$, and $A$ is transitive.
\end{proof}

\begin{lemma}[bounded ratios]\label{lem:ratios}
For each $s\ge0$, $C_s:=\sup\{\|A^{m_n-s}\|/\|A^{m_n}\|:\ m_n\ge s\}<\infty$.
\end{lemma}

\begin{proof}
Let $n_s$ be the least $n\ge2$ with $m_{n-1}-2\ge s$; finitely many $n<n_s$ contribute finite ratios because $A^k\ne0$
for all $k$ (by Lemma~\ref{lem:persistent}, $\|A^{m_n}\|>0$ and $m_n\to\infty$). For $n\ge n_s$, with the notation of the proof of Lemma~\ref{lem:persistent} and $i=m_{n-1}-2$, (P1) gives
$T_n^{m_n-s}=\varepsilon_n^2S^{i-s}y^2$, and as before
$\|S^{i-s}y^2-x^{i-s}Z^2\|\le(4(i-s)+6)\tau_n\le\eta_n\kappa_{n-1}$, while
$\|x^{i-s}Z^2\|=\|t^{m_{n-1}-s}\|\ge\kappa_{n-1}$ because $1\le m_{n-1}-s<d_{n-1}$. Hence
$r_n(s):=\|T_n^{m_n-s}\|/\|T_n^{m_n}\|$ satisfies $r_n(s)\le r_{n-1}(s)(1+\eta_n)/(1-\eta_n)$. Passing from
$\widehat T_n$ to $A$ as in that proof costs a factor $(1+\eta_{n+1})/(1-\eta_{n+1})$. Therefore
$\|A^{m_n-s}\|/\|A^{m_n}\|\le r_{n_s-1}(s)\prod_{k\ge n_s}(1+\eta_k)/(1-\eta_k)<\infty$.
\end{proof}

\begin{lemma}\label{lem:Abasic}
$A$ is injective with dense range, $\ran A$ is not closed, $0\in\sigma(A)$, $A^*$ is not surjective, and $A$ and $A^*$ have
no eigenvectors. If (Q) holds, $A$ is quasinilpotent (compare \cite{BadHex,Bad26}).
\end{lemma}

\begin{proof}
Lemma~\ref{lem:gaps}(a) gives injectivity, dense range and the absence of eigenvectors. $A$ is the norm limit of the
nilpotent operators $\widehat T_n$ (P4); the non-invertible operators form a closed set, so $A$ is not invertible, and an
injective operator with dense closed range would be invertible. $A^*$ is surjective only if $A$ is bounded below, which
would make $\ran A$ closed. Assume now that (Q) holds. Since $\widehat T_n^{\,d_n}=0$ and $\|\widehat T_n^{\,k}\|=\|T_n^k\|$, for
$|z|\ge1/n$ the Neumann series gives $\|(z-\widehat T_n)^{-1}\|\le\sum_{k<d_n}|z|^{-k-1}\|T_n^k\|\le R_n$. Since
$\|A-\widehat T_n\|\le2\tau_{n+1}\le1/(2R_n)$, the operator
$z-A=(z-\widehat T_n)\bigl[I-(z-\widehat T_n)^{-1}(A-\widehat T_n)\bigr]$ is invertible for $|z|\ge1/n$. So the spectral
radius of $A$ is at most $1/n$ for every $n$.
\end{proof}
\section{Chains and products of chains}\label{sec:chains}

\begin{lemma}[graph criterion]\label{lem:graph}
Let $B_1\in B(\HH_1)$ and $B_2\in B(\HH_2)$ be transitive, $X\in B(\HH_2,\HH_1)$, and $T=\begin{psmallmatrix}B_1&X\\0&B_2\end{psmallmatrix}$
on $\HH_1\oplus\HH_2$. Then $\Lat T$ consists of $0$, $\HH_1\oplus0$, $\HH_1\oplus\HH_2$, and the graphs $\gr(\Gamma)$ of
the closed operators $\Gamma:D(\Gamma)\to\HH_1$ with $D(\Gamma)\subseteq\HH_2$ dense, $B_2D(\Gamma)\subseteq D(\Gamma)$ and
$\Gamma B_2y-B_1\Gamma y=Xy$ for $y\in D(\Gamma)$.
\end{lemma}

\begin{proof}
Let $M\in\Lat T$. Then $M\cap(\HH_1\oplus0)$ is invariant, hence $0$ or $\HH_1\oplus0$, and the closure of the projection
$QM$ of $M$ to $\HH_2$ is $B_2$-invariant, hence $0$ or $\HH_2$. If $M\supseteq\HH_1\oplus0$, then $M=\HH_1\oplus M_2$
with $M_2\in\Lat B_2$. If $M\cap(\HH_1\oplus0)=0$ and $QM=0$, then $M=0$. If $M\cap(\HH_1\oplus0)=0$ and $QM$ is dense,
$M=\gr(\Gamma)$ for a closed $\Gamma$ with $D(\Gamma)=QM$, and $T(\Gamma y,y)=(B_1\Gamma y+Xy,B_2y)\in M$ is the stated
condition. Conversely each such graph is closed and invariant.
\end{proof}

\begin{remark}\label{rem:rosenblum}
If $\sigma(B_1)\cap\sigma(B_2)=\emptyset$, Rosenblum's theorem \cite{Ros56} gives a bounded $\Gamma$ with $\Gamma B_2-B_1\Gamma=X$, so
$\Lat T$ has at least four elements. So a three-element chain requires $\sigma(B_1)\cap\sigma(B_2)\ne\emptyset$. This
condition is far from sufficient (Proposition~\ref{prop:split}).
\end{remark}

For $n\ge1$ let $J_n$ be the Jordan block with $J_ne_1=0$ and $J_ne_{k+1}=e_k$, and let $\cJ_n(B)=B\otimes I+I\otimes
J_n$ on $\HH^n=\HH\otimes\C^n$; in block form it is upper bidiagonal with $B$ on the diagonal and $I$ above it. Put
$\HH^{(k)}=\HH\otimes\spn(e_1,\dots,e_k)$.

\begin{proposition}\label{prop:jordan}
Let $B\in B(\HH)$ be transitive on a separable infinite-dimensional $\HH$, and suppose there are $m_k\to\infty$, unit
vectors $\xi,\zeta$ and $c>0$ with $|\ip{B^{m_k}\xi}{\zeta}|\ge c\|B^{m_k}\|$. Then $\Lat\cJ_n(B)=\{\HH^{(k)}:0\le k\le n\}$
for every $n\ge1$.
\end{proposition}

\begin{proof}
We proceed by induction on $n$; the case $n=1$ is transitivity. We show that every nonzero $M\in\Lat\cJ_n(B)$ contains $\HH^{(1)}$;
since the compression of $\cJ_n(B)$ to $\HH^n\ominus\HH^{(1)}$ is $\cJ_{n-1}(B)$, the induction hypothesis then finishes
the proof.

Suppose $M\ne0$ and $M\not\supseteq\HH^{(1)}$. Then $M\cap\HH^{(1)}=0$, as it is $B$-invariant. The closure of the image
of $M$ in $\HH^n\ominus\HH^{(1)}\cong\HH^{n-1}$ is nonzero and $\cJ_{n-1}(B)$-invariant, hence by induction equal to the
span of the first $j$ coordinates there, for some $1\le j\le n-1$. Then $M\subseteq\HH^{(j+1)}$, which is invariant with
restriction $\cJ_{j+1}(B)$. If $j+1<n$, the induction hypothesis says that $\Lat\cJ_{j+1}(B)$ is a chain, so
$M\supseteq\HH^{(1)}$, a contradiction. Hence $j=n-1$ and the image is dense. Then
$M=\{(\Gamma z,z):z\in D\}$ with $D\subseteq\HH^{n-1}$ dense and $\Gamma:D\to\HH$ closed. Write $z=(z_2,\dots,z_n)$ and
$J'=\cJ_{n-1}(B)$. Invariance under $(w,z)\mapsto(Bw+z_2,J'z)$ gives $J'D\subseteq D$ and $\Gamma J'z=B\Gamma z+z_2$.
Iterating, with $(J'^lz)_2=\sum_s\binom lsB^{l-s}z_{2+s}$ and $\sum_{l=s}^{m-1}\binom ls=\binom m{s+1}$,
\begin{equation}\label{eq:iterate}
\Gamma J'^mz=B^m\Gamma z+\sum_{s=0}^{n-2}\binom m{s+1}B^{m-1-s}z_{2+s}.
\end{equation}
Take $m=m_k+n-1$ and $c_m=1/\bigl(\binom m{n-1}\|B^{m_k}\|\bigr)$. As $\|B^{m-r}\|\le\|B\|^{n-1-r}\|B^{m_k}\|$ for $r\le
n-1$, we get $c_m\|B^m\|\to0$, $c_m\|J'^m\|\le\sum_{s\le n-2}\binom ms\|B\|^{n-1-s}/\binom m{n-1}\to0$, the terms of
\eqref{eq:iterate} with $s<n-2$ multiplied by $c_m$ tend to $0$ in norm, and the term $s=n-2$ multiplied by $c_m$ equals
$B^{m_k}z_n/\|B^{m_k}\|$. Pass to a subsequence along which $B^{m_k}/\|B^{m_k}\|\to W$ (WOT); then $|\ip{W\xi}{\zeta}|\ge c$,
so $W\ne0$. For $z\in D$, $(\Gamma(c_mJ'^mz),c_mJ'^mz)\in M$ converges weakly to $(Wz_n,0)$. As $M$ is weakly closed and
is a graph, $Wz_n=0$. The vectors $z_n$, $z\in D$, are dense in $\HH$, so $W=0$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:chains}
For every $n\ge1$, $\Lat\cJ_n(A)=\{\HH^{(k)}:0\le k\le n\}$, where $\HH=\ell^2$ and $A$ is built under (S). Thus every
finite chain all of whose gaps are infinite-dimensional is attainable on $\ell^2$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:persistent} and the transitivity of $A$ give the hypotheses of Proposition~\ref{prop:jordan}.
\end{proof}

\begin{corollary}\label{cor:products}
Let $A$ be built under (S) and (Q), and let $N$ be a cyclic matrix on $\C^k$. Then
$\Lat(A\otimes I+I\otimes N)=\{\ell^2\otimes V:V\in\Lat N\}$. Hence every finite product of finite chains is attainable on
$\ell^2$ with all gaps infinite-dimensional.
\end{corollary}

\begin{proof}
Write $N=Y\bigl(\bigoplus_\lambda(\lambda+J_{n_\lambda})\bigr)Y^{-1}$ with one Jordan block per eigenvalue. Conjugation by
$I\otimes Y$ maps $\ell^2\otimes V$ to $\ell^2\otimes YV$, so it suffices to treat
$T'=\bigoplus_\lambda(\lambda+\cJ_{n_\lambda}(A))$. Each $\cJ_{n_\lambda}(A)$ is the sum of the commuting operators
$A\otimes I$ (quasinilpotent, Lemma~\ref{lem:Abasic}) and $I\otimes J_{n_\lambda}$ (nilpotent), so
$\sigma(\lambda+\cJ_{n_\lambda}(A))=\{\lambda\}$. Since $\sigma(T')$ is finite, its complement is connected, and by Runge's
theorem the Riesz projections of $T'$ are norm limits of polynomials in $T'$. So every $M\in\Lat T'$ is the direct sum of
its intersections with the summands, each of which lies in $\Lat\cJ_{n_\lambda}(A)$, a chain by
Theorem~\ref{thm:chains}. The lattice of the summand is $\{\ell^2\otimes\spn(e_1,\dots,e_j)\}$, and the resulting product
is $\{\ell^2\otimes V:V\in\Lat N\}$ after conjugating back. Every finite product of finite chains is $\Lat N$ for a cyclic
$N$ (Proposition~\ref{prop:matrices}).
\end{proof}

\begin{remark}\label{rem:noQ}
For arbitrary $N$, condition (Q) makes the spectra of the summands disjoint. If the eigenvalues of $N$ are
pairwise more than $2$ apart, then $\sigma(\lambda+\cJ_{n_\lambda}(A))=\lambda+\sigma(A)$ lies in the closed disc of radius
$1$ about $\lambda$ (because $I\otimes J_{n_\lambda}$ is a nilpotent commuting with $A\otimes I$, and $\|A\|\le1$). These
discs are disjoint, their union has connected complement, and the same proof applies. Such $N$
realize every finite product of finite chains, so the last statement of Corollary~\ref{cor:products} holds for $A$ built
under (S) alone. Badea \cite{Bad26} obtained the lattice $2^2$ with infinite-dimensional gaps earlier, on Hilbert
space and also on $\ell^1$ from Read's operator.
\end{remark}

\begin{remark}[mixed gaps of length two]\label{rem:mixed2}
Let $B$ be transitive on $\ell^2$. By Lemma~\ref{lem:graph} applied with one summand $\C$ (or directly),
$\Lat\begin{psmallmatrix}B&x\\0&0\end{psmallmatrix}$ on $\ell^2\oplus\C$ is the chain $\{0,\ell^2\oplus0,\ell^2\oplus\C\}$ if and
only if $x\notin\ran B$: an extra invariant subspace is spanned by some $(g,1)$ and forces $Bg=-x$. Dually,
$\begin{psmallmatrix}0&y^*\\0&B\end{psmallmatrix}$ on $\C\oplus\ell^2$ gives a chain if and only if $y\notin\ran B^*$. For $B=A$
such vectors exist by Lemma~\ref{lem:Abasic}.
\end{remark}
\section{Distributive lattices that are not products of chains}\label{sec:mixed}

For a finite poset $P$ let $\cO(P)$ be the lattice of down-sets. By Birkhoff's theorem \cite{Bir37}, every finite
distributive lattice is isomorphic to some $\cO(P)$. We say that $T\in B(\HH)$ \emph{realizes} $P$ if
$\HH=\bigoplus_{p\in P}\HH_p$ with every $\HH_p\ne0$, each $\HH_S=\bigoplus_{p\in S}\HH_p$ with $S\in\cO(P)$ is $T$-invariant, and
$\Lat T=\{\HH_S:S\in\cO(P)\}$. Then $\Lat T\cong\cO(P)$ and the gaps are the spaces $\HH_p$. We write $1\oplus P$ (resp.\
$P\oplus1$) for $P$ with a new least (resp.\ greatest) element, $P\sqcup Q$ for the disjoint union, and $C_n$ for the
$n$-element chain, so that $\cO(C_n)$ is the $(n+1)$-element chain. In this section $A$ is built under (S) and (Q).

\subsection{The lattice \texorpdfstring{$1\oplus2^2$}{1+2x2}}

\begin{proposition}\label{prop:V}
Let $C$ be transitive on an infinite-dimensional space $\HH_c$, let $\alpha\in\C$, $x\in\C\setminus\{0\}$ and $y\in\HH_c$
with $y\notin\ran(C^*-\bar\alpha)$. On $\C_a\oplus\C_b\oplus\HH_c$ let $T(w,s,z)=(\alpha w+xs+\ip zy,\ \alpha s,\ Cz)$. Then
$T$ realizes $V=\{a<b,\ a<c\}$, so $\Lat T=\{0,\C_a,\C_a\oplus\C_b,\C_a\oplus\HH_c,\HH\}\cong1\oplus2^2$. For $C=A$, $\alpha=0$
and $y\notin\ran A^*$ (Lemma~\ref{lem:Abasic}) this holds, with gap dimensions $1,1,\infty$ for $a,b,c$.
\end{proposition}

\begin{proof}
First, $\Lat(\alpha\oplus C)$ on $\C_b\oplus\HH_c$ is $\{0,\C_b,\HH_c,\C_b\oplus\HH_c\}$. Let $N$ be invariant. Then
$N\cap\C_b$ is $0$ or $\C_b$, and the closure of the projection of $N$ to $\HH_c$ is $C$-invariant, hence $0$ or $\HH_c$.
If $N\supseteq\C_b$, then $N=\C_b\oplus(N\cap\HH_c)$, which is $\C_b$ or $\C_b\oplus\HH_c$. If $N\cap\C_b=0$ and the
projection is $0$, then $N=0$. If $N\cap\C_b=0$ and the projection is dense, then $N=\{(\varphi(z),z):z\in D\}$ for a closed
functional $\varphi$ on a dense subspace $D\subseteq\HH_c$. A closed functional is bounded (if $\varphi(d_k)=1$ with
$d_k\to0$, then $(1,0)\in N$, contradicting $N\cap\C_b=0$), so $D=\HH_c$ and $\varphi=\ip\cdot\gamma$. Invariance gives
$\varphi(Cz)=\alpha\varphi(z)$, i.e.\ $C^*\gamma=\bar\alpha\gamma$, so $\gamma=0$ by Lemma~\ref{lem:gaps}(a) and $N=\HH_c$.

Let $M\in\Lat T$; $M\cap\C_a$ is $0$ or $\C_a$. If $M\supseteq\C_a$, then $M\ominus\C_a$ is invariant under the
compression $\alpha\oplus C$ of $T$ to $\C_b\oplus\HH_c$, which gives the four elements containing $\C_a$. If
$M\cap\C_a=0$ and $M\ne0$, let $N\ne0$ be the closure of the projection of $M$ to $\C_b\oplus\HH_c$, an element of
$\Lat(\alpha\oplus C)$. As above, $M$ is the graph of a closed, hence bounded, functional on a dense subspace of $N$, so
$M=\{(\ip u\gamma,u):u\in N\}$ for some $\gamma\in N$. Invariance means
$\ip{(\alpha\oplus C)u}{\gamma}=\alpha\ip u\gamma+xu_b+\ip{u_c}{y}$ for $u\in N$. If $N\supseteq\C_b$, taking $u=(1,0)$ gives
$x=0$. Otherwise $N=\HH_c$, and the identity says $(C^*-\bar\alpha)\gamma=y$. Both are excluded.
\end{proof}

\subsection{Adding a least or greatest element}

\begin{proposition}\label{prop:addtop}
Let $T_Q\in B(\KK)$ be quasinilpotent and realize $Q$, with $\KK=\bigoplus_{q\in Q}\KK_q$.
\begin{enumerate}[label=(\alph*)]
\item For $S\in\cO(Q)$ let $T_S=T_Q|_{\KK_S}$. There is $y\in\KK$ with $P_{\KK_S}y\notin\ran T_S^*$ for every nonempty
$S\in\cO(Q)$; for any such $y$, $T=\begin{psmallmatrix}0&y^*\\0&T_Q\end{psmallmatrix}$ on $\C\oplus\KK$ is quasinilpotent and realizes
$1\oplus Q$. Here $y^*u=\ip uy$.
\item For $S\in\cO(Q)$, $S\ne Q$, let $T^S$ be the compression of $T_Q$ to $\KK\ominus\KK_S$. There is $x\in\KK$ with
$P_{\KK\ominus\KK_S}x\notin\ran T^S$ for every such $S$; for any such $x$, $T=\begin{psmallmatrix}T_Q&x\\0&0\end{psmallmatrix}$ on
$\KK\oplus\C$ is quasinilpotent and realizes $Q\oplus1$.
\end{enumerate}
\end{proposition}

\begin{proof}
To see that such vectors exist, note that a quasinilpotent operator $R$ on a nonzero space is not bounded below (if $\|Rv\|\ge\delta\|v\|$ then
$\|R^m\|\ge\delta^m$). The operators $T_S$ and $(T^S)^*$ are quasinilpotent, since $(T^S)^m=(T_Q^m)^S$; so they are not
bounded below, and hence $T_S^*$ and $T^S$ are not surjective. Thus each set $\{y:P_{\KK_S}y\in\ran T_S^*\}$ (resp.\
$\{x:P_{\KK\ominus\KK_S}x\in\ran T^S\}$) is a proper linear subspace of $\KK$, and a complex vector space is not a finite
union of proper subspaces. Quasinilpotence of $T$ is clear from the triangular form.

(a) Let $M\in\Lat T$. If $M\supseteq\C\oplus0$, then $M\ominus(\C\oplus0)\in\Lat T_Q$, which gives the elements
$\C\oplus\KK_S$. Otherwise $M\cap(\C\oplus0)=0$; if $M\ne0$, the closure of its projection to $\KK$ is some $\KK_S$ with
$S\ne\emptyset$, and $M=\{(\ip u\gamma,u):u\in\KK_S\}$ for some $\gamma\in\KK_S$ as in the previous proof. Invariance means
$\ip{T_Su}{\gamma}=\ip u{P_{\KK_S}y}$ for $u\in\KK_S$, i.e.\ $T_S^*\gamma=P_{\KK_S}y$, which is excluded.

(b) Let $M\in\Lat T$. If $M\subseteq\KK\oplus0$, then $M\in\Lat T_Q$. Otherwise $M\cap(\KK\oplus0)=\KK_S\oplus0$ for some
$S$, and $M=(\KK_S\oplus0)+\spn\{(g,1)\}$ with $g\perp\KK_S$. Invariance gives $T_Qg+x\in\KK_S$, i.e.\
$P_{\KK\ominus\KK_S}x=-T^Sg$, which is excluded unless $S=Q$; and $S=Q$ gives $M=\KK\oplus\C$.
\end{proof}

\begin{remark}\label{rem:BD}
Adding a least or greatest element is a special case of the ordinal sums $\alpha+\Lat A+\beta^*$ of Barr\'ia and Davidson
\cite{BD84} in the general form quoted in Section~\ref{sec:intro}, whose hypothesis is that $A$ and $A^*$ have cyclic
vectors. Proposition~\ref{prop:addtop} assumes quasinilpotence instead and controls the gap dimensions. Quasinilpotence
makes every $T_S$ fail to be bounded below. For this reason products of chains are built with equal spectra
(Proposition~\ref{prop:disjoint}): spectral separation would produce invertible pieces $T_S$.
\end{remark}

\subsection{Adjoining a disjoint chain}

\begin{definition}\label{def:K}
We consider triples $(P,T,c_*)$ where $P$ is a finite poset, $T$ is an operator on a Hilbert space given with a
decomposition $\bigoplus_{p\in P}\HH_p$ into nonzero subspaces, and $c_*\ge0$. For $S\in\cO(P)$ put $\HH_S=\bigoplus_{p\in S}\HH_p$,
$T_{(S)}=P_{\HH_S}T|_{\HH_S}$ and $T^{(S)}=P_{\HH\ominus\HH_S}T|_{\HH\ominus\HH_S}$. Let $\cKK$ be the smallest class of such
triples with the following properties.
\begin{enumerate}[label=(K\arabic*)]
\item $(\{p\},0,0)\in\cKK$, with $\HH_p=\C$.
\item $(C_n,\cJ_n(cA),c)\in\cKK$ for $n\ge1$ and $c>0$, with $C_n=\{p_1<\dots<p_n\}$ and $\HH_{p_k}=\ell^2\otimes\C e_k$.
\item Let $(Q,T_Q,c_*)\in\cKK$ with $T_Q$ acting on $\KK=\bigoplus_{q\in Q}\KK_q$. If $y\in\KK$ satisfies
$P_{\KK_S}y\notin\ran(T_{Q,(S)})^*$ for every nonempty $S\in\cO(Q)$, then
$(1\oplus Q,\begin{psmallmatrix}0&y^*\\0&T_Q\end{psmallmatrix},c_*)\in\cKK$, the new least element carrying $\C$. If $x\in\KK$
satisfies $P_{\KK\ominus\KK_S}x\notin\ran T_Q^{(S)}$ for every $S\in\cO(Q)$ with $S\ne Q$, then
$(Q\oplus1,\begin{psmallmatrix}T_Q&x\\0&0\end{psmallmatrix},c_*)\in\cKK$, the new greatest element carrying $\C$.
\item If $(P_1,T_1,c_*)\in\cKK$, $n\ge1$ and $c>c_*$, then $(P_1\sqcup C_n,T_1\oplus\cJ_n(cA),c)\in\cKK$, with the
decomposition of $T_1$ together with that of (K2).
\end{enumerate}
\end{definition}

The definition says nothing about $\Lat T$; that every $T$ in $\cKK$ realizes $P$ is Theorem~\ref{thm:K}. The number
$c_*$ records the largest scale used.

\begin{lemma}[power growth]\label{lem:PS}
For $(P,T,c_*)\in\cKK$ there is $C_T$ such that for $m\ge|P|$
\[
\|T^m\|\le C_T\,m^{|P|}c_*^m\max_{0\le s\le|P|}\|A^{m-s}\|
\]
(for $c_*=0$ this says $T^m=0$ for $m\ge|P|$).
\end{lemma}

\begin{proof}
We argue by induction along Definition~\ref{def:K}. In case (K2) we have $\|\cJ_n(cA)^m\|\le\sum_{s<n}\binom msc^{m-s}\|A^{m-s}\|$. Direct sums
take the maximum, and $c_*$ increases in (K4). In (K3),
$\begin{psmallmatrix}0&y^*\\0&T_Q\end{psmallmatrix}^m=\begin{psmallmatrix}0&y^*T_Q^{m-1}\\0&T_Q^m\end{psmallmatrix}$ and
$\begin{psmallmatrix}T_Q&x\\0&0\end{psmallmatrix}^m=\begin{psmallmatrix}T_Q^m&T_Q^{m-1}x\\0&0\end{psmallmatrix}$; each raises $|P|$ by
one. If $c_*=0$, only (K1) and (K3) were used, $T$ is strictly upper triangular with respect to a suitable ordering of
its $|P|$ one-dimensional summands, and $T^{|P|}=0$.
\end{proof}

\begin{proposition}\label{prop:disjoint}
Let $(P_1,T_1,c_*)\in\cKK$ with $T_1\in B(\KK_1)$, let $n\ge1$, $c>c_*$, and $T_2=\cJ_n(cA)$ on $\KK_2=\ell^2\otimes\C^n$.
Then every $M\in\Lat(T_1\oplus T_2)$ equals $(M\cap\KK_1)\oplus(M\cap\KK_2)$. Hence, if $T_1$ realizes $P_1$, then
$T_1\oplus T_2$ realizes $P_1\sqcup C_n$.
\end{proposition}

\begin{proof}
Let $M_i=M\cap\KK_i\in\Lat T_i$, and let $T_i'$ be the compression of $T_i$ to $\KK_i\ominus M_i$. The space
$\widetilde M=M\ominus(M_1\oplus M_2)$ is invariant under $T_1'\oplus T_2'$ and meets $\KK_1\ominus M_1$ and
$\KK_2\ominus M_2$ only in $0$. Hence $\widetilde M=\{(\Gamma z,z):z\in D(\Gamma)\}$ for a closed injective
$\Gamma:D(\Gamma)\to\KK_1\ominus M_1$ with $D(\Gamma)\subseteq\KK_2\ominus M_2$, $T_2'D(\Gamma)\subseteq D(\Gamma)$ and
$\Gamma T_2'=T_1'\Gamma$ on $D(\Gamma)$. We show $D(\Gamma)=0$.

The normalized powers of $cA$ are those of $A$, so Proposition~\ref{prop:jordan} applies to $B=cA$ by
Lemma~\ref{lem:persistent}: $M_2=\ell^2\otimes\spn(e_1,\dots,e_j)$ for some $j$, so $T_2'\cong\cJ_k(cA)$ with $k=n-j$, and we
may assume $k\ge1$. The closure of $D(\Gamma)$ is $\cJ_k(cA)$-invariant, hence equal to the span of the first $l$
coordinates for some $l\le k$; if $l=0$ we are done, and otherwise we replace $k$ by $l$ (the restriction of $\cJ_k(cA)$
to the first $l$ coordinates is $\cJ_l(cA)$) and assume $D(\Gamma)$ is dense.

Let $W$ be as in Corollary~\ref{cor:W}, along a subsequence of $(m_\ell)$. Put $m=m_\ell+k-1$ and
$\nu_m=\binom m{k-1}c^{m-k+1}\|A^{m_\ell}\|$. Since compressions to semi-invariant subspaces are multiplicative,
$\|T_1'^m\|\le\|T_1^m\|$, and Lemmas~\ref{lem:PS} and~\ref{lem:ratios} give
\[
\frac{\|T_1'^m\|}{\nu_m}\le C\,m^{|P_1|}\Bigl(\frac{c_*}{c}\Bigr)^m\max_{0\le s\le|P_1|}\frac{\|A^{m_\ell+k-1-s}\|}{\|A^{m_\ell}\|}\longrightarrow0 ,
\]
because each ratio is at most $1$ or at most some $C_r$. On the other hand
$\cJ_k(cA)^m=\sum_{s<k}\binom msc^{m-s}A^{m-s}\otimes J_k^s$; the term $s=k-1$ divided by $\nu_m$ is
$(A^{m_\ell}/\|A^{m_\ell}\|)\otimes J_k^{k-1}$, and the terms $s<k-1$ divided by $\nu_m$ are $O(m^{s-k+1})$ in norm, since
$\|A^{m_\ell+r}\|\le\|A^{m_\ell}\|$. Hence, along the same subsequence, $\cJ_k(cA)^m/\nu_m\to W\otimes J_k^{k-1}$ (WOT).

For $y=\sum_iy_i\otimes e_i\in D(\Gamma)$ the pairs
\[
\Bigl(\frac{\Gamma\cJ_k(cA)^my}{\nu_m},\ \frac{\cJ_k(cA)^my}{\nu_m}\Bigr)=\Bigl(\frac{T_1'^m\Gamma y}{\nu_m},\ \frac{\cJ_k(cA)^my}{\nu_m}\Bigr)
\]
lie in $\widetilde M$ and converge weakly to $(0,\ Wy_k\otimes e_1)$. As $\widetilde M$ is weakly closed,
$Wy_k\otimes e_1\in D(\Gamma)$ and $\Gamma(Wy_k\otimes e_1)=0$. Since $\Gamma$ is injective, $Wy_k=0$. The vectors $y_k$,
$y\in D(\Gamma)$, are dense in $\ell^2$, so $W=0$, contradicting Corollary~\ref{cor:W}.
\end{proof}

For example, for $0<c\ne1$ we get $\Lat(A\oplus cA)=\{L_1\oplus L_2:L_1,L_2\in\{0,\ell^2\}\}$. Indeed, this follows by
applying Proposition~\ref{prop:disjoint} to $(C_1,\min(1,c)A,\min(1,c))\in\cKK$ with $n=1$ and scale $\max(1,c)$, swapping
the summands if $c<1$. This holds although $A$ and $cA$ both have spectrum $\{0\}$.

\begin{theorem}\label{thm:K}
Let $(P,T,c_*)\in\cKK$. Then $T$ is quasinilpotent, every $\HH_S$ with $S\in\cO(P)$ is $T$-invariant, and $T$ realizes
$P$. Moreover, for every $(Q,T_Q,c_*)\in\cKK$ vectors $y$ and $x$ as in (K3) exist. The gap $\HH_p$ is one-dimensional for
the points introduced by (K1) and (K3) and infinite-dimensional for the points of the chains introduced by (K2) and (K4).
\end{theorem}

\begin{proof}
We proceed by induction along Definition~\ref{def:K}. For (K1) there is nothing to prove. For (K2), $\cJ_n(cA)$ is quasinilpotent as the
sum of the commuting operators $cA\otimes I$ (Lemma~\ref{lem:Abasic}) and $I\otimes J_n$, the spaces $\HH_S$ are the
$\ell^2\otimes\spn(e_1,\dots,e_k)$, and $\cJ_n(cA)$ realizes $C_n$ by Proposition~\ref{prop:jordan} applied to $B=cA$. For
(K3), the induction hypothesis says that $T_Q$ is quasinilpotent, that each $\KK_S$ is invariant, so that
$T_{Q,(S)}=T_Q|_{\KK_S}$, and that $T_Q$ realizes $Q$; Proposition~\ref{prop:addtop} gives the existence of $y$ and $x$,
quasinilpotence, and realization of $1\oplus Q$ and $Q\oplus1$. For (K4), $T_1\oplus\cJ_n(cA)$ is quasinilpotent, the
spaces $\HH_S$ are invariant, and Proposition~\ref{prop:disjoint} together with the induction hypothesis for $T_1$ and
(K2) gives realization of $P_1\sqcup C_n$.
\end{proof}

\begin{example}\label{ex:K}
The following lattices $\cO(P)$ are attainable on $\ell^2$ by Theorem~\ref{thm:K}:
\begin{enumerate}[label=(\roman*)]
\item $\cO(V)=1\oplus2^2$ with gaps $(1;1,\infty)$ (from (K1), (K4), (K3)) or $(1;\infty,\infty)$ (from (K2), (K4), (K3));
dually $\cO(\{b<a,\ c<a\})=2^2\oplus1$;
\item the Boolean lattices $2^k=\cO(\text{$k$-antichain})$ with all gaps infinite-dimensional, via $c_1A\oplus\dots\oplus
c_kA$ with $0<c_1<\dots<c_k$;
\item chains with an initial and a final run of one-dimensional gaps around a run of infinite-dimensional gaps;
\item iterates such as $1\oplus(\{p\}\sqcup C_n)\oplus1$ and $\bigl(1\oplus(P_1\sqcup C_n)\bigr)\sqcup C_{n'}$.
\end{enumerate}
The lattices in (i) and (iv) are not products of chains, so by Proposition~\ref{prop:dichotomy} they are attainable only
because transitive operators exist. The lattices
$\cO(P)$ for the poset $N=\{a<c,\ b<c,\ b<d\}$ and for the cube $P=2^3$, and the chain with gaps $(\infty,1,\infty)$, are
covered by Theorem~\ref{thm:distributive}, by a different construction.
\end{example}
\section{The pentagon}\label{sec:pentagon}

Throughout this section a \emph{pentagon} in $\Lat T$ means $\Lat T=\{0,\cA,\cB,\cC,\HH\}$ with $\cA\subsetneq\cB$ and $\cC$
incomparable to $\cA$ and $\cB$. Then the lattice operations force $\cB\cap\cC=0$ and
$\overline{\cA+\cC}=\overline{\cB+\cC}=\HH$.

\subsection{Constraints}

\begin{proposition}\label{prop:constraints}
Let $\Lat T=\{0,\cA,\cB,\cC,\HH\}$ be a pentagon, on any Hilbert space $\HH$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\dim\cA=\dim\cB^\perp=\dim\cC=\dim\cC^\perp=\infty$, and $\dim(\cB\ominus\cA)\in\{1,\infty\}$;
\item $\cA+\cC$ and $\cB+\cC$ are dense and not closed;
\item $T|_\cA$ is transitive and $\cA$ is separable and infinite-dimensional.
\end{enumerate}
\end{proposition}

\begin{proof}
For linear subspaces with $\cA\subseteq\cB$ the modular law $\cB\cap(\cA+\cC)=\cA+(\cB\cap\cC)$ holds. If $\cA+\cC$ were
closed, it would equal $\HH$, and then $\cB=\cA+(\cB\cap\cC)=\cA$; so $\cA+\cC$ is not closed. In particular
$\dim\cA=\infty$, since a finite-dimensional subspace plus a closed subspace is closed. If $\cB+\cC$ were closed, then
$\HH=\cB\dotplus\cC$ with a bounded projection onto $\cC$ along $\cB$ commuting with $T$; under the resulting
isomorphism $\HH\cong\cB\oplus\cC$ the sum $\cA+\cC$ corresponds to $\cA\oplus\cC$ and would be closed. Hence $\cB+\cC$
is not closed, and $\dim\cC=\infty$. Since $\Lat T^*=\{L^\perp:L\in\Lat T\}$ is again a pentagon, with $\cB^\perp\subset
\cA^\perp$ and $\cC^\perp$, the same arguments give $\dim\cB^\perp=\dim\cC^\perp=\infty$. The pairs $0\subset\cA$ and
$\cA\subset\cB$ are covering pairs, so Lemma~\ref{lem:gaps} gives the rest.
\end{proof}

Together with Proposition~\ref{prop:matrices} this proves Theorem~\ref{thmD}.

\subsection{A visibility criterion}

\begin{theorem}\label{thm:visibility}
Let $T\in B(\HH)$ have closed invariant subspaces $\cA\subsetneq\cB$ and $\cC$ with $\cB\cap\cC=0$ and $\overline{\cA+\cC}=\HH$.
Assume:
\begin{enumerate}[label=(\alph*)]
\item $\ker T=0$;
\item $\ran T\subseteq\cB+\cC$;
\item $T^{-1}(\cB)=\cB$ and $T^{-1}(\cC)=\cC$;
\item $\Lat(T|_\cB\oplus T|_\cC)=\{L_1\oplus L_2:L_1\in\{0,\cA,\cB\},\ L_2\in\{0,\cC\}\}$.
\end{enumerate}
Then $\Lat T=\{0,\cA,\cB,\cC,\HH\}$, a pentagon.
\end{theorem}

\begin{proof}
Let $\Psi:\cB\oplus\cC\to\HH$, $\Psi(b,c)=b+c$; it is bounded and injective. Let $N\in\Lat T$ and $L=\Psi^{-1}(N)$. Then
$L$ is closed and $(T|_\cB\oplus T|_\cC)$-invariant, and by (b), $T(N)\subseteq N\cap(\cB+\cC)=\Psi(L)$. By (d), $L$ is
one of six subspaces.
If $L=0$, then $T(N)=0$ and $N=0$ by (a).
If $L=\cA\oplus0$ or $L=\cB\oplus0$, then $T(N)\subseteq\cB$, so $N\subseteq T^{-1}(\cB)=\cB\subseteq\cB+\cC$, and
$N=N\cap(\cB+\cC)=\Psi(L)$, which is $\cA$ or $\cB$.
If $L=0\oplus\cC$, then $T(N)\subseteq\cC$, so $N\subseteq\cC$ and $N=\Psi(L)=\cC$.
If $L\supseteq\cA\oplus\cC$, then $N\supseteq\cA+\cC$, which is dense, so $N=\HH$.
The five subspaces are invariant and distinct: $\cA\ne0$ (otherwise $\cC=\HH$ and $\cB\cap\cC\ne0$), $\cB\ne\HH$ (otherwise
$\cC=0$ and $\cA=\HH$), and $\cC\notin\{0,\HH,\cA,\cB\}$ for similar reasons.
\end{proof}

Condition (c) says that the compressions of $T$ to $\cB^\perp$ and $\cC^\perp$ are injective. Hypothesis (b) is what
makes the argument work: every invariant subspace is determined by its intersection with $\cB+\cC$.

\subsection{A Hilbert hotel for operator ranges}
The next lemma belongs to the theory of operator ranges \cite{FW71}. We include its short proof for completeness.

\begin{lemma}\label{lem:hotel}
Let $A\in B(\HH_0)$ be injective with dense, non-closed range. Then there are $x_1\in\HH_0\setminus\ran A$ and a unitary $U$
on $\HH_0$ with
\[
U(\ran A)=\ran A\dotplus\C x_1=\ran M,\qquad M=[A,\ x_1]:\HH_0\oplus\C\to\HH_0,\quad M(a,s)=Aa+sx_1 .
\]
\end{lemma}

\begin{proof}
Scaling does not change ranges, so assume $\|A\|\le1$, and put $P=AA^*$. Then $P$ is injective, $\sigma(P)\subseteq[0,1]$,
and $MM^*=P+x_1\otimes x_1$ because $M^*h=(A^*h,\ip h{x_1})$. By Douglas' lemma it suffices to find $x_1\notin\ran A$ and
$U$ with $P+x_1\otimes x_1\asymp UPU^*$, because then $\ran M=\ran(UA)=U\ran A$.

We first replace $P$ by a dyadic model. Let $f(\lambda)=2^{-n}$ for $\lambda\in(2^{-n-1},2^{-n}]$, $n\ge0$, and $D=f(P)=\sum_n2^{-n}\Pi_n$,
where $\Pi_n$ is the spectral projection of $P$ for $(2^{-n-1},2^{-n}]$. Then $P\le D\le2P$. Infinitely many $\Pi_n$ are
nonzero, since otherwise $P$ would be bounded below, $A^*$ bounded below and $\ran A$ closed.

To choose $x_1$, pick $n_0<n_1<\cdots$ with $\Pi_{n_k}\ne0$ and $\lambda_k=2^{-n_k}$ satisfying
$\lambda_{k+1}\le4^{-(k+1)}\lambda_k$, and unit vectors $e_k\in\ran\Pi_{n_k}$. Put $t_0=1$ and $t_k=2^{k-1}$ for $k\ge1$, so
that $t_k=\sum_{j<k}t_j$ for $k\ge1$; put $\alpha_k=(\lambda_kt_k)^{1/2}$ and $x_1=\sum_k\alpha_ke_k$, which converges because
$\sum_k\lambda_kt_k<\infty$. By Douglas' lemma $\ran A=\ran P^{1/2}=\ran D^{1/2}$. If $x_1=D^{1/2}v$, then
$\ip v{e_k}=\lambda_k^{-1/2}\alpha_k=t_k^{1/2}$, which is not square-summable. So $x_1\notin\ran A$.

The subspace $E=\overline{\spn}\{e_k\}$ reduces $D$ and contains $x_1$, so
$D+x_1\otimes x_1=D|_{E^\perp}\oplus(\Lambda+\alpha\otimes\alpha)$ with $\Lambda=\operatorname{diag}(\lambda_k)$ and
$\alpha=x_1$. The operator $\Lambda+\alpha\otimes\alpha$ on $E$ is compact, positive and injective, so $E$ has an
orthonormal eigenbasis $(\varphi_k)$ for it.

We next locate the eigenvalues. Since every $\alpha_j\ne0$, no $\lambda_j$ is an eigenvalue of $\Lambda+\alpha\otimes\alpha$, and
$\mu>0$ is an eigenvalue if and only if $g(\mu)=1$, where $g(\mu)=\sum_j\alpha_j^2/(\mu-\lambda_j)$; the eigenspace is
then spanned by $(\mu-\Lambda)^{-1}\alpha$. The function $g$ is strictly decreasing on each interval
$(\lambda_k,\lambda_{k-1})$, from $+\infty$ to $-\infty$, and on $(\lambda_0,\infty)$ from $+\infty$ to $0$. Hence the
eigenvalues are simple, $\mu_0\in(\lambda_0,\lambda_0+\|\alpha\|^2]$, and for $k\ge1$ there is exactly one eigenvalue
$\mu_k\in(\lambda_k,\lambda_{k-1})$; let $\varphi_k$ be the corresponding unit eigenvector. For $k\ge1$ we have
$2\lambda_k\in(\lambda_k,\lambda_{k-1})$ and we estimate $g(2\lambda_k)$ term by term: for $j<k$, $\lambda_j\ge4^k\lambda_k$
and the term is $-\lambda_jt_j/(\lambda_j-2\lambda_k)\le-t_j$; for $j=k$ it equals $t_k$; for $j>k$ it is at most
$(\lambda_j/\lambda_k)t_j\le4^{-j}2^{j-1}=2^{-j-1}$. So $g(2\lambda_k)\le-\sum_{j<k}t_j+t_k+\frac14=\frac14<1$, and since $g$
decreases, $\mu_k<2\lambda_k$.

Finally, let $U_0$ be the unitary on $E$ defined by $U_0e_k=\varphi_k$. Both $U_0\Lambda U_0^*=\sum_k\lambda_k\varphi_k\otimes\varphi_k$ and
$\Lambda+\alpha\otimes\alpha=\sum_k\mu_k\varphi_k\otimes\varphi_k$ are diagonal in $(\varphi_k)$, and
$\lambda_k\le\mu_k\le c\lambda_k$ with $c=\max(2,\mu_0/\lambda_0)$. With $U=I_{E^\perp}\oplus U_0$,
\[
P+x_1\otimes x_1\asymp D+x_1\otimes x_1\asymp UDU^*\asymp UPU^* .
\]
The sum $\ran A+\C x_1$ is direct because $x_1\notin\ran A$.
\end{proof}

\begin{remark}
The bound $\mu_k<2\lambda_k$ is asymptotically sharp: numerically $\mu_k/\lambda_k\to2$. Also $\mu_0/\lambda_0\approx2.17$,
so the constant $\max(2,\mu_0/\lambda_0)$ cannot be replaced by $2$.
\end{remark}

\subsection{Disjointness of \texorpdfstring{$S_1$ and $2A$}{S1 and 2A}}

\begin{lemma}\label{lem:disjoint}
Let $A\in B(\HH_0)$, $\HH_0\cong\ell^2$, be transitive, and assume there are $m_n\to\infty$ such that
$(A^{m_n}/\|A^{m_n}\|)$ has a nonzero WOT cluster point and $\sup_n\|A^{m_n-1}\|/\|A^{m_n}\|<\infty$ (for instance $A$
built under (S), by Corollary~\ref{cor:W} and Lemma~\ref{lem:ratios}). Let $x_1\notin\ran A$, $S_1=\begin{psmallmatrix}A&x_1\\0&0\end{psmallmatrix}$
on $\KK=\HH_0\oplus\C$, and $|c|>1$. Then $\Lat S_1=\{0,\HH_0\oplus0,\KK\}$ and
\[
\Lat(S_1\oplus cA)=\{L_1\oplus L_2:\ L_1\in\Lat S_1,\ L_2\in\{0,\HH_0\}\}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:graph} with $B_2=0$ on $\C$, an invariant subspace of $S_1$ other than $0$, $\HH_0\oplus0$ and $\KK$
would be spanned by some $(g,1)$ with $Ag+x_1=0$, which is impossible; so $\Lat S_1=\{0,\HH_0\oplus0,\KK\}$. Let
$N\in\Lat(S_1\oplus cA)$, $N_1=N\cap(\KK\oplus0)\in\Lat S_1$ and $N_2=N\cap(0\oplus\HH_0)\in\{0,\HH_0\}$. If $N_2=\HH_0$, then
$N=N_1\oplus\HH_0$. Let $N_2=0$. The image of $N$ in $(\KK\ominus N_1)\oplus\HH_0$ under $P_{\KK\ominus N_1}\oplus I$ is closed,
because $N$ contains the kernel $N_1\oplus0$; it meets $(\KK\ominus N_1)\oplus0$ and $0\oplus\HH_0$ only in $0$. So it is the
graph $\{(\Gamma y,y):y\in D\}$ of a closed injective $\Gamma:D\to\KK\ominus N_1$, where $\overline D$ is $cA$-invariant,
hence $D$ is $0$ or dense, and $\Gamma(cAy)=S_1'\Gamma y$ with $S_1'$ the compression of $S_1$ to $\KK\ominus N_1$. We show
$D=0$.

If $N_1=\KK$ there is nothing to show. If $N_1=\HH_0\oplus0$, then $\KK\ominus N_1=\C$ and $S_1'=0$, as $\ran S_1\subseteq
\HH_0\oplus0$. A closed functional on a dense domain is bounded and everywhere defined, so $\Gamma=\ip\cdot\gamma$, and
$\Gamma\circ A=0$ with $\ran A$ dense gives $\Gamma=0$; injectivity forces $D=0$.

Let $N_1=0$ and suppose $D$ is dense. Pass to a subsequence of $(m_n)$ along which $A^m/\|A^m\|\to W\ne0$ (WOT) and
$(c/|c|)^m\to\omega_0$, and put $\nu_m=|c|^m\|A^m\|$. For $y\in D$ the pair $(S_1^m\Gamma y,(cA)^my)/\nu_m$ lies in the
graph. Since $S_1^m(a,s)=(A^ma+sA^{m-1}x_1,0)$, we get $\|S_1^m\Gamma y\|\le(1+C_1\|x_1\|)\|A^m\|\,\|\Gamma y\|$ with
$C_1=\sup_n\|A^{m_n-1}\|/\|A^{m_n}\|$, so $S_1^m\Gamma y/\nu_m\to0$ in norm. Meanwhile $(cA)^my/\nu_m\to\omega_0Wy$ weakly. The
graph is weakly closed, so $(0,\omega_0Wy)$ lies in it: $Wy\in D$ and $\Gamma Wy=0$. As $\Gamma$ is injective, $Wy=0$ for
all $y$ in the dense set $D$, so $W=0$, a contradiction.
\end{proof}

\begin{remark}
The same conclusion holds for $0<|c|<1$: one works with $\Gamma^{-1}$ on $\ran\Gamma$, which is $S_1$-invariant because
$S_1\Gamma y=\Gamma(cAy)$, so that its closure is a nonzero element of $\Lat S_1$ and contains $\HH_0\oplus0$; one then uses a
WOT limit of $A^{m-1}/\|A^m\|$ along a further subsequence.
\end{remark}

\subsection{The construction}

\begin{theorem}\label{thm:pentagon}
Let $A$ be built under (S) on $\HH_0=\ell^2$. Let $x_1$ and $U$ be as in
Lemma~\ref{lem:hotel}, $\KK=\HH_0\oplus\C$, $M=[A,\ x_1]:\KK\to\HH_0$, $J:\HH_0\to\KK$ the inclusion $a\mapsto(a,0)$,
$S_1=JM=\begin{psmallmatrix}A&x_1\\0&0\end{psmallmatrix}$, and
\[
\Wh=A^{-1}U^*M:\KK\to\HH_0 .
\]
Then $\Wh$ is bounded and invertible and $M\Wh^{-1}=UA$. On $\HH=\KK\oplus\HH_0=\HH_0\oplus\C\oplus\HH_0$ let
\[
T=\begin{pmatrix}S_1&2\Wh^{-1}-JU\\0&2A\end{pmatrix}.
\]
Then $\Lat T=\{0,\cA,\cB,\cC,\HH\}$ is a pentagon, where
\[
\cA=\HH_0\oplus0\oplus0,\qquad\cB=\HH_0\oplus\C\oplus0,\qquad\cC=\{(\Wh^{-1}h,\ Ah):h\in\HH_0\}=\{(k,\ U^*Mk):k\in\KK\}.
\]
Thus $\cC$ is the graph, over the first two summands, of the bounded operator $U^*M:\KK\to\HH_0$.
The gaps have dimensions $\dim\cA=\infty$, $\dim(\cB\ominus\cA)=1$, $\dim\cB^\perp=\infty$, $\dim\cC=\dim\cC^\perp=\infty$.
The restrictions and compressions to the five intervals are similar to $A$ (on $\cA$), $0$ (on $\cB\ominus\cA$), $2A$
(on $\cB^\perp$), $2A$ (on $\cC$) and $A$ (on $\cC^\perp$).
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:Abasic}, $A$ is injective with dense non-closed range, so Lemma~\ref{lem:hotel} applies.

We first verify that $\Wh$ is bounded and invertible. Since $U^*(\ran M)=\ran A$, $\Wh$ is well defined and onto $\HH_0$.
It is injective because $M$ is. Indeed, if $Aa+sx_1=0$ with $s\ne0$ then $x_1\in\ran A$, so $s=0$, and then $a=0$ since
$\ker A=0$. It is closed (if $k_j\to k$ and
$\Wh k_j\to h$, then $Ah=\lim U^*Mk_j=U^*Mk$), hence bounded by the closed graph theorem and invertible by the open
mapping theorem. From $A\Wh=U^*M$ we get $M\Wh^{-1}=UA$. Write $\Wh^{-1}y=(R_1y,\ip y\rho)$ with $R_1\in B(\HH_0)$ and
$\rho\in\HH_0$; then $T(a,s,y)=(Aa+sx_1+2R_1y-Uy,\ 2\ip y\rho,\ 2Ay)$.

We next check invariance. The inclusions $T\cA\subseteq\cA$ and $T\cB\subseteq\cA\subseteq\cB$ are clear, and from
$S_1\Wh^{-1}=JM\Wh^{-1}=JUA$ we obtain
\[
T(\Wh^{-1}h,Ah)=(JUAh+2\Wh^{-1}Ah-JUAh,\ 2A^2h)=(\Wh^{-1}(2Ah),\ A(2Ah)).
\]
The map $\Phi:h\mapsto(\Wh^{-1}h,Ah)$ is bounded below, so $\cC=\ran\Phi$ is closed, and $T\Phi=\Phi(2A)$; thus
$T|_\cC$ is similar to $2A$. Since $A\Wh=U^*M$, putting $k=\Wh^{-1}h$ gives $\cC=\{(k,U^*Mk):k\in\KK\}$.

Turning to the lattice relations, we have $\cB\cap\cC=0$ because $A$ is injective. For density of $\cA+\cC$, let $(\mu e,y)\perp\cA+\cC$,
where $e=(0,1)\in\KK$ and $\mu\in\C$. Orthogonality to $\cC$ gives $A^*y=-\mu\Wh^{-1*}e$. If $\mu\ne0$, then
$e\in\ran(\Wh^*A^*)=\ran((A\Wh)^*)=\ran(M^*U)=\ran M^*$; but $M^*a=(A^*a,\ip a{x_1})=e$ would force $A^*a=0$, so $a=0$,
and then $\ip a{x_1}=0\ne1$. Hence $\mu=0$, which gives $A^*y=0$ and thus $y=0$.

We now verify the hypotheses of Theorem~\ref{thm:visibility}.
(a) If $T(u,y)=0$ then $2Ay=0$, so $y=0$, and then $S_1u=0$, so $u=0$ (as $\ker S_1=\ker M=0$).
(b) $\cB+\cC=\KK\oplus\ran A$, and the last component of $T(u,y)$ is $2Ay\in\ran A$.
(c) If $T(u,y)\in\cB$ then $Ay=0$, so $y=0$. Next, $T(u,y)\in\cC$ means $2Ay=U^*M(S_1u+2\Wh^{-1}y-JUy)$. Since $MS_1=AM$, $M\Wh^{-1}=UA$ and $MJ=A$, the right side simplifies to $U^*AMu+2Ay-U^*AUy$, so the condition is $U^*A(Mu-Uy)=0$, i.e.\
$y=U^*Mu$, i.e.\ $(u,y)\in\cC$.
(d) $T|_\cB=S_1$ and $T|_\cC=\Phi(2A)\Phi^{-1}$, so $T|_\cB\oplus T|_\cC$ is similar to $S_1\oplus2A$ via $I\oplus\Phi$, and
Lemma~\ref{lem:disjoint} with $c=2$ gives (d).
Theorem~\ref{thm:visibility} now gives $\Lat T=\{0,\cA,\cB,\cC,\HH\}$.

Finally, for the gaps and interval operators, $\cB\ominus\cA=0\oplus\C\oplus0$ and $\cB^\perp=0\oplus0\oplus\HH_0$; the operators
there are $0$ and $2A$, and $T|_\cA=A$. For $\HH/\cC$, let $\Theta(k,y)=A\Wh k-y$, a bounded map of $\HH$ onto $\HH_0$
with kernel exactly $\cC$. Using $A\Wh=U^*M$, $MS_1=MJM=AM$ and $MJ=A$, we compute
\[
\Theta T(k,y)=U^*MS_1k+2Ay-U^*MJUy-2Ay=U^*AMk-U^*AUy=(U^*AU)\,\Theta(k,y).
\]
So the compression of $T$ to $\cC^\perp\cong\HH/\cC$ is similar to $U^*AU$, which is unitarily equivalent to $A$. In
particular $\dim\cC^\perp=\infty$, and $\dim\cC=\infty$ since $\cC\cong\HH_0$.
\end{proof}

\begin{remark}\label{rem:pentagon}
(i) The subspace $\cC$ has two graph descriptions. Over the first two summands it is the graph of the bounded operator
$U^*M$. Over the last summand, in the notation of Lemma~\ref{lem:graph}, it is the graph of the closed operator
$\Gamma=\Wh^{-1}A^{-1}=(U^*M)^{-1}$ on $D(\Gamma)=\ran A$, with values in $\KK$. Both components of $\Gamma$ are unbounded. For the $\HH_0$-component $Ah\mapsto R_1h$, since $\Wh^{-1}$ is
bounded below, $\|R_1h\|\ge\delta\|h\|$ for $h\perp\rho$ and some $\delta>0$, so boundedness would make $A$ bounded below on
$\rho^\perp$ and $\ran A$ closed. The $\C$-component
$Ah\mapsto\ip h\rho$ is a non-closable functional, as it must be: the compression of $T$ to $\cA^\perp$ is
$\begin{psmallmatrix}0&2\ip\cdot\rho\\0&2A\end{psmallmatrix}$, whose lattice is a three-element chain because
$\rho\notin\ran A^*$, which is the density statement proved above.
(ii) The construction uses a single transitive operator, and only the properties of $A$ listed in
Lemma~\ref{lem:disjoint} together with $0\in\sigma(A)$.
(iii) The pentagon has gap pattern $(\infty,1,\infty)$ along its long side. By Proposition~\ref{prop:constraints} the only
other possible pattern is $(\infty,\infty,\infty)$, which is realized in \cite{LG26}.
\end{remark}
\section{Test vectors and heterogeneous couplings}\label{sec:hetero}

Proposition~\ref{prop:split} shows that a commuting coupling between two differently scaled copies of $A$ produces an extra
invariant graph. Two incomparable gaps carrying the same operator are no better: if $p$ and $q$ are incomparable elements of a
poset and, under a fixed identification $\HH_p\cong\HH_q$, the compressions of $T$ to both gaps equal $A$, then the
diagonal $\{(z,z)\}$ of $\HH_p\oplus\HH_q$, together with everything strictly below
$p$ or $q$, is invariant whatever the couplings are. In this section the comparable gaps carry operators whose powers decay at
very different rates, and the coupling has rank one. Extra invariant graphs are then excluded with explicit test vectors built
from the finite blocks of \cite{A5}. Positive pairings found at a finite stage of a construction also drive the work of Liu and Guo \cite{LG26}. We instead use
them to control rank-one couplings between blocks.

\subsection{Operators with prescribed decay of powers}
\begin{lemma}\label{lem:decay}
Let $\rho_i>0$ for $i\ge1$. There is a transitive operator $B$ on $\ell^2$ with $\|B^i\|\le\rho_i$ for all $i\ge1$. Moreover $B$
can be taken of the form $\beta B'$ with $0<\beta\le1$ and $B'$ built by the recursion of \cite{A5} under (S), (Q) and any further
admissible upper bounds on its parameters.
\end{lemma}

\begin{proof}
Run the recursion for $B'$ and write $T_n'$, $d_n'$, $\varepsilon_n'$, $\tau_n'$ for its data. The first block $(K_1',T_1')$ is
fixed first, and $\beta$ (and, when $(\mathrm S_u)$ is imposed, the vector $u$) are chosen after it; pick $0<\beta\le\min(1,\min_{j<d_1'}\rho_j^{1/j})$. For $n\ge2$ impose, after $D_n'$ and the
multipliers are fixed and before $\varepsilon_n'$ is chosen, $\varepsilon_n'\le\min_{d_{n-1}'\le j<d_n'}\rho_j\beta^{-j}/4$, which
is admissible by (P6); and impose $\tau_{n+1}'\le\min_{j<d_n'}\rho_j\beta^{-j}/(4j)$, which is admissible by (P5). For
$d_{n-1}'\le j<d_n'$, (P1)--(P3) give $\|T_n'^{\,j}\|\le\|T_n'^{\,d_{n-1}'}\|=\varepsilon_n'\|y_n'\|\le2\varepsilon_n'$, and
(P4) gives $\|B'^j-\widehat T_n'^{\,j}\|\le2j\tau_{n+1}'$. Hence $\|B'^j\|\le\rho_j\beta^{-j}$, and also for $j<d_1'$ since $\|B'\|\le1$.
Put $B=\beta B'$; then $\Lat B=\Lat B'=\{0,\ell^2\}$.
\end{proof}

Transitive operators with prescribed decay of powers are also constructed in \cite{TM26}, with all powers transitive, and
quasinilpotent transitive operators satisfying decay conditions appear in \cite{Bad26,BCNR26}. We need the form of
Lemma~\ref{lem:decay}, in which $B'$ comes from the recursion of \cite{A5}, so that the test vectors below are available.

\subsection{Test vectors}
Let $A$ be built under (S). Fix $u\in K_1\setminus\ran T_1$, for instance the cyclic vector of $T_1$, and recall the exponents
$m_n$ and the numbers $b_n=\|T_n^{m_n}\|$ from the proof of Lemma~\ref{lem:persistent}.

\begin{lemma}\label{lem:testvectors}
For every $n\ge1$, $u^{(n)}\notin\ran T_n$. Consequently, for $n\ge2$ and $1\le t\le m_n-1$ there is a unique
$\psi_n^{(t)}\in K_n$ with $\psi_n^{(t)}\perp\ran T_n^{m_n}$ and $\ip{T_n^ju^{(n)}}{\psi_n^{(t)}}=\delta_{j,m_n-t}\,b_n$ for
$0\le j<m_n$. Moreover $\psi_n^{(t)}=(T_n^*)^{t-1}\psi_n^{(1)}$, so $\|\psi_n^{(t)}\|\le\|\psi_n^{(1)}\|$.
\end{lemma}

\begin{proof}
We use (P7). In the basis $(g_{ij})$ of $K_n$, $T_n$ maps each $g_{ij}$ to $g_{i+1,j}$ or to $\varepsilon_ng_{0,j+1}$, so
$\ran T_n$ is spanned by the $g_{ij}$ with $(i,j)\ne(0,0)$. Let $\lambda_n$ be the functional vanishing on $\ran T_n$ with
$\lambda_n(g_{00})=1$; at level $n-1$, $\lambda_{n-1}$ vanishes on $\ran T_{n-1}$ and takes the value $1$ at the cyclic
vector $e$ of $T_{n-1}$. For $w=\sum_ac_aT_{n-1}^ae$ in $K_{n-1}$ we have $[w]_0=\sum_ac_ag_{a,0}$, so
$\lambda_n([w]_0)=c_0=\lambda_{n-1}(w)$, while $\lambda_n([w]_{D_n-1})=0$ since the last slot lies in $\ran T_n$. Hence
$\lambda_n(w^{(n)})=\lambda_{n-1}(w)/\sqrt2$, and by induction $\lambda_n(u^{(n)})\ne0$. The space $K_n/\ran T_n^{m_n}$ has
basis $(T_n^jg_{00})_{j<m_n}$, and the classes of $T_n^ju^{(n)}$ form a triangular system with diagonal
$\lambda_n(u^{(n)})\ne0$, hence a basis. The prescribed values define a functional on this quotient, represented by a unique
vector of $(\ran T_n^{m_n})^\perp$. The formula for $\psi_n^{(t)}$ follows by checking the defining relations, since
$T_n^*$ preserves $(\ran T_n^{m_n})^\perp=\ker T_n^{*m_n}$.
\end{proof}

We strengthen (S) to
\[
(\mathrm S_u)\qquad \tau_k\le\frac{\eta_k'\kappa_{k-1}}{4d_{k-1}+6},\qquad
\eta_k'=\min\Bigl(\eta_k,\ \frac{2^{-k}}{1+(1+\|u\|)\max_{2\le n<k}\|\psi_n^{(1)}\|}\Bigr)\quad(k\ge3),
\]
with $\eta_2'=\eta_2$. Each $\psi_n^{(1)}$ is computed from the block $(K_n,T_n)$, so $(\mathrm S_u)$ is admissible by (P5), and it
implies (S). By Lemma~\ref{lem:ratios} and a diagonal argument, there is a subsequence of $(m_n)$ along which
$A^{m_n-s}/\|A^{m_n}\|$ converges in the weak operator topology to some $W_{(s)}$, for every $s\ge0$. Then $W_{(0)}=W$ is a
cluster point as in Corollary~\ref{cor:W}, $AW_{(s+1)}=W_{(s+1)}A=W_{(s)}$, and $\|W_{(s)}\|\le C_s$.

\begin{lemma}\label{lem:W2}
Let $A$ be built under $(\mathrm S_u)$. For $n\ge2$:
\begin{enumerate}[label=(\alph*)]
\item $\|W^*\psi_n^{(t)}\|\le2^{3-n}$ for $1\le t\le m_n-1$;
\item $|\ip{W_{(s)}u}{\psi_n^{(t)}}-\delta_{st}|\le4\cdot2^{-n}$ for $1\le s,t\le m_n-2$;
\item $|\ip{W_{(s)}u}{\psi_n^{(t)}}|\le C_s\|u\|\,\|\psi_n^{(1)}\|$ for all $s\ge1$.
\end{enumerate}
In particular $u\notin\ran A$.
\end{lemma}

\begin{proof}
Write $\psi=\psi_n^{(t)}$ and $\psi^{(k)}$ for its image in $K_k$, $k\ge n$. For $k>n$ let $S=T_k$ and
$i=m_{k-1}-2$, so that $T_k^{m_k}=\varepsilon_k^2S^iy^2$ by (P1). By (P3), $(x^iZ^2)^*=(E_++E_-)(x^*)^{i+2}$, which maps the
image of $\varphi\in K_{k-1}$ to the image of $(T_{k-1}^*)^{m_{k-1}}\varphi$, and $\|S^iy^2-x^iZ^2\|\le(4i+6)\tau_k\le\eta_k'\kappa_{k-1}$.

(a) Put $R_k=(T_k^{m_k})^*\psi^{(k)}$; then $R_n=0$. The above gives $R_k=\varepsilon_k^2(R_{k-1}'+e_k)$, where $R'_{k-1}$ is the
image of $R_{k-1}$ and $\|e_k\|\le\eta_k'\kappa_{k-1}\|\psi\|$. As in the proof of Lemma~\ref{lem:persistent},
$|\varepsilon_k^{-2}b_k-b_{k-1}|\le\eta_k'b_{k-1}$, and $\kappa_{k-1}\le b_{k-1}$. Hence $r_k=\|R_k\|/b_k$ satisfies
$r_k\le(r_{k-1}+\eta_k'\|\psi\|)/(1-\eta_k')$, and $\eta_k'\|\psi\|\le2^{-k}$ gives $r_k\le2^{1-n}$. By (P4) and $(\mathrm S_u)$,
$\|A^{m_k}-\widehat T_k^{\,m_k}\|\le2m_k\tau_{k+1}\le\eta_{k+1}'b_k$, and $\widehat T_k^{\,*}$ acts on $K_k$ as $T_k^*$, since $K_k$ reduces $\widehat T_k$. Indeed, the map $B\mapsto\widehat B$
of (P4) is an isometric unital homomorphism and hence a $*$-homomorphism, as contractive idempotents are orthogonal
projections and projections span $B(K_k)$. So $\|A^{m_k*}\psi\|/\|A^{m_k}\|\le2(r_k+2^{-k-1})\le2^{3-n}$, and (a) follows by weak lower
semicontinuity of the norm.

(b) Fix $s$ and put $a_k=\ip{T_k^{m_k-s}u^{(k)}}{\psi^{(k)}}$, so $a_n=\delta_{st}b_n$. For $k>n$, $m_k-s=2d_{k-1}+i'$ with
$i'=m_{k-1}-2-s\ge m_n-2-s\ge0$; the same estimate with $i'$ in place of $i$ gives $a_k=\varepsilon_k^2(a_{k-1}+\vartheta_k)$ with
$|\vartheta_k|\le\eta_k'\kappa_{k-1}\|u\|\|\psi\|\le2^{-k}b_{k-1}$. The ratios $q_k=a_k/b_k$ satisfy
$|q_k-q_{k-1}|\le(|q_{k-1}|\eta_k'+2^{-k})/(1-\eta_k')$, so inductively $|q_k|\le2$ and
$|q_k-\delta_{st}|\le4\cdot2^{-n}$. Passing from $\widehat T_k$ to $A$ costs at most $2^{-k-1}b_k$, and
$\ip{W_{(s)}u}{\psi}=\lim_k\ip{A^{m_k-s}u}{\psi}/\|A^{m_k}\|$ along the subsequence. (c) is the bound $\|W_{(s)}\|\le C_s$
together with Lemma~\ref{lem:testvectors}. Finally, if $u=Ah$, then $\ip{W_{(1)}u}{\psi_n^{(1)}}=\ip{Wh}{\psi_n^{(1)}}=\ip h{W^*\psi_n^{(1)}}\to0$,
contradicting (b).
\end{proof}

\begin{remark}[scaling]\label{rem:scaling}
Let $A=\beta A'$ with $0<\beta\le1$ and $A'$ built under $(\mathrm S_u)$. Along the subsequence chosen for $A'$,
$A^{m_n-s}/\|A^{m_n}\|=\beta^{-s}A'^{m_n-s}/\|A'^{m_n}\|$ converges to $W_{(s)}=\beta^{-s}W'_{(s)}$, and the constants
$C_s=\sup\{\|A^{m_n-s}\|/\|A^{m_n}\|:m_n\ge s\}$ of $A$ equal $\beta^{-s}C'_s$, where primes refer to $A'$. With the test
vectors $\psi_n^{(t)}$ of $A'$, Lemma~\ref{lem:W2} holds for $A$ with (b) replaced by
$|\beta^s\ip{W_{(s)}u}{\psi_n^{(t)}}-\delta_{st}|\le4\cdot2^{-n}$, while (a), (c) and $u\notin\ran A$ hold as stated. Since
$\|A'\|\le1$, we have $C'_s\ge1$, hence $\beta^{-s}\le C_s$.
\end{remark}

\subsection{Dual test vectors}
The test vectors of Lemma~\ref{lem:W2} detect the coefficients of a vector along the orbit of $u$. For couplings
\emph{out of} a block we need the transposed statement. The construction is not symmetric under adjoints, and the one
asymmetric ingredient we need is the position of the kernel. Let $k_0=1\in K_0$.

\begin{lemma}\label{lem:kerTn}
For $n\ge1$, $\ker T_n=\C k_n$ with $k_n=[k_{n-1}]_{D_n-1}$. Consequently, for $v\in K_1$ we have
$v^{(n)}\notin\ran T_n^*$ for all $n\ge1$ if and only if $v\notin\ran T_1^*$.
\end{lemma}

\begin{proof}
By (P7), $T_n$ is a single nilpotent Jordan chain on $K_n$, so $\ker T_n=\C g_{d-1,D_n-1}$ with $d=d_{n-1}$. A word in the
definition of $y_n$ that starts in slot $0$ and ends in slot $j$ after $D_n-1$ steps has $D_n-1-j$ factors $T_{n-1}$.
Hence every slot $j<D_n-1$ of $y_n^{D_n-1}[e]_0$ carries a factor $T_{n-1}$ and is annihilated by $x^{d-1}$, while slot
$D_n-1$ carries $\tau_n^{D_n-1}e$. So $g_{d-1,D_n-1}=\tau_n^{D_n-1}[T_{n-1}^{d-1}e]_{D_n-1}$, and $T_{n-1}^{d-1}e$ spans
$\ker T_{n-1}$ because $e$ is cyclic. Since slots $0$ and $D_n-1$ are distinct,
$\ip{v^{(n)}}{[k_{n-1}]_{D_n-1}}=\ip{v^{(n-1)}}{k_{n-1}}/\sqrt2$, and $\ran T_n^*=(\ker T_n)^\perp$.
\end{proof}

Fix $v\in K_1\setminus\ran T_1^*$, for instance $v=k_1$. By Lemma~\ref{lem:kerTn} and since $T_n^*$ is a single nilpotent
Jordan chain, $v^{(n)}$ is a cyclic vector of $T_n^*$, so the classes of $T_n^{*j}v^{(n)}$, $0\le j<m_n$, form a basis of
$K_n/\ran T_n^{*m_n}$, which has dimension $m_n<d_n$. As $(\ran T_n^{*m_n})^\perp=\ker T_n^{m_n}$, for $n\ge2$ and $1\le
t\le m_n-1$ there is a unique $\varphi_n^{(t)}\in\ker T_n^{m_n}$ with $\ip{T_n^{*j}v^{(n)}}{\varphi_n^{(t)}}=\delta_{j,m_n-t}\,b_n$
for $0\le j<m_n$. Moreover, $\varphi_n^{(t)}=T_n^{t-1}\varphi_n^{(1)}$, because for $j+t-1<m_n$ the pairing is $\delta_{j+t-1,m_n-1}b_n$,
and for $j+t-1\ge m_n$ it vanishes since $T_n^{*(j+t-1)}v^{(n)}\in\ran T_n^{*m_n}$. By (P2),
$\|\varphi_n^{(t)}\|\le\|\varphi_n^{(1)}\|$. We
strengthen (S) to
\[
(\mathrm S^*_v)\qquad \tau_k\le\frac{\eta^*_k\kappa_{k-1}}{4d_{k-1}+6},\qquad
\eta^*_k=\min\Bigl(\eta_k,\ \frac{2^{-k}}{1+(1+\|v\|)\max_{2\le n<k}\|\varphi_n^{(1)}\|}\Bigr)\quad(k\ge3),
\]
with $\eta^*_2=\eta_2$. This is admissible by (P5), provided $v$ is fixed after $(K_1,T_1)$ and before $\tau_3$, and it
implies (S). It is imposed together with $(\mathrm S_u)$ by requiring $\tau_k\le\min(\eta'_k,\eta^*_k)\kappa_{k-1}/(4d_{k-1}+6)$;
then Lemmas~\ref{lem:W2} and~\ref{lem:W2star} hold for the same limits $W_{(s)}$.

\begin{lemma}\label{lem:W2star}
Let $A$ be built under $(\mathrm S^*_v)$. For $n\ge2$:
\begin{enumerate}[label=(\alph*$^*$)]
\item $\|W\varphi_n^{(t)}\|\le2^{3-n}$ for $1\le t\le m_n-1$;
\item $|\ip{W_{(s)}\varphi_n^{(t)}}{v}-\delta_{st}|\le4\cdot2^{-n}$ for $1\le s,t\le m_n-2$;
\item $|\ip{W_{(s)}\varphi_n^{(t)}}{v}|\le C_s\|v\|\,\|\varphi_n^{(1)}\|$ for all $s\ge1$.
\end{enumerate}
In particular $v\notin\ran A^*$. For $A=\beta A'$ with $A'$ built under $(\mathrm S^*_v)$ and the vectors of $A'$, (a$^*$),
(c$^*$) and $v\notin\ran A^*$ hold as stated ($\ran A^*=\ran A'^*$), and (b$^*$) holds with
$\beta^s\ip{W_{(s)}\varphi_n^{(t)}}{v}$ in place of $\ip{W_{(s)}\varphi_n^{(t)}}{v}$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{lem:W2} with $T_k$ and $T_k^*$ exchanged, and use its notation: for $k>n$, $S=T_k$,
$y=y_k$, $Z=Z_k$ and $i=m_{k-1}-2$; $\varphi=\varphi_n^{(t)}$, and $\varphi^{(k)}$ is its image in $K_k$. By (P1),
$T_k^{m_k}=\varepsilon_k^2S^iy^2$, and $\|S^iy^2-x^iZ^2\|\le(4i+6)\tau_k\le\eta^*_k\kappa_{k-1}$. By (P3),
$x^iZ^2=x^{i+2}(E_++E_-)$, which maps the image $w^{(k)}$ of $w\in K_{k-1}$ to the image of $T_{k-1}^{m_{k-1}}w$.

(a$^*$) Let $R_k=T_k^{m_k}\varphi^{(k)}$; then $R_n=0$ because $\varphi\in\ker T_n^{m_n}$, and
$R_k=\varepsilon_k^2(R_{k-1}'+e_k)$, where $R'_{k-1}$ is the image of $R_{k-1}$ and $\|e_k\|\le\eta^*_k\kappa_{k-1}\|\varphi\|$
with $\eta^*_k\|\varphi\|\le2^{-k}$. The estimates in the proof of Lemma~\ref{lem:W2}(a) now give (a$^*$).

(b$^*$) Fix $s$ and let $a_k=\ip{T_k^{m_k-s}\varphi^{(k)}}{v^{(k)}}$. Then $a_n=\overline{\ip{T_n^{*(m_n-s)}v^{(n)}}{\varphi}}
=\delta_{st}b_n$. For $k>n$ we have $m_k-s=2d_{k-1}+i'$ with $i'=m_{k-1}-2-s\ge0$, and the same estimate with $i'$ in
place of $i$ gives $a_k=\varepsilon_k^2(a_{k-1}+\vartheta_k)$ with $|\vartheta_k|\le\eta^*_k\kappa_{k-1}\|v\|\|\varphi\|\le
2^{-k}b_{k-1}$. As in the proof of Lemma~\ref{lem:W2}(b), $|a_k/b_k-\delta_{st}|\le4\cdot2^{-n}$, and passing from
$\widehat T_k$ to $A$ costs at most $\eta^*_{k+1}\|v\|\|\varphi\|b_k\le2^{-k-1}b_k$.

(c$^*$) follows from $\|W_{(s)}\|\le C_s$ and $\|\varphi_n^{(t)}\|\le\|\varphi_n^{(1)}\|$. If $v=A^*h$, then
$\ip{W_{(1)}\varphi_n^{(1)}}{v}=\ip{W\varphi_n^{(1)}}h\to0$, contradicting (b$^*$). The scaling is as in
Remark~\ref{rem:scaling}.
\end{proof}

Thus a block built under $(\mathrm S_u)$ and $(\mathrm S^*_v)$ has test vectors for couplings into it, along $u$, and for
couplings out of it, along $v$.
\subsection{A heterogeneous three-element chain}
\begin{theorem}\label{thm:hetero}
Let $A$ be built under $(\mathrm S_u)$, and put
\[
\rho_i=2^{-i}\min\Bigl\{\frac1{1+C_{i+1}},\ \theta_i,\ \frac1{1+C_{i+1}\max\{\|\psi_n^{(1)}\|:\ n\ge2,\ m_n\le i+2\}}\Bigr\},
\]
where $\theta_i=\|A^i\|$ if $i\in\{m_n\}$ and $\theta_i=1$ otherwise, and the empty maximum is $0$. Let $B$ be a transitive
operator on a separable infinite-dimensional space $\HH_2$ with $\|B^i\|\le\rho_i$ for all $i\ge1$ (Lemma~\ref{lem:decay}), and
let $v\in\HH_2\setminus\{0\}$. Then $\Lat\begin{psmallmatrix}A&u\otimes v^*\\0&B\end{psmallmatrix}=\{0,\ell^2\oplus0,
\ell^2\oplus\HH_2\}$, where $(u\otimes v^*)z=\ip zvu$.
\end{theorem}

\begin{proof}
Otherwise Lemma~\ref{lem:graph} gives a closed $\Gamma$ with dense $B$-invariant domain $D$ and
$\Gamma Bz-A\Gamma z=\ip zvu$ for $z\in D$. Iterating, $\Gamma(B^mz)=A^m\Gamma z+\sum_{j<m}\ip{B^jz}vA^{m-1-j}u$. Divide the
vector $(\Gamma(B^mz),B^mz)$ of the graph by $\|A^m\|$, with $m=m_k$ along the subsequence. The second component tends to $0$,
since $\|B^{m_k}\|\le2^{-m_k}\|A^{m_k}\|$. In the first, $A^m\Gamma z/\|A^m\|\to W\Gamma z$ weakly, and the sum tends weakly
to $Kz=\sum_{j\ge0}\ip{B^jz}vW_{(j+1)}u$ by dominated convergence: the $j$-th term is at most $\rho_jC_{j+1}\|z\|\|v\|\|u\|$ for
$j\ge1$. The graph is weakly closed, so $W\Gamma z=-Kz$.

Take $z\in D$ with $c_0=\ip zv\ne0$ and put $c_j=\ip{B^jz}v$. On the one hand
$|\ip{Kz}{\psi_n^{(1)}}|=|\ip{\Gamma z}{W^*\psi_n^{(1)}}|\le2^{3-n}\|\Gamma z\|$ by Lemma~\ref{lem:W2}(a). On the other hand,
by Lemma~\ref{lem:W2}(b),(c),
\[
\ip{Kz}{\psi_n^{(1)}}=c_0\bigl(1+O(2^{-n})\bigr)+O(2^{-n})\|z\|\|v\|\sum_j\rho_j
+O\Bigl(\|z\|\|v\|\|u\|\sum_{j\ge m_n-2}2^{-j}\Bigr),
\]
using $\rho_jC_{j+1}\|\psi_n^{(1)}\|\le2^{-j}$ when $m_n\le j+2$. Letting $n\to\infty$ gives $c_0=0$, a contradiction.
\end{proof}

\begin{remark}\label{rem:separation}
For $A$ and $B$ as in Theorem~\ref{thm:hetero} there is no nonzero bounded $X$ with $AX=XB$ or $XA=BX$. In the first case
$A^{m}X/\|A^{m}\|=XB^{m}/\|A^{m}\|$ tends to $WX$ weakly and to $0$ in norm along the subsequence, so $WX=0$ and $X=0$; in the
second, $XA^m/\|A^m\|\to XW$ weakly while $\|B^mX\|/\|A^m\|\to0$, so $XW=0$ and $X=0$ as $\ran W$ is dense. This is the
opposite of the situation of Proposition~\ref{prop:split}, where the coupling commutes with the diagonal blocks.
\end{remark}

\section{Gap dimensions}\label{sec:gaps}

Every gap of a finite $\Lat T$ has dimension $1$ or $\infty$ (Lemma~\ref{lem:gaps}). For a covering pair $a\lessdot b$ in
$\Lat T$ we write $\delta(a\lessdot b)=\dim(b\ominus a)$ and speak of $1$-covers and $\infty$-covers. Liu and Guo \cite{LG26}
realize every finite lattice with all gaps infinite-dimensional by a quasinilpotent operator. In this section we study which
assignments of the values $1$ and $\infty$ can occur. For $a\le b$ in $\Lat T$ let $T_{[a,b]}$ be the compression of $T$ to $b\ominus a$; a
closed $K\subseteq b\ominus a$ is $T_{[a,b]}$-invariant if and only if $a\oplus K\in\Lat T$, so $\Lat T_{[a,b]}$ is isomorphic
to the interval $[a,b]$.

\subsection{Necessary conditions}
If $x\lessdot x'$ is a $1$-cover, the compression of $T$ to the line $x'\ominus x$ is multiplication by a scalar $\lambda$, the
\emph{eigenvalue} of the cover; equivalently, $(T-\lambda)x'\subseteq x$. Compressions of a quasinilpotent operator to the spaces
$b\ominus a$ are quasinilpotent, since $(T^m)_{[a,b]}=(T_{[a,b]})^m$, so for quasinilpotent $T$ every $1$-cover has
eigenvalue $0$.

\begin{theorem}\label{thm:nec}
Let $T\in B(\HH)$ with $\Lat T$ finite, and let $x\lessdot x'$ be a $1$-cover in $\Lat T$ with eigenvalue $\lambda$.
\begin{enumerate}[label=(\alph*)]
\item Let $y\in\Lat T$ with $x\le y$ and $x'\not\le y$. Then no $1$-cover in $[x,y]$ has eigenvalue $\lambda$, and
$(w,0)\mapsto w$, $(w,1)\mapsto w\vee x'$ is a lattice isomorphism of $[x,y]\times2$ onto $[x,x'\vee y]$, in which every
$w\lessdot w\vee x'$ is a $1$-cover with eigenvalue $\lambda$.
\item Let $z\in\Lat T$ with $z\le x'$ and $z\not\le x$. Then no $1$-cover in $[z,x']$ has eigenvalue $\lambda$, and
$(w,1)\mapsto w$, $(w,0)\mapsto w\wedge x$ is a lattice isomorphism of $[z,x']\times2$ onto $[x\wedge z,x']$, in which every
$w\wedge x\lessdot w$ is a $1$-cover with eigenvalue $\lambda$.
\end{enumerate}
In particular, if $T$ is quasinilpotent, every cover in $[x,y]$ and in $[z,x']$ is an $\infty$-cover.
\end{theorem}

\begin{proof}
Replacing $T$ by $T-\lambda$ we may assume $\lambda=0$. Write $x'=x\oplus\C e$; then $Te\in x$.

(a) Since $\dim(x'\ominus x)=1$ and $x'\not\le y$, we have $x'\cap y=x$, and $x'\vee y=y+\C e$. Put $e'=e-P_ye\ne0$. As $e\perp x$
and $x\subseteq y$, $P_ye\in y\ominus x$, and $x'\vee y=y\oplus\C e'$. On $V=(x'\vee y)\ominus x=(y\ominus x)\oplus\C e'$, written
as $(y\ominus x)\oplus\C$ via the coefficient of $e'$, the compression of $T$ is
$\begin{psmallmatrix}T'&f\\0&0\end{psmallmatrix}$ with $T'=T_{[x,y]}$ and $f=P_{y\ominus x}Te'$; the corner is $0$ because
$Te'=Te-TP_ye\in y$. The invariant subspaces of this operator are the spaces $L\oplus0$ with $L\in\Lat T'$, and the spaces
$N_{L,g}=(L\oplus0)+\C(g\oplus1)$ with $L\in\Lat T'$, $g\in(y\ominus x)\ominus L$ and $T'_Lg=-f_L$, where $T'_L$ and $f_L$ are
the compressions of $T'$ and $f$ to $(y\ominus x)\ominus L$; different pairs $(L,g)$ give different spaces. Since
$x'\ominus x=\C e=\C(P_ye\oplus1)$ is invariant, $g_0=P_ye$ solves $T'g_0=-f$, and then $g_L=P_{(y\ominus x)\ominus L}\,g_0$
solves $T'_Lg=-f_L$ for every $L$, because $T'P_Lg_0\in L$. If $T'_Lh=0$ for some $h\ne0$, the spaces $N_{L,g_L+\mu h}$,
$\mu\in\C$, would be infinitely many elements of $[x,x'\vee y]$. Hence $\ker T'_L=0$ for every $L\ne y\ominus x$. A $1$-cover
$L\lessdot L\oplus\C h$ in $\Lat T'$ with eigenvalue $0$ would give $T'_Lh=0$; this proves the first claim. It also shows that
the spaces of the second kind are exactly the spaces $N_{L,g_L}=L+\C e$, one for each $L$, and $(L+\C e)\cap(y\ominus x)=L$.
In $\Lat T$ this says that $[x,x'\vee y]$ consists of the $w\in[x,y]$ and the $w\vee x'=w+\C e$ with $w\in[x,y]$, and that
$(w\vee x')\cap y=w$. Hence $w\le w'\vee x'$ if and only if $w\le w'$, $w\vee x'\le w'\vee x'$ if and only if $w\le w'$, and
$w\vee x'\le w'$ never holds, as $e\notin y$. This is the stated isomorphism.

(b) We have $\Lat T^*=\{m^\perp:m\in\Lat T\}$, the gap between $b^\perp\subseteq a^\perp$ is $b\ominus a$, and the
compression of $T^*$ to it is the adjoint of that of $T$. Apply (a) to $T^*$, the $1$-cover $x'^\perp\lessdot x^\perp$ with
eigenvalue $\bar\lambda$, and $y=z^\perp$; here $x'^\perp\le z^\perp$, $x^\perp\not\le z^\perp$ and
$x^\perp\vee z^\perp=(x\wedge z)^\perp$.
\end{proof}

\begin{corollary}\label{cor:nec}
Let $T\in B(\HH)$ with $\dim\HH=\infty$ and $\Lat T$ finite.
\begin{enumerate}[label=(\alph*)]
\item Every maximal chain of $\Lat T$ contains an $\infty$-cover. If one maximal chain of an interval $[a,b]$ consists of
$1$-covers, so do all maximal chains of $[a,b]$.
\item No element of $\Lat T$ has two distinct upper covers, or two distinct lower covers, that are $1$-covers with the same
eigenvalue.
\item If $\Lat T\cong\NF$, only the middle cover of the long side can be a $1$-cover.
\item In an interval of $\Lat T$ isomorphic to $M_k$ with $k\ge3$, every cover is an $\infty$-cover.
\item If $\Lat T\cong\cO(P)$, then the dimension of the gap of a cover $S\lessdot S\cup\{p\}$, and its eigenvalue if it is
one-dimensional, depend only on $p$; and incomparable elements of $P$ with one-dimensional gaps have different eigenvalues.
\end{enumerate}
If $T$ is quasinilpotent, then no element of $\Lat T$ has two distinct $1$-covers above it or below it, every interval all of
whose covers are $1$-covers is a chain, and in (e) the elements of $P$ with one-dimensional gaps form a chain.
\end{corollary}

\begin{proof}
(a) Along a maximal chain of $[a,b]$ the gap dimensions add up to $\dim(b\ominus a)$, and each is $1$ or $\infty$. (b) If
$x\lessdot x'$ and $x\lessdot x''$ were distinct $1$-covers with eigenvalue $\lambda$, Theorem~\ref{thm:nec}(a) with $y=x''$
would say that $x\lessdot x''$ does not have eigenvalue $\lambda$; the dual statement follows from Theorem~\ref{thm:nec}(b).
(c) In the notation of Section~\ref{sec:pentagon}, if $0\lessdot\cA$ were a $1$-cover, Theorem~\ref{thm:nec}(a) with $y=\cC$
would give $\NF=[0,\cA\vee\cC]\cong[0,\cC]\times2=2^2$. For $0\lessdot\cC$ take $y=\cA$, and for $\cB\lessdot\HH$ and
$\cC\lessdot\HH$ use Theorem~\ref{thm:nec}(b) with $z=\cC$ and $z=\cB$, respectively. (d) If $x\lessdot a$ were a $1$-cover
onto an atom $a$ of the interval, and $b$ another atom, Theorem~\ref{thm:nec}(a) would make the interval $[x,a\vee b]$, which
has at least three atoms, isomorphic to $[x,b]\times2=2^2$; covers of the top are treated dually.
(e) Write $M_S$ for the element of $\Lat T$ corresponding to $S\in\cO(P)$. Let $S\subseteq S'$ be down-sets not containing $p$
such that $S\cup\{p\}$ and $S'\cup\{p\}$ are down-sets. Then $M_{S\cup\{p\}}\cap M_{S'}=M_S$ and
$M_{S\cup\{p\}}\vee M_{S'}=M_{S'\cup\{p\}}$, so $\xi\mapsto P_{M_{S'}^\perp}\xi$ maps $M_{S\cup\{p\}}\ominus M_S$ injectively
and with dense range into $M_{S'\cup\{p\}}\ominus M_{S'}$, and it intertwines the compressions of $T$. Hence the two gaps
have the same dimension, and the same eigenvalue if they are one-dimensional. Two arbitrary covers with label $p$, from $S$
and from $S'$, are compared in this way through $S\cap S'$. If $p,q$ are incomparable, then
$S=(\downarrow p\cup\downarrow q)\setminus\{p,q\}$ has the two upper covers $S\cup\{p\}$ and $S\cup\{q\}$, and (b) applies.
For quasinilpotent $T$ all eigenvalues are $0$; and a finite lattice that is not a chain has an element with two distinct
upper covers (take the first steps from $c\wedge d$ towards incomparable $c$ and $d$).
\end{proof}

Part~(c) recovers the dimension statement of Proposition~\ref{prop:constraints}(a), and part~(d) applies in particular to
$\Lat T\cong M_k$.

\begin{remark}[reflexive double triangles]\label{rem:doubletriangle}
A \emph{double triangle} is a lattice $\{0,K,L,M,\HH\}$ of closed subspaces in which any two of $K,L,M$ intersect in $0$ and
have dense sum. Liu and Guo \cite{LG26} realize $M_3$ as $\Lat T$. The three atoms then form a double
triangle, and, as they note, it is reflexive: $T$ belongs to the algebra of all operators leaving the lattice invariant, so this algebra has no other
invariant subspaces. The existence of a reflexive double triangle was an open question; see the survey of
Bra\v{c}i\v{c}~\cite{Bra24}, and \cite{LL97} for the related study of pentagon subspace lattices. By
Corollary~\ref{cor:nec}(d), every realization of $M_3$ as $\Lat T$ has only infinite-dimensional gaps.
\end{remark}

\subsection{Distributive lattices}
We use the terminology of Section~\ref{sec:mixed}: $T$ \emph{realizes} $P$ if $\HH=\bigoplus_{p\in P}\HH_p$ with all
$\HH_p\ne0$ and $\Lat T=\{\HH_S:S\in\cO(P)\}$; the gaps are then the spaces $\HH_p$.

\begin{theorem}\label{thm:distributive}
Let $P$ be a finite poset and $\delta:P\to\{1,\infty\}$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There are a quasinilpotent $T$ on $\ell^2$ and a lattice isomorphism $S\mapsto M_S$ of $\cO(P)$ onto $\Lat T$ with
$\dim(M_{S\cup\{p\}}\ominus M_S)=\delta(p)$ whenever $p\notin S$ and $S$ and $S\cup\{p\}$ are in $\cO(P)$.
\item $\delta^{-1}(1)$ is a chain in $P$, and $\delta^{-1}(\infty)\ne\emptyset$.
\end{enumerate}
If (ii) holds, $T$ can be chosen to realize $P$ with $\dim\HH_p=\delta(p)$ for all $p$.
\end{theorem}

Necessity is Corollary~\ref{cor:nec}(a),(e). Without quasinilpotence the chain condition fails: if $A$ is built under (S)
and (Q) and $\alpha\ne\beta$ are nonzero, then $\operatorname{diag}(\alpha,\beta)\oplus A$ realizes the three-element antichain
with gaps $(1,1,\infty)$, by the Riesz decomposition as in the proof of Corollary~\ref{cor:products}. For operator algebras every finite distributive lattice is attainable, by commuting projections
\cite[Section~3.4]{Arv74}, \cite{Fro92}. Theorem~\ref{thm:distributive} gives a single-operator realization with prescribed
gap dimensions.

\emph{Construction.} Let $\Xi=\delta^{-1}(1)$, fix a linear extension $p_1,\dots,p_N$ of $P$, and write $j$ for $p_j$. If
$\delta(j)=1$, let $\HH_j=\C$ carry the operator $0$. The infinite blocks are chosen in the order of $j$. If
$\delta(j)=\infty$, let $\HH_j=\ell^2$ and $A_j=\beta_jB_j'$ with $0<\beta_j\le1$, where $B_j'$ is built under (S), (Q) and
$(\mathrm S_{u_j})$ for a vector $u_j\in K_1\setminus\ran T_1$ of its first block, and where
\begin{equation}\label{eq:decayj}
\|A_j^a\|\le\rho^{(j)}_a:=\min\{\zeta^{(i)}_{Na}:\ i<j,\ \delta(i)=\infty\}\qquad(a\ge1);
\end{equation}
this is possible by Lemma~\ref{lem:decay}, and there is no condition if no earlier block is infinite. Here, for an infinite
block $i$, the constants $C^{(i)}_s$ of Lemma~\ref{lem:ratios} for $A_i$ are taken along the exponents $m^{(i)}_n$ of $B_i'$,
$\bar C^{(i)}_s=\max_{r\le s}C^{(i)}_r$, the vectors $\psi_{i,n}$ are the test vectors $\psi_n^{(1)}$ of $B_i'$, and
$(\zeta^{(i)}_s)_{s\ge1}$ is a nonincreasing positive sequence with
\begin{equation}\label{eq:taui}
\zeta^{(i)}_s\le2^{-s}\min\Bigl\{\|A_i^s\|,\ \Bigl(\bar C^{(i)}_{s+N}\bigl(1+\max\{\|\psi_{i,n}\|:\ n\ge2,\
m^{(i)}_n\le s+2\}\bigr)\Bigr)^{-1}\Bigr\}.
\end{equation}
For a cover $i\lessdot j$ the coupling $c_{ij}:\HH_j\to\HH_i$ is
\[
c_{ij}=\begin{cases}u_i\otimes v_{ij}^*\ \text{with}\ v_{ij}\ne0,&\delta(i)=\delta(j)=\infty,\\
t\mapsto tu_i,&\delta(i)=\infty,\ \delta(j)=1,\\
h\mapsto\ip h{v_{ij}}\ \text{with}\ v_{ij}\notin\ran A_j^*,&\delta(i)=1,\ \delta(j)=\infty,\\
t\mapsto t,&\delta(i)=\delta(j)=1;\end{cases}
\]
vectors $v_{ij}\notin\ran A_j^*$ exist by Lemma~\ref{lem:Abasic}. Let $T$ be the operator on $\HH=\bigoplus_j\HH_j$ with
diagonal blocks $A_j$ or $0$, the blocks $c_{ij}$ for covers $i\lessdot j$, and all other blocks $0$. It is block upper
triangular with quasinilpotent diagonal blocks (Lemma~\ref{lem:Abasic}), hence quasinilpotent, and every $\HH_S$ with
$S\in\cO(P)$ is invariant. We use three features of $T$:
\begin{enumerate}[label=(F\arabic*)]
\item every coupling into an infinite block $i$ has range $\C u_i$, and $u_i\notin\ran A_i$ (Lemma~\ref{lem:W2} and
Remark~\ref{rem:scaling});
\item since $\Xi$ is a chain, each element of $P$ has at most one upper cover and at most one lower cover in $\Xi$;
\item a block upper triangular operator whose diagonal blocks are injective is injective.
\end{enumerate}
Note also that $\|A_j\|\le1$, and that $A_j^*$ is injective for infinite $j$ (Lemma~\ref{lem:Abasic}).

\begin{proof}[Proof of sufficiency]
For $k\le N$ let $P_k=\{p_1,\dots,p_k\}$; the space $\HH_{P_k}$ is invariant, and the restriction $T_k$ of $T$ to it is
the construction for $P_k$, with the parameter $N$ kept in \eqref{eq:decayj} and \eqref{eq:taui}. We show by induction on
$k$ that $T_k$ realizes $P_k$; the argument does not use $\delta^{-1}(\infty)\ne\emptyset$. For $k=1$ there is nothing to
prove. We write the inductive step for $k=N$; for $k<N$ it is the same with $p_k$ in place of $p_N$, because the estimates
below only use that $P_k$ has at most $N$ elements. Let $\HH'=\bigoplus_{j<N}\HH_j$, $P'=P\setminus\{p_N\}$ and
$T'=T|_{\HH'}$; by induction, $T'$ realizes $P'$. Let $M\in\Lat T$ with $M\not\subseteq\HH'$. Then $M\cap\HH'=\HH_S$ for
some $S\in\cO(P')$. Put $U=P'\setminus S$, an up-set of $P'$; let $R$ be the compression of $T'$ to $\HH_U$, and $X_U$ the
compression to $\HH_U$ of the column of $p_N$, so that $X_U$ has a component in $\HH_i$ exactly for the lower covers $i$ of
$p_N$ in $U$. The space $M\ominus\HH_S\subseteq\HH_U\oplus\HH_N$ is invariant under the compression
$\begin{psmallmatrix}R&X_U\\0&T_{NN}\end{psmallmatrix}$ of $T$, where $T_{NN}$ is the diagonal block of $p_N$, and it meets
$\HH_U\oplus0$ only in $0$. We show that $U$ contains no lower cover of $p_N$ and that $M=\HH_S\oplus\HH_N=\HH_{S\cup\{p_N\}}$.

\emph{Case $p_N\in \Xi$.} Then $M\ominus\HH_S=\C(g\oplus1)$ with $g\in\HH_U$ and $Rg=-x_U$, where $x_U=X_U(1)$. Since $\Xi$ is a
chain and $p_N$ is maximal, every element of $\Xi\cap P'$ lies below $p_N$. If $U$ contains no lower cover of $p_N$, then
$x_U=0$, and $U\cap \Xi=\emptyset$, because for $q\in \Xi\cap U$ a lower cover of $p_N$ above $q$ would lie in $U$; so $R$ is injective by (F3); hence $g=0$, and therefore $M=\HH_{S\cup\{p_N\}}$. Otherwise choose a lower cover $i_0\in U$ of $p_N$. Every $r\in U$ with
$r>i_0$ is incomparable to $p_N$, so $V=\{r\in U:r>i_0\}$ is an up-set disjoint from $\Xi$, and $x_U$ has no component in
$\HH_V$. The rows of $Rg=-x_U$ indexed by $V$ read $R_Vg_V=0$, where $R_V$ is the compression of $R$ to $\HH_V$; so $g_V=0$ by
(F3). The row of $i_0$ then reads $A_{i_0}g_{i_0}=-u_{i_0}$, or $0=-1$, which is impossible by (F1).

\emph{Case $p_N\notin \Xi$.} The projection of $M\ominus\HH_S$ to $\HH_N$ has an $A_N$-invariant closure, which is not $0$,
hence it is dense. So $M\ominus\HH_S$ is the graph of a closed operator $\Gamma:D\to\HH_U$ with dense $A_N$-invariant domain
$D$ and
\[
\Gamma A_Nz-R\Gamma z=X_Uz\qquad(z\in D),
\]
and it suffices to show $\Gamma=0$. Indeed, then $D$ is closed, so $D=\HH_N$, and invariance forces $X_U=0$. Write $\Gamma_j=P_{\HH_j}\Gamma$.

\emph{Step 1: infinite blocks.} In this step, inequalities such as $i'<i$ and $j>i$ between blocks refer to their indices
in the linear extension. Let $i\in U$ be an infinite block such that $\Gamma_{i'}=0$ for every infinite $i'\in U$ with
$i'<i$; we show $\Gamma_i=0$. Every element on a path in $P$ that descends to $i$ lies above $i$, so it has a larger index,
and \eqref{eq:decayj} applies to its block with the sequence of $A_i$. Iterating gives $\Gamma A_N^mz=R^m\Gamma z+\sum_{r<m}R^{m-1-r}X_UA_N^rz$. In the $i$-component,
every term other than $A_i^m\Gamma_iz$ comes from a path in $P$ that descends to $i$ from an element of $U\cup\{p_N\}$ above
$i$, and it ends with a coupling into $i$. By (F1),
\[
\Gamma_i(A_N^mz)=A_i^m\Gamma_iz+\sum_{s=1}^m\gamma_s(z)A_i^{m-s}u_i
\]
with scalars $\gamma_s(z)$ that do not depend on $m$. A term of $\gamma_s(z)$ is a product of at most $N-1$ couplings and of
powers $A_j^e$ of infinite blocks $j>i$ (possibly $j=N$), applied to a component of $\Gamma z$ or to $z$, whose exponents add
up to at least $s-N$; powers of the one-dimensional blocks vanish. If $s\ge N^2$, one of these exponents satisfies $Ne\ge s$,
and then $\|A_j^e\|\le\zeta^{(i)}_s$ by \eqref{eq:decayj}. Counting terms (at most $2^N$ paths and $(s+1)^N$ exponent tuples), we get $|\gamma_s(z)|\le c_zs^N\zeta^{(i)}_s$ for $s\ge
N^2$, where $c_z$ does not depend on $s$. In the same way, for an infinite $j>i$, $\Gamma_j(A_N^mz)$ and $A_N^mz$ are sums of
at most $c\,m^N$ terms of norm at most $c_z\zeta^{(i)}_m\le c_z2^{-m}\|A_i^m\|$ when $m\ge N^2$. For $k\in \Xi\cap U$, the rows of
the one-dimensional blocks give $\Gamma_k(A_Nw)=\sum_jc_{kj}(\Gamma_jw)+[k\lessdot p_N]\ip w{v_{kN}}$, the sum over the upper
covers $j$ of $k$ in $U$, where $[\cdot]$ is $1$ if the condition holds and $0$ otherwise. Following these rows up through the
one-dimensional upper covers (at most one at each step, by (F2)) writes $\Gamma_k(A_N^mz)$ as a sum of at most $N^2$ terms
$\ip{\Gamma_j(A_N^{m-1-r}z)}{v}$ and $\ip{A_N^{m-1-r}z}{v}$ with $0\le r<N$, $j$ an infinite block of $U$, and fixed vectors $v$.
The terms with $j<i$ vanish, those with $j>i$ and those with $A_N$ are $o(\|A_i^m\|)$, and those with $j=i$ are at most
$\|v\|\bigl(\bar C^{(i)}_N\|\Gamma_iz\|+\|u_i\|\sum_s|\gamma_s(z)|\bar C^{(i)}_{s+N}\bigr)\|A_i^m\|$ for $m=m^{(i)}_n$, a
finite multiple of $\|A_i^m\|$ by \eqref{eq:taui}.

Now divide the vector $(\Gamma A_N^mz,A_N^mz)$ of the graph by $\|A_i^m\|$, with $m=m^{(i)}_n$ along the subsequence chosen
for $B_i'$ in Section~\ref{sec:hetero}. By the estimates above these vectors are bounded, and after passing to a further
subsequence they converge weakly to some $(y,0)$. The graph is weakly closed, so $y=\Gamma0=0$. By Remark~\ref{rem:scaling} and
dominated convergence, using $\|W_{i,(s)}\|\le C^{(i)}_s$ and $\sum_s|\gamma_s(z)|C^{(i)}_s<\infty$, the $i$-component of $y$ is
$W_i\Gamma_iz+\sum_{s\ge1}\gamma_s(z)W_{i,(s)}u_i$, where $W_{i,(s)}$ are the limits for $A_i$ and $W_i=W_{i,(0)}$. Hence
\[
W_i\Gamma_iz=-\sum_{s\ge1}\gamma_s(z)W_{i,(s)}u_i .
\]
Fix $t\ge1$, pair with the test vector $\psi_n^{(t)}$ of $B_i'$, and let $n\to\infty$. The left side tends to $0$ by
Lemma~\ref{lem:W2}(a). By Remark~\ref{rem:scaling}, the right side equals
\[
-\beta_i^{-t}\gamma_t(z)+O(2^{-n})\sum_s|\gamma_s(z)|\beta_i^{-s}+O\Bigl(\|u_i\|\,\|\psi_{i,n}\|\sum_{s>m^{(i)}_n-2}|\gamma_s(z)|C^{(i)}_s\Bigr),
\]
and both error terms tend to $0$ by \eqref{eq:taui}, since $\beta_i^{-s}\le C^{(i)}_s$ and $m^{(i)}_n\le s+2$ in the last
sum. Hence $\gamma_t(z)=0$ for all $t$, so $W_i\Gamma_iz=0$ and $\Gamma_iz=0$, as $W_i$ is injective.

\emph{Step 2: one-dimensional blocks.} After Step~1 has been applied to the infinite blocks of $U$ in increasing order, only
one-dimensional components remain. A closed operator with dense domain and finite-dimensional range is bounded. Otherwise, there are $z_n$ with $\|z_n\|\to0$
and $\|\Gamma z_n\|=1$; a subsequence of $(\Gamma z_n)$ then converges to some $y$ with $\|y\|=1$, and $(0,y)$ lies in the
closed graph. So $D=\HH_N$ and $\Gamma w=\sum_{k\in \Xi\cap U}\ip
w{g_k}e_k$ with $g_k\in\HH_N$, where $e_k$ spans $\HH_k$. The row of $k\in \Xi\cap U$ reads
$A_N^*g_k=g_{k'}+[k\lessdot p_N]\,v_{kN}$, where $k'\in U$ is the upper cover of $k$ in $\Xi$, and $g_{k'}=0$ if there is none.
Going down $\Xi\cap U$ from its largest element, suppose $g_{k'}=0$. Then $A_N^*g_k=[k\lessdot p_N]\,v_{kN}$; since
$v_{kN}\notin\ran A_N^*$ and $A_N^*$ is injective, $k\not\lessdot p_N$ and $g_k=0$. Hence $\Gamma=0$.
\end{proof}

In particular, every finite chain whose gaps have dimensions $1$ or $\infty$, at least one of them $\infty$, is attained on
$\ell^2$ by a quasinilpotent operator. The case of all gaps infinite-dimensional is also contained in \cite{LG26}. In the construction above, every gap carries an
operator of the form $\beta B'$ and every coupling has rank one.

\subsection{A non-modular example}
Let $L_7=\{0;u,y_1,y_2;a,b;1\}$ with $a=u\vee y_1$, $b=u\vee y_2$, $y_1\vee y_2=1$, $a\wedge b=u$ and $y_1\wedge y_2=0$, with
$1$-covers $0\lessdot u$, $y_1\lessdot a$, $y_2\lessdot b$ and all other covers infinite. It contains the pentagons
$\{0,y_1,a,y_2,1\}$ and $\{0,y_2,b,y_1,1\}$, and it satisfies the conditions of Theorem~\ref{thm:nec}.

\begin{proposition}\label{prop:L7}
Let $A$ be built under (S) and (Q) on $\HH_0=\ell^2$, let $\psi\in\HH_0\setminus\ran A^*$, and define $T$ on
$\HH=\HH_0\oplus\C\oplus\HH_0$ by $T(h,s,k)=(Ah+k,\ 2\ip k\psi,\ 2Ak)$. Then $T$ is quasinilpotent and
\[
\Lat T=\{0,\ u,\ y_1,\ a,\ \cC,\ b,\ \HH\}\cong L_7,
\]
where $u=0\oplus\C\oplus0=\ker T$, $y_1=\HH_0\oplus0\oplus0$, $a=\HH_0\oplus\C\oplus0$,
$\cC=\{(h,\ip h\psi,Ah):h\in\HH_0\}$ and $b=\cC+u=\{(h,c,Ah)\}$. The gaps are as prescribed for $L_7$, with $y_2=\cC$.
\end{proposition}

\begin{proof}
Each of the seven spaces is closed and invariant: $\cC$ is the image of the map $\Phi h=(h,\ip h\psi,Ah)$, which is bounded
below, and $T\Phi=\Phi(2A)$; also $Tu=0$, $T(h,s,0)=(Ah,0,0)$ and $T(h,c,Ah)=\Phi(2Ah)\in\cC$. We have $a\cap\cC=0$, $a\cap b=u$,
$b\cap y_1=0$, and $\ker T=u$. Since $\psi\notin\ran A^*$, there are $k_n$ with $Ak_n\to0$ and $\ip{k_n}\psi=1$. Otherwise, $|\ip k\psi|\le c\|Ak\|$ for
all $k$, so the functional $Ak\mapsto\ip k\psi$ extends to $\ip\cdot\varphi$ for some $\varphi$, giving $\psi=A^*\varphi$. Then $(-k_n,0,0)+\Phi k_n=(0,1,Ak_n)\to(0,1,0)$, so the closure of $y_1+\cC$ contains $a$, hence also
$\Phi h-(h,\ip h\psi,0)=(0,0,Ah)$ for all $h$; as $\ran A$ is dense, $y_1+\cC$ is dense in $\HH$.

Put $\cB=a$. Then $\cB\cap\cC=0$, and $\ran T\subseteq\cB+\cC$ because $T(h,s,k)-\Phi(2k)=(Ah-k,0,0)$. The operator
$T|_\cB\oplus T|_\cC$ is similar to $A\oplus0_\C\oplus2A$, and every invariant subspace of $A\oplus0_\C\oplus2A$ is of the form
$L_1\oplus L_0\oplus L_2$ with $L_1,L_2\in\{0,\HH_0\}$ and $L_0\in\{0,\C\}$. Indeed, $\Lat(A\oplus2A)$ consists of the four
spaces $L_1\oplus L_2$ by Proposition~\ref{prop:disjoint} (see the example after it). An invariant subspace $N'$ not contained in
$\HH_0\oplus0\oplus\HH_0$ is spanned over $N'\cap(\HH_0\oplus0\oplus\HH_0)=L_1\oplus0\oplus L_2$ by one vector $(g,1,g')$ with
$g\perp L_1$ and $g'\perp L_2$; its image $(Ag,0,2Ag')$ lies in $L_1\oplus0\oplus L_2$, so $Ag\in L_1$ and $Ag'\in L_2$, which
forces $g=g'=0$ because $L_1,L_2\in\{0,\HH_0\}$ and $A$ is injective. Hence $\Lat(T|_\cB)=\{0,y_1,u,a\}$ and
$\Lat(T|_\cC)=\{0,\cC\}$. Moreover $T^{-1}(y_1)=T^{-1}(a)=a$, $T^{-1}(u)=u$ and $T^{-1}(\cC)=T^{-1}(b)=b$, as the formula for
$T(h,s,k)-\Phi(2k)$ shows.

Let $N\in\Lat T$ and let $\Psi(\beta,\gamma)=\beta+\gamma$ on $\cB\oplus\cC$. As in the proof of Theorem~\ref{thm:visibility},
$\Psi^{-1}(N)=L_1\oplus L_2$ with $L_1\in\{0,y_1,u,a\}$ and $L_2\in\{0,\cC\}$, and $T(N)\subseteq L_1+L_2\subseteq N$; if moreover
$N\subseteq\cB+\cC$, then $N=L_1+L_2$. If $L_1\oplus L_2=0$ then $N\subseteq\ker T=u$. If $L_2=0\ne L_1$, then
$N\subseteq T^{-1}(L_1)\subseteq a$, so $N=L_1$. If $L_1\in\{0,u\}$ and $L_2=\cC$, then $N\subseteq T^{-1}(L_1+\cC)=b\subseteq
\cB+\cC$, so $N=L_1+\cC$. If $L_1\in\{y_1,a\}$ and $L_2=\cC$, then $N\supseteq y_1+\cC$ is dense, so $N=\HH$. Thus $\Lat T$
consists of the seven spaces. The seven spaces are distinct, and their inclusions are those of $L_7$. The gaps of $0\lessdot u$,
$y_1\lessdot a$ and $\cC\lessdot b$ are one-dimensional; the others, $y_1$, $\cC$, $a\ominus u$, $b\ominus u$, $a^\perp$ and
$b^\perp$ (note $\HH/b\cong\HH_0$ via $(h,s,k)\mapsto k-Ah$), are infinite-dimensional.
\end{proof}

Here, unlike in Theorem~\ref{thm:pentagon}, no Hilbert hotel is needed: the one-dimensional summand of $T|_\cB$ is a kernel
vector, and the rank-one term $k\mapsto2\ip k\psi$ with $\psi\notin\ran A^*$ produces the density of $y_1+\cC$.

Call an assignment $\delta$ of $1$ or $\infty$ to the covers of a finite lattice $L$ \emph{admissible} if it satisfies the
conclusions of Corollary~\ref{cor:nec}(a) and the lattice-theoretic conclusions of Theorem~\ref{thm:nec} for quasinilpotent
$T$: for every $1$-cover $x\lessdot x'$ and all $y,z$ as there, all covers in $[x,y]$ and $[z,x']$ are $\infty$-covers, and
the two maps are isomorphisms under which the covers $w\lessdot w\vee x'$ and $w\wedge x\lessdot w$ are $1$-covers. By the
results above, the gap dimensions of every quasinilpotent $T$ with $\Lat T\cong L$ on $\ell^2$ are admissible.

For $L=\cO(P)$, admissibility reduces to condition~(ii) of Theorem~\ref{thm:distributive}. Let $S\lessdot S\cup\{p\}$ be a
$1$-cover and $S\subseteq S'$ with $p\notin S'$ and $S'\cup\{p\}\in\cO(P)$. Admissibility for $x=S$, $x'=S\cup\{p\}$ and
$y=S'$ makes $S'\lessdot S'\cup\{p\}$ a $1$-cover; conversely, if $S'\lessdot S'\cup\{p\}$ is a $1$-cover, admissibility for
$x=S'$, $x'=S'\cup\{p\}$ and $z=S\cup\{p\}$, where $z\wedge x=S$, makes $S\lessdot S\cup\{p\}$ a $1$-cover. Comparing arbitrary $S,S'$ through $S\cap S'$, we see that an admissible assignment depends only on the label. Two incomparable labels with value
$1$ would give two $1$-covers above $(\downarrow p\cup\downarrow q)\setminus\{p,q\}$, which admissibility excludes, and the
condition of Corollary~\ref{cor:nec}(a) gives a label with value $\infty$. Conversely, the assignments of
Theorem~\ref{thm:distributive} are realized, hence admissible.

\begin{question}\label{q:gaps}
Is every admissible assignment on a finite lattice $L$ realized by a quasinilpotent operator on $\ell^2$? The answer is yes
for distributive $L$, by Theorem~\ref{thm:distributive}. If we use \cite{LG26} for the constant assignment $\infty$, the answer is also yes for all $M_k$; for $L=\NF$, where the other admissible assignment is realized by
Theorem~\ref{thmC} with $A$ built under (S) and (Q) (the operator of Theorem~\ref{thm:pentagon} is then block triangular
with diagonal blocks $A$, $0$ and $2A$, hence quasinilpotent); and for $L_7$, where the other admissible assignment is the one
of Proposition~\ref{prop:L7}. On this basis the smallest open cases have six elements, for instance $M_3$ with one atom replaced by a two-element
chain whose gap is one-dimensional, and the lattice of two incomparable two-element chains between $0$ and $1$ with one or two
one-dimensional middle gaps.
\end{question}

\section{Admissible assignments and doubling}\label{sec:doubling}

We describe the admissible assignments of Section~\ref{sec:gaps} in terms of A.~Day's doubling of convex sets
\cite{Day92,Day94}. For a finite lattice $M$ and a convex subset $C\subseteq M$, the \emph{doubling} $M[C]$ is the poset
$(M\setminus C)\cup(C\times\{0,1\})$ ordered by $m\le(c,i)$ iff $m\le c$, $(c,i)\le m$ iff $c\le m$, and $(c,i)\le(c',j)$ iff
$c\le c'$ and $i\le j$; it is a lattice, and the projection $\pi:M[C]\to M$ is a lattice homomorphism \cite{Day92,Day94}. Its
covers are the \emph{new} covers $(c,0)\lessdot(c,1)$, $c\in C$, and the lifts of covers of $M$: a cover $p\lessdot q$ of
$M$ has two lifts if $p,q\in C$ and one otherwise. An assignment $\delta_M$ on $M$ induces the assignment $\delta$ on $M[C]$
that is $1$ on new covers and $\delta_M$ on lifts. We write (A1)--(A4) for the four conditions defining admissibility:
(A1) and (A2) are the two statements of Corollary~\ref{cor:nec}(a), and (A3), (A4) are the lattice-theoretic conclusions
of Theorem~\ref{thm:nec}(a), (b) for quasinilpotent $T$.

\begin{theorem}\label{thm:F3}
Let $(M,\delta_M)$ be admissible and $C\subseteq M$ convex. Then $(M[C],\delta)$ is admissible if and only if every $1$-cover
$p\lessdot q$ of $M$ satisfies
\begin{enumerate}[label=(D\arabic*)]
\item $p$ and $q$ are not both in $C$;
\item if $C$ meets ${\uparrow}p\setminus{\uparrow}q$, then $p\in C$;
\item if $C$ meets ${\downarrow}q\setminus{\downarrow}p$, then $q\in C$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use two consequences of (A3) and (A4): no element has two distinct upper $1$-covers or two distinct lower $1$-covers;
and in the isomorphism of (A3) every cover of the upper copy $[x',x'\vee y]$ is an $\infty$-cover (apply (A4) to the
$1$-cover $w'\lessdot w'\vee x'$ with $z=w\vee x'$), and dually in (A4).

\emph{Necessity.} If $p,q\in C$, then $(p,0)$ has the two upper $1$-covers $(p,1)$ and $(q,0)$. If $c\in C\cap({\uparrow}p
\setminus{\uparrow}q)$ and $p\notin C$, then (A3) for the lift $p\lessdot\tilde q$ of $p\lessdot q$ and $y=(c,1)$ forces the
new $1$-cover $(c,0)\lessdot(c,1)\subseteq[p,(c,1)]$ to be an $\infty$-cover. (D3) is dual.

\emph{Sufficiency.} Condition (A1) holds because a maximal chain of $M[C]$ projects onto a maximal chain of $M$, whose
$\infty$-cover lifts. For (A2), if $\tilde\gamma$ is a maximal chain of $1$-covers of $[\alpha,\beta]$, then $\pi\tilde\gamma$
is one of $[\pi\alpha,\pi\beta]$, which is therefore a chain of $1$-covers; by (D1) and convexity it meets $C$ at most once,
so $[\alpha,\beta]$ is a chain. To verify (A3) for a new $1$-cover $(c,0)\lessdot(c,1)$, note that the admissible $y$ are the
$(c',0)$ with $c'\ge c$, that $[(c,0),(c',0)]=[c,c']\times\{0\}$ has only $\infty$-covers by (D1), and that
$[(c,0),(c',1)]=[c,c']\times2$. To verify (A3) for the lift $\chi\lessdot\chi'$ of a $1$-cover $p\lessdot q$ and an element
$\upsilon\ge\chi$ with $\chi'\not\le\upsilon$, set $y=\pi\upsilon$. The interval $[\chi,\chi'\vee\upsilon]$ contains no new
cover. Indeed, if it contained $(c,0)\lessdot(c,1)$, then $c\in[p,q\vee y]=[p,y]\sqcup[q,q\vee y]$. If $c\in[p,y]$, then
$c\in{\uparrow}p\setminus{\uparrow}q$, so $p\in C$ by (D2) and hence $\chi=(p,1)\not\le(c,0)$. If $c\in[q,q\vee y]$, then
(D3) applied to the $1$-cover $y\lessdot q\vee y$ gives $q\vee y\in C$; the join formula then forces $\upsilon=(y,1)$, so
$y\in C\cap({\uparrow}p\setminus{\uparrow}q)$ and again $\chi=(p,1)\not\le(c,0)$.
An interval of $M[C]$ without new covers is mapped isomorphically onto its image by $\pi$, so (A3) in $M$ transfers. (A4)
is dual, since order reversal exchanges (D2) and (D3).
\end{proof}

Call an assignment on a finite lattice \emph{doubling-generated} if, up to isomorphism, it is obtained from the
assignment $\infty$ on a lattice with at least two elements by finitely many doublings $M\mapsto M[C]$ satisfying
(D1)--(D3); by Theorem~\ref{thm:F3} these assignments are admissible. For instance, $(\infty,1,\infty)$ on $\NF$ is obtained
by doubling an atom of $2^2$, the assignment of Proposition~\ref{prop:L7} on $L_7$ by doubling the down-set
$\{0,y_1,y_2\}$ of $2^2$, and, for distributive $M$, the lattices $\cO(1\oplus Q)$ and $\cO(Q\oplus1)$ of
Proposition~\ref{prop:addtop} by doubling the bottom or the top.

For the converse, define the \emph{translates} of a $1$-cover $(c,d)$ to be the covers $(y,y\vee d)$ with $y\ge c$ and
$y\not\ge d$, and the covers $(z\wedge c,z)$ with $z\le d$ and $z\not\le c$; by (A3) and (A4) they are $1$-covers. Let $\Pi(e)$ be the class of a
$1$-cover $e$ under the equivalence relation generated by translation. The equivalence relation generated by the covers in
$\Pi(e)$ is the congruence of $L$ generated by $e$, and its classes are chains of covers. Indeed, if $(c,d)\in\Pi(e)$ and
$t\in L$, then either $c\vee t=d\vee t$ or $(c\vee t,d\vee t)$ is a translate, and dually for meets, so this equivalence
relation is a congruence; it is contained in the congruence generated by $e$, since translation preserves congruence
classes of covers; and as no element has two distinct upper or lower $1$-covers, each class is a chain of covers, which is
an interval since congruence classes are convex.

Call a pair $f,g$ of $1$-covers in one class $\Pi(e)$ with $f^+\le g^-$ a \emph{bad pair}, where $f=(f^-,f^+)$, and call an
admissible assignment \emph{bad-pair-free} if no class contains a bad pair.

\begin{lemma}\label{lem:badpairinv}
Every doubling-generated assignment is bad-pair-free.
\end{lemma}

\begin{proof}
Induct on the number of doublings. In $M[C]$ with (D1)--(D3), the computation in the proof of Theorem~\ref{thm:F3} shows
that the translates of a new cover are new covers, so a class containing a new cover consists of new covers, and it has no
bad pair since $(c,1)\not\le(c',0)$. A $1$-cover of $M$ has a single lift, by (D1), and by the same computation the
translates of lifts are lifts, which project to translates in $M$. So $\pi$ maps each other class into a class of $M$ and
maps bad pairs to bad pairs, and by induction there are none.
\end{proof}

\begin{proposition}\label{prop:S1semimod}
Let $(L,\delta)$ be admissible, and suppose $L$ is upper or lower semimodular, for instance modular. Then no class $\Pi(e)$
contains a bad pair; in fact every maximal chain of $L$ contains exactly one cover from each class.
\end{proposition}

\begin{proof}
Let $L$ be upper semimodular; the other case is dual. We show by induction on $|[u,v]|$ that all maximal chains of an
interval $[u,v]$ contain the same number of covers from a class $\Pi$. (This also follows from the Jordan--H\"older theorem for
semimodular lattices \cite{GN10}, since translations of covers are perspectivities.) Let two maximal chains begin with
$u\lessdot a$ and $u\lessdot b$, $a\ne b$. Then $a\lessdot a\vee b$ and $b\lessdot a\vee b$; extend both by $a\vee b$ and a common chain
of $[a\vee b,v]$ and use induction on $[a,v]$ and $[b,v]$. Since $(b,a\vee b)$ is a translate of $(u,a)$ (take $y=b$) and, as $a\wedge b=u$, conversely $(u,a)$ is the translate
$(a\wedge b,a)$ of $(b,a\vee b)$ (take $z=a$), and likewise for $(u,b)$ and $(a,a\vee b)$, the two extended chains contain the same number of covers
from $\Pi$. Now let $\lambda(u)$ be the number of covers from $\Pi$ on a maximal chain of $[0,u]$. By (A3) and (A4), the
covers of $[p,y]$ in an up-translation from $(p,q)$ to $(y,y\vee q)$, and those of $[z,q]$ in a down-translation, are
$\infty$-covers, so $\lambda$ takes one value $h$ at all bottoms and $h+1$ at all tops of covers in $\Pi$. A bad pair would
give $h+1\le h$. The common number is at most one for the same reason, and at least one since some maximal chain passes
through a given cover of $\Pi$.
\end{proof}

\begin{theorem}\label{thm:doubling}
Let $L$ be a finite lattice and $\delta$ an assignment on its covers.
\begin{enumerate}[label=(\roman*)]
\item If $\delta$ is doubling-generated, it is admissible and bad-pair-free.
\item Suppose that every admissible assignment on every quotient lattice of $L$, including $L$, is bad-pair-free. Then every
admissible assignment on $L$ is doubling-generated. This holds if $L$ is upper or lower semimodular, in particular
if $L$ is modular, and, by a computer search, if $|L|\le13$.
\item There is an admissible assignment on a $14$-element lattice that is not doubling-generated (Example~\ref{ex:H2}).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is Theorem~\ref{thm:F3} and Lemma~\ref{lem:badpairinv}. (ii) We induct on $|L|$. If $\delta$ has no $1$-cover, it is the assignment
$\infty$ and $|L|\ge2$ by (A1). Otherwise let $e$ be a $1$-cover and $\theta$ the congruence generated by $e$. Two
covers of a $\theta$-class form a bad pair, so every $\theta$-class has at most two elements, and a two-element class
$K=\{K_\bot\lessdot K_\top\}$ is a cover in $\Pi(e)$. Let $M=L/\theta$ and $C$ the set of two-element classes. If $K\le K'$
in $M$, then $K_\bot\le K'_\bot$ and $K_\top\le K'_\top$; for $u\in K$, $v\in K'$ we have $u\le v$ if and only if $K\le K'$,
except when $K\ne K'$ are both in $C$, $u=K_\top$ and $v=K'_\bot$, where $u\le v$ would give a bad pair. Hence $L\cong M[C]$,
and $C$ is convex, again because there is no bad pair. (Compare Day's characterization of congruence-normal lattices as the lattices
obtained from $1$ by doubling convex sets \cite{Day94}: a bad pair is the configuration excluded by Day's condition,
restricted to the congruence generated by $e$.) Every cover of $M$ with two lifts has both lifts $\infty$ (by (A3)
for $(K_\bot,K_\top)$ with $y=K'_\bot$, and by the upper-copy remark in the proof of Theorem~\ref{thm:F3}), so $\delta$
descends to an assignment $\delta_M$ on $M$ whose induced assignment on $M[C]$ is $\delta$. Finally, $(M,\delta_M)$ is admissible. Conditions (A1) and (A2) lift along chains through at most one new cover. For (A3)
and (A4), the relevant intervals of $M[C]$ contain no new cover: any such cover would be a translate of the lift of a
$1$-cover of $M$ (taking the top lift of $y$) and would therefore lie in the class of that lift. That class is collapsed by
$\theta$ only if the lift lies in $\Pi(e)$, whereas lifts join different $\theta$-classes. Hence $\pi$ maps these intervals
isomorphically. By induction $(M,\delta_M)$ is doubling-generated, and by
Theorem~\ref{thm:F3} the last step satisfies (D1)--(D3). For upper semimodular $L$ the hypothesis holds by Proposition~\ref{prop:S1semimod}, because quotients of $L$ are upper
semimodular. Indeed, let $\varphi:L\to M$ be a surjective lattice homomorphism and let $p\lessdot q_1$, $p\lessdot q_2$ in
$M$ with $q_1\ne q_2$. Let $\hat p$ be the largest element of $\varphi^{-1}(p)$ and let $a_i$ be an atom of $[\hat p,\hat p\vee w_i]$ for
some $w_i\in\varphi^{-1}(q_i)$. Then $\varphi(a_i)=q_i$ and $a_1\wedge a_2=\hat p$, so $a_1\lessdot a_1\vee a_2$; since
$\varphi$ maps covers to covers or equalities, we obtain $q_1\lessdot q_1\vee q_2$. The lower semimodular case is dual. For $|L|\le13$ the hypothesis was checked by the computer search described after Example~\ref{ex:H2}. (iii)
is Example~\ref{ex:H2} below.
\end{proof}

The obstruction is a twisted form of doubling. Let $M$ be a finite lattice, $C\subseteq M$ and $R$ a set of pairs
$(c,d)\in C\times C$ with $c<d$ such that (R1) $(c,d)\in R$, $c',d'\in C$, $c'\le c$ and $d\le d'$ imply $(c',d')\in R$;
(R2) $c<u<d$ with $c,d\in C$ and $u\notin C$ implies $(c,d)\in R$; and (R3) $(c,d)\in R$, $m\in C$ and $c<m<d$ imply
$(c,m)\in R$ or $(m,d)\in R$. Let $M[C;R]$ be the set $(M\setminus C)\sqcup(C\times\{0,1\})$ with $u\le v$ if and only if
$\pi(u)\le\pi(v)$, except that $(c,1)\le(d,0)$ holds if and only if $(c,d)\in R$. For $R=\emptyset$, (R2) says that $C$ is
convex and $M[C;\emptyset]=M[C]$. Let $\delta_R$ be $1$ on the covers $f_c=((c,0),(c,1))$ and $\infty$ on all other covers,
and let $G(C,R)$ be the graph on $C$ with an edge $\{c,d\}$ whenever $c<d$ and $(c,d)\notin R$.

\begin{proposition}\label{prop:twisted}
$M[C;R]$ is a lattice and $\pi$ is a lattice homomorphism. If $|M|\ge2$, then $\delta_R$ is admissible. The classes of its
$1$-covers are the sets $\{f_c:c\in K\}$ for the connected components $K$ of $G(C,R)$, and $f_c^+\le f_d^-$ if and only if
$(c,d)\in R$. If some component of $G(C,R)$ contains a pair in $R$, then $\delta_R$ is not doubling-generated.
\end{proposition}

\begin{proof}
The relation is reflexive and antisymmetric; a failure of transitivity would be $(c,1)\le v\le(e,0)$ with $c\le e$ and
$(c,e)\notin R$, which (R1) excludes for $v=(d,0)$ or $(d,1)$ and (R2) excludes for $v\notin C$. For $\alpha,\beta$ with
$m=\pi(\alpha)\vee\pi(\beta)$, the join is $m$ if $m\notin C$; otherwise it is $(m,0)$ if this is an upper bound and $(m,1)$
if not, where (R3) shows that $(m,1)$ lies below every upper bound of the form $(d,0)$. The map $(c,i)\mapsto(c,1-i)$
identifies $M[C;R]^{\mathrm{op}}$ with $M^{\mathrm{op}}[C;R^{\mathrm{op}}]$, and (R1)--(R3) are self-dual, so meets behave
dually and $\pi$ is a homomorphism. The covers are the $f_c$ and covers $u\lessdot v$ with $\pi(u)\ne\pi(v)$. For (A3) at
$f_c$, an element $Y\ge(c,0)$ with $Y\not\ge(c,1)$ is some $(d,0)$ with $d\ge c$ and $(c,d)\notin R$; by (R1) and (R2),
$[c,d]\subseteq C$ contains no pair of $R$, so $[(c,0),Y]=[c,d]\times\{0\}$ and $[(c,0),(c,1)\vee Y]=[c,d]\times\{0,1\}$,
with $\infty$-covers inside the copies and the rungs $f_e$ as $1$-covers. (A4) is dual, (A1) holds because a maximal chain
projects onto a chain from $0$ to $1$ in $M$, and (A2) follows from (A3) and (A4) because every interval all of whose covers
are $1$-covers is a single rung. The same computation shows that the up-translates of $f_c$ are the $f_d$ with $c<d$ and
$(c,d)\notin R$, and dually for down-translates, which gives the classes; and $(c,1)\le(d,0)$ if and only if $(c,d)\in R$.
Finally, a component of $G(C,R)$ containing a pair of $R$ gives a class with a bad pair, so $\delta_R$ is not
doubling-generated by Lemma~\ref{lem:badpairinv}.
\end{proof}

\begin{example}\label{ex:H2}
Let $M=2^3$ and $C$ the six atoms and coatoms, and let $R=\{(1,13)\}$, where $1$ is an atom and $13$ a coatom above it.
Then (R1)--(R3) hold, $G(C,R)$ is the hexagon of comparabilities of $C$ with the edge $\{1,13\}$ removed, a path, and
$H_2=M[C;R]$ is a $14$-element lattice: Day's doubling $2^3[C]$ with the single relation $(1,1)<(13,0)$ added. By
Proposition~\ref{prop:twisted}, its assignment $\delta_R$, with exactly the six vertical covers one-dimensional, is
admissible and not doubling-generated. The lattice $H_2$ itself is not congruence normal: $j=(1,1)$ is join-irreducible,
$m=(13,0)$ is meet-irreducible, both covers $j_*\lessdot j$ and $m\lessdot m^*$ generate the same congruence, and $j\le m$;
so by Day's theorem \cite{Day94} $H_2$ is not obtained from the one-element lattice by doubling convex sets at all. By the
computer search below, $H_2$ carries the smallest admissible assignment that is not doubling-generated: every admissible
assignment on a lattice with at most $13$ elements is bad-pair-free, and $H_2$ is the only lattice with $14$ elements
carrying an admissible assignment with a bad pair.
\end{example}

The computer statements in Theorem~\ref{thm:doubling} and Example~\ref{ex:H2} come from an exhaustive search. Lattices with at
most $14$ elements were generated by adding coatoms and reduced to a canonical form, which reproduces the counts of OEIS
A006966 ($2{,}018{,}305$ lattices with $13$ elements and $16{,}873{,}364$ with $14$). For each lattice the admissible
assignments were enumerated, and every class of $1$-covers was tested for bad pairs. The program, in C, was cross-checked
against independent implementations for lattices with at most $9$ elements and on $H_2$; it is included with the source
files of this paper.

Theorem~\ref{thm:doubling} reduces Question~\ref{q:gaps}, for semimodular lattices and lattices with at most $13$ elements, to
realizing single doubling steps: given a quasinilpotent realization of $(M,\delta_M)$ and a convex $C$ satisfying (D1)--(D3), realize
$(M[C],\delta)$. For distributive $M$, doubling the bottom or the top is Proposition~\ref{prop:addtop}, and doubling a
down-set is the mechanism of Proposition~\ref{prop:L7}. The smallest open cases of Question~\ref{q:gaps} are doublings of a single element that is neither
a down-set nor an up-set, such as an atom of $\NF$ on its short side; twisted doublings such as $H_2$ are not reached by
doubling at all.
\section{Countable posets}\label{sec:countable}

We extend Theorem~\ref{thm:distributive} to the lattices $\cO(P)$ of all down-sets of countable posets $P$ in which every
principal ideal ${\downarrow}p$ is finite; for finite $P$ this is Theorem~\ref{thm:distributive}. This section is a
special case of Section~\ref{sec:wellfounded}, with a shorter proof. For such $P$ and $S\in\cO(P)$ we write $\HH_S$ for the closed span of the
$\HH_p$, $p\in S$, in $\HH=\bigoplus_{p\in P}\HH_p$, and say that $T$ realizes $P$ if every $\HH_p\ne0$ and
$\Lat T=\{\HH_S:S\in\cO(P)\}$.

\begin{theorem}\label{thm:countable}
Let $P$ be a countable poset in which every principal ideal is finite, and $\delta:P\to\{1,\infty\}$. There are a
quasinilpotent $T$ on $\ell^2$ and a lattice isomorphism $S\mapsto M_S$ of $\cO(P)$ onto $\Lat T$ with
$\dim(M_{S\cup\{p\}}\ominus M_S)=\delta(p)$ whenever $p\notin S$ and $S,S\cup\{p\}\in\cO(P)$, if and only if
$\delta^{-1}(1)$ is a chain and either $P$ is infinite or $\delta^{-1}(\infty)\ne\emptyset$. In that case $T$ can be
chosen to realize $P$ with $\dim\HH_p=\delta(p)$.
\end{theorem}

For $P=\omega$ and $\delta\equiv\infty$ this produces a quasinilpotent operator whose lattice is the chain $\omega+1$ with
all gaps infinite-dimensional (contrast the non-quasinilpotent realization in \cite{LG26b}); for $\delta\equiv1$ it is
Donoghue's theorem \cite{Don57}, which we use in the proof.

\emph{Necessity.} If $p,q\in\delta^{-1}(1)$ are incomparable, let $S=({\downarrow}p\cup{\downarrow}q)\setminus\{p,q\}$,
a finite down-set. The interval $[M_S,M_{S\cup\{p,q\}}]$ of $\Lat T$ is isomorphic to $2^2$ and $M_{S\cup\{p,q\}}\ominus
M_S$ is two-dimensional, so the compression of $T$ to it is a quasinilpotent $2\times2$ matrix whose lattice is $2^2$,
which is impossible. If $P$ is finite, $\dim\ell^2=\infty$ forces $\delta^{-1}(\infty)\ne\emptyset$. (If $P$ is infinite and
$\delta\equiv1$, then $P$ is a chain with finite principal ideals, so $P\cong\omega$; this case is realized by Donoghue's
weighted backward shift, see below.)

\emph{Construction.} Enumerate $P=\{p_1,p_2,\dots\}$ as a linear extension, which is possible because principal ideals
are finite, and write $j$ for $p_j$; then $|{\downarrow}j|\le j$ and each $\{1,\dots,n\}$ is a down-set. Let
$\Xi=\delta^{-1}(1)$ and $K=4$. Blocks and couplings are of the four types used for Theorem~\ref{thm:distributive},
with the couplings of the second and fourth type multiplied by positive weights $w_{kj}$ and the vectors of the first and
third type rescaled, chosen in the order of $j$, subject to the following bounds. For an infinite block $i$ with $A_i=\beta_iB_i'$, let
$\zeta^{(i)}_s$ be a nonincreasing positive sequence with
\[
\zeta^{(i)}_s\le2^{-s}(s+2)^{-s-3}\min\Bigl\{\|A_i^s\|,\ \Bigl(\bar C^{(i)}_{s+|{\downarrow}i|+2}\bigl(1+\max\{\|\psi_{i,n}\|:n\ge2,\
m^{(i)}_n\le s+2\}\bigr)\Bigr)^{-1}\Bigr\},
\]
with notation as in \eqref{eq:taui}. We require, for every infinite block $j$ and every coupling $c_{kj}$ ($k\lessdot j$),
\begin{align}
\|A_j^e\|&\le\min\Bigl(4^{-je},\ \min\{\zeta^{(i)}_{K(j-i)^2e}:i<j,\ \delta(i)=\infty\}\Bigr)\quad(e\ge1),\label{eq:dp1}\\
\|c_{kj}\|&\le4^{-j}\min\Bigl(1,\ \min\{\zeta^{(i)}_{K(j-i)}:i<j,\ \delta(i)=\infty\}\Bigr),\label{eq:dp2}
\end{align}
and that the weights of the couplings between consecutive elements of $\Xi$ decrease along $\Xi$. The first bound is
possible by Lemma~\ref{lem:decay}, the others by scaling. Then $T$ is bounded, every $\HH_S$ is invariant, and $T$ is
quasinilpotent: for each $n$, $\sigma(T)\subseteq\sigma(T_{\le n})\cup\sigma(T_{>n})$, where $T_{\le n}$ is a finite
block triangular matrix with quasinilpotent diagonal and $\|T_{>n}\|\le4^{-n}+\sum_{j>n}j4^{-j}\to0$.

\begin{lemma}\label{lem:path}
Let $V\subseteq P$ be convex, $T'$ the compression of $T$ to $\HH_V$, $i\in V$ an infinite block, $x\in\HH_V$ and $m\ge2$.
Then $(T'^mx)_i=A_i^mx_i+\sum_{s=1}^m\gamma_s(x)A_i^{m-s}u_i$ with scalars $\gamma_s(x)$ independent of $m$ and
$|\gamma_s(x)|\le c_i(s+1)^s\zeta^{(i)}_s\|x\|$, and the part of $T'^mx$ in the blocks of index larger than $i$ has norm at
most $c\,(m+1)^{m+1}\zeta^{(i)}_m\|x\|\le c\,2^{-m}\|A_i^m\|\,\|x\|$; more precisely, its component in a block $j>i$ has norm at
most $c\,(m+1)^{m+1}\zeta^{(i)}_m2^{-j}\|x\|$.
\end{lemma}

\begin{proof}
Write $T'^mx=\sum_{k_0}T'^mx_{k_0}$; for each $k_0$, $T'^mx_{k_0}$ is the finite sum over the descending cover paths
$k_0\gtrdot k_1\gtrdot\dots\gtrdot k_L$ in $V$ (they stay in $V$ by convexity, and are finitely many because
${\downarrow}k_0$ is finite) with exponents
$e_r\ge0$ at the vertices, $\sum e_r=m-L$; exponents at one-dimensional blocks vanish. The indices strictly decrease along
a path. For the terms ending at $i$, the last coupling has range $\C u_i$, which gives the displayed form with
$s=m-e_L$ and $\sum_{r<L}e_r=s-L$. Consider a path with top $j$. If $L\le s/2$, the exponent sum $E=s-L\ge s/2$ is
carried by distinct infinite blocks $k$ with $k-i\ge1$; with $D=\max_rK(k_r-i)^2e_r$ we get
$E\le D\sum_{d\ge1}(Kd^2)^{-1}=D\pi^2/(6K)$, so $D\ge s$, and \eqref{eq:dp1} bounds the corresponding factor by
$\zeta^{(i)}_s$. If $L>s/2$, then $j-i\ge L$ and \eqref{eq:dp2} bounds the first coupling by $4^{-j}\zeta^{(i)}_s$. All other
factors have norm at most $1$, and the first coupling at most $4^{-j}$. There are at most $2^{|{\downarrow}j|}\le2^j$ paths
from $j$ to $i$ and at most $(s+1)^s$ exponent tuples, and $\sum_j2^j4^{-j}\|x_j\|\le c\|x\|$. These bounds make the sum over
$k_0$ absolutely convergent. The second statement is proved in the same way, relative to $i$, for the paths ending at a
block $j$ of index larger than $i$; for the term $A_j^mx_j$ without couplings, $\|A_j^m\|\le\|A_j\|\,\|A_j^{m-1}\|\le
4^{-j}\zeta^{(i)}_{K(j-i)^2(m-1)}\le4^{-j}\zeta^{(i)}_m$.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:countable}]
Let $M\in\Lat T$, let $S=\{p:\HH_{{\downarrow}p}\subseteq M\}$, a down-set with $\HH_S\subseteq M$, and $U=P\setminus S$.
Put $M'=M\ominus\HH_S\subseteq\HH_U$; it is invariant under the compression $T'$ of $T$ to $\HH_U$. We show $M'=0$.

(i) \emph{$M'$ contains no nonzero vector supported in finitely many blocks.} A finite set of blocks of $U$ lies in a
finite down-set $F$ of $U$; it is convex in $P$. The restriction of $T'$ to $\HH_F$ is the construction of Theorem~\ref{thm:distributive} for
$F$, and its proof applies, with Lemma~\ref{lem:path} in place of the three estimates derived from
\eqref{eq:decayj} and \eqref{eq:taui} (the bound on $\gamma_s$, the bound on the components of higher index, and the bound
on the one-dimensional components of lower index); chains of one-dimensional blocks fed by an infinite block $i$ lie in ${\downarrow}i$, which is why
$\bar C^{(i)}_{s+|{\downarrow}i|+2}$ appears. So $M'\cap\HH_F=\HH_R$ for some $R\in\cO(F)$. If $r\in R$ is minimal, then
$\HH_{{\downarrow}r}\subseteq\HH_S+\HH_R\subseteq M$, so $r\in S$, which is impossible. Hence $R=\emptyset$.

(ii) \emph{Infinite blocks.} Let $i\in U$ be an infinite block such that $x_{i'}=0$ for all $x\in M'$ and all infinite
blocks $i'\in U$ of smaller index. For $x\in M'$, divide $T'^mx$ by $\|A_i^m\|$ along the persistent subsequence of
$B_i'$. By Lemma~\ref{lem:path} the components of index larger than $i$ tend to $0$, the infinite components of smaller
index vanish, and the one-dimensional components of smaller index stay bounded, as in the proof of Theorem~\ref{thm:distributive}.
Indeed, expanding such a component through one-dimensional upper covers follows a chain of one-dimensional blocks of index
less than $i$, so it terminates. Only the branch that reaches $i$ needs the shift in $\bar C^{(i)}$; this branch lies in
${\downarrow}i$, and $\|A_i^{m-1-r}\|\le C^{(i)}_{r+1}\|A_i^m\|$ along the subsequence bounds its contribution. Infinitely
many infinite upper covers of a one-dimensional block are handled by the Cauchy--Schwarz inequality, as
$\sum_j\|c_{kj}\|^2<\infty$. A weak limit point lies in $M'$ and is supported in finitely many blocks, so it is $0$ by
(i). Its $i$-component gives $W_ix_i=-\sum_s\gamma_s(x)W_{i,(s)}u_i$, and the test vectors (Lemma~\ref{lem:W2},
Remark~\ref{rem:scaling}) give $\gamma_t(x)=0$ for all $t$ and then $x_i=0$. By induction all infinite components of
vectors in $M'$ vanish.

(iii) \emph{One-dimensional blocks.} If $l\in U$ is an infinite block covered by $k\in\Xi\cap U$, then
$0=(T'x)_l=w_{lk}x_ku_l$ for $x\in M'$, so $x_k=0$; and if $x_k=0$ on $M'$ and $k\lessdot k'$ in $\Xi\cap U$, then
$0=(T'x)_k=w_{kk'}x_{k'}$. Since $\Xi$ is a chain, the blocks on which $M'$ can be nonzero form a single run
$k_1\lessdot k_2\lessdot\cdots$ in $\Xi$ starting at a minimal element of $U$. If the run is finite, $M'=0$ by (i). If it
is infinite, $M'$ is invariant under the compression of $T'$ to the run, a weighted backward shift with nonincreasing
square-summable positive weights. Its adjoint, the forward weighted shift, is unicellular by Donoghue's theorem
\cite{Don57} (see also \cite{RR73}), so the invariant subspaces of the backward shift are the finite initial spans and the
whole space; since $M'$ contains no finitely supported vector, $M'=0$.

Hence $M=\HH_S$; conversely every $\HH_S$ is invariant, and the gap of $S\lessdot S\cup\{p\}$ is $\HH_p$.
\end{proof}
\section{Well-founded posets}\label{sec:wellfounded}

A poset is \emph{well-founded} if every nonempty subset has a minimal element. We extend Theorem~\ref{thm:countable} to
countable well-founded posets, in which principal ideals may be infinite; the simplest example is $\omega+1$, whose
lattice $\cO(\omega+1)$ is the chain $\omega+2$. Write ${\downarrow}^\circ p=\{q:q<p\}$.

\begin{theorem}\label{thm:wellfounded}
Let $P$ be a countable well-founded poset and $\delta:P\to\{1,\infty\}$ such that $\delta^{-1}(1)$ is a chain of order
type less than $\omega\cdot2$ and either $P$ is infinite or $\delta^{-1}(\infty)\ne\emptyset$. Then there is a
quasinilpotent operator on $\ell^2$ that realizes $P$ with $\dim\HH_p=\delta(p)$. In particular, every nonempty countable
well-founded poset, and by passing to adjoints every nonempty countable poset in which every nonempty subset has a
maximal element, has a quasinilpotent realization with all gaps infinite-dimensional.
\end{theorem}

The order type condition means that $\delta^{-1}(1)$ is finite or of type $\omega+k$ with $k$ finite; it holds for all
$\delta$ satisfying the chain condition when every principal ideal is finite, so Theorem~\ref{thm:wellfounded} contains the
sufficiency part of Theorem~\ref{thm:countable}, whose proof is a shorter special case of the one below. The chain condition and the condition that $P$ be infinite or $\delta^{-1}(\infty)\ne
\emptyset$ are necessary, by the argument at the beginning of Section~\ref{sec:countable} (the down-set used there may now
be infinite). The order type condition is not necessary: Theorem~\ref{thm:wfiff} removes it, using \cite{AB25}. For instance, the chain $\alpha+1=\cO(\alpha)$
is attained by a quasinilpotent operator with all gaps infinite-dimensional for every countable ordinal $\alpha\ge1$.
With one-dimensional gaps, many of these order types were attained earlier, and, except in the first case, the abstracts and
reviews of these papers say nothing about the spectrum: $\omega+1$ by Donoghue \cite{Don57}, with a compact quasinilpotent weighted shift; $\omega+\omega+1$ by
Harrison and Longstaff \cite{HL80}; $\alpha+\Lat A+\beta^*$ by Barr\'ia and Davidson \cite{BD84}, for countable ordinals
$\alpha,\beta$ and suitable operators $A$ on $\ell^p$, for instance $\alpha+\omega+1$ for every countable $\alpha$; $L+1$ from
$L$ by Hou \cite{Hou85}; and $\omega\cdot n+m$ by Hou \cite{Hou87}. By Davidson's similarity theorem \cite{Dav84} each such
order type gives every nest of that order type with one-dimensional gaps. We know of no published realization of every $\alpha+1$ (the first case these
statements do not cover is $\alpha=\omega^2$), nor, as far as we could check, of a compact quasinilpotent realization beyond
Donoghue's operator; see Subsection~\ref{ss:runblock}.

\begin{corollary}\label{cor:omega2}
Every assignment of dimensions $1$ or $\infty$ to the gaps of the chain $\omega+2=\cO(\omega+1)$ is attained by a
quasinilpotent operator on $\ell^2$.
\end{corollary}

\begin{proof}
The poset $\omega+1$ is well-founded, and every subset of it is a chain of order type at most $\omega+1$.
\end{proof}

We first treat finite $\delta^{-1}(1)$; the changes for type $\omega+k$ follow the proof.

\emph{Construction.} Fix a well-order $\prec$ of $P$ of countable type $\Theta$ that extends the order of $P$ (order by
rank, and within a rank by an enumeration). For $\beta\le\Theta$ let $P_\beta$ be the set of the first $\beta$ elements;
each $P_\beta$ is a down-set, and ${\downarrow}p\subseteq P_{\beta+1}$ if $p$ is the $\beta$-th element. Fix an injection
$\pi:P\to\{1,2,\dots\}$, the \emph{potential}, and $K=4$. For each $p$ choose a countable set
$G_p\subseteq{\downarrow}^\circ p$ such that every $q<p$ satisfies $q\le g$ for some $g\in G_p$. Let
$\Xi=\delta^{-1}(1)=\{\xi_0<\dots<\xi_r\}$; for $q=\xi_0$ take $G_q\subseteq{\downarrow}^\circ q$, and for $q=\xi_a$,
$a\ge1$, take $G_q=\{\xi_{a-1}\}\cup N_q'$ with $N_q'\subseteq{\downarrow}^\circ q\setminus{\downarrow}\xi_{a-1}$. The sets
$G_q\setminus\Xi$, $q\in\Xi$, are then pairwise disjoint, and $\xi_{a-1}$ lies in no $G_q$ with $q\in\Xi\setminus\{\xi_a\}$,
so
\begin{enumerate}[label=($\dagger$)]
\item every block receives couplings from at most one one-dimensional block.
\end{enumerate}
Blocks with $\delta(p)=1$ are $\C$ with the operator $0$. For $\delta(p)=\infty$ the blocks $A_p=\beta_pB_p'$ are chosen
in the order $\prec$, with $B_p'$ built under (S), (Q) and $(\mathrm S_{u_p})$, and the notation of
Theorem~\ref{thm:distributive} ($m^{(i)}_n$, $C^{(i)}_s$, $\bar C^{(i)}_s$, $\psi_{i,n}$, $W_{i,(s)}$). For an infinite
block $i$ let $\zeta^{(i)}_s$ be a nonincreasing positive sequence with
\[
\zeta^{(i)}_s\le2^{-s}(s+2)^{-s-3}\min\Bigl\{\|A_i^s\|,\ \Bigl(\bar C^{(i)}_{s+|\Xi|+2}\bigl(1+\max\{\|\psi_{i,n}\|:n\ge2,\
m^{(i)}_n\le s+2\}\bigr)\Bigr)^{-1}\Bigr\},
\]
and put $e(i,p)=1$ if $\pi(i)<\pi(p)$ and $e(i,p)=\pi(i)$ if $\pi(i)>\pi(p)$. We require \eqref{eq:wf1} for every infinite block $p$ and every
$e\ge1$, and \eqref{eq:wf2} for every block $p$ and every $q\in G_p$:
\begin{align}
\|A_p^e\|&\le\min\bigl(4^{-\pi(p)e},\ \min\{\zeta^{(i)}_{K\pi(p)^2e}:i\prec p,\ \delta(i)=\infty,\ e\ge e(i,p)\}\bigr),\label{eq:wf1}\\
\|c_{qp}\|&\le4^{-\pi(p)}2^{-\pi(q)}\min\bigl(1,\ \min\{\zeta^{(i)}_{K\pi(p)}:i\prec p,\ \delta(i)=\infty,\ \pi(i)<\pi(p)\}\bigr),\label{eq:wf2}
\end{align}
where the couplings $c_{qp}:\HH_p\to\HH_q$, $q\in G_p$, are of the four types of Theorem~\ref{thm:distributive},
multiplied by positive scalars in the second and fourth type and with rescaled vectors in the first and third, all
nonzero, each chosen after $A_p$ so that \eqref{eq:wf2} holds; we write $w_{qp}>0$ for the scalars of the second and fourth type. For each $e$ the inner
minimum in \eqref{eq:wf1} is over a finite set, so the bound is positive and Lemma~\ref{lem:decay} applies. Let
$T=\bigoplus_pA_p+\sum_p\sum_{q\in G_p}c_{qp}$. Every $\HH_S$, $S\in\cO(P)$, is invariant, every coupling into an infinite
block $q$ has range $\C u_q$ with $u_q\notin\ran A_q$, and $\|T\|\le1+\sum_p4^{-\pi(p)}$.

\begin{lemma}\label{lem:wfqn}
$T$ is quasinilpotent.
\end{lemma}

\begin{proof}
We show that $T_\beta=T|_{\HH_{P_\beta}}$ is quasinilpotent by induction on $\beta$. At a successor,
$T_{\beta+1}=\begin{psmallmatrix}T_\beta&*\\0&A_p\end{psmallmatrix}$, and $A_p$ is quasinilpotent by (Q) and
Lemma~\ref{lem:Abasic}, or $A_p=0$. At a limit $\gamma$, let $X_n=\{p\in P_\gamma:\pi(p)\le n\}$ and $D_n={\downarrow}X_n$,
a down-set contained in some $P_\beta$ with $\beta<\gamma$; so $T|_{\HH_{D_n}}$ is quasinilpotent, while the compression
of $T_\gamma$ to $\HH_{P_\gamma\setminus D_n}$ involves only blocks and couplings of potential $>n$ and has norm at most
$4^{-n}+\sum_{k>n}4^{-k}$. Hence $\sigma(T_\gamma)\subseteq\{|\lambda|\le 2\cdot4^{-n}\}$ for all $n$.
\end{proof}

\begin{lemma}\label{lem:wfpath}
Let $V\subseteq P$ be convex, $T_V$ the compression of $T$ to $\HH_V$, $i\in V$ an infinite block, $x\in\HH_V$, $m\ge2$ and
$s_i=12\pi(i)^2$. Then $(T_V^mx)_i=A_i^mx_i+\sum_{s=1}^m\gamma_s(x)A_i^{m-s}u_i$ with scalars $\gamma_s(x)$ independent
of $m$, and there are constants $c_i$ and $c_{i,s}$, independent of $x$ and $m$, with
$|\gamma_s(x)|\le c_i(s+1)^{s+1}\zeta^{(i)}_s\|x\|$ for $s\ge s_i$ and $|\gamma_s(x)|\le c_{i,s}\|x\|$ for $s<s_i$. For
$m\ge s_i$, the component of $T_V^mx$ in the blocks $q\succ i$ has norm at most $c_i(m+1)^{m+2}\zeta^{(i)}_m\|x\|$.
\end{lemma}

\begin{proof}
Expand $T_V^mx$ into paths $k_0>k_1>\dots>k_L$ in $V$ with $k_{\rho+1}\in G_{k_\rho}$ and exponents $e_\rho\ge0$, with
$\sum e_\rho+L=m$ and $e_\rho=0$ at one-dimensional blocks. By \eqref{eq:wf2} the coupling products of all paths of length
$L$ from $k_0$ sum to at most $4^{-\pi(k_0)}$, so the expansion converges absolutely. Paths descend in $\prec$; a path
ending at $i$ starts at $i$ or at a block $\succ i$, and a path ending at a block $\succ i$ lies in the blocks $\succ i$.
For paths ending at $i$ the last coupling has range $\C u_i$, which gives the displayed form with $s=m-e_L$ and
$\sum_{\rho<L}e_\rho+L=s$. Let $s\ge s_i$. The blocks $k_0,\dots,k_{L-1}$ are distinct, lie above $i$, and have
distinct potentials. If $L\ge s/2$, their maximal potential $\pi^*$ is at least $L$; then $\pi^*<\pi(i)$ would give
$s<2\pi(i)$, so $\pi(i)<\pi^*$, and \eqref{eq:wf2} bounds the coupling out of the block of potential $\pi^*$ by
$\zeta^{(i)}_{K\pi^*}\le \zeta^{(i)}_s$. If $L<s/2$, the exponents add up to $E=s-L>s/2$. At most $\pi(i)-1$ blocks have
potential below $\pi(i)$, and \eqref{eq:wf1} constrains them relative to $i$ only for exponents $\ge\pi(i)$, so the
unconstrained exponents add up to less than $\pi(i)^2$. If $K\pi(k_\rho)^2e_\rho<s$ for every constrained exponent, then
$E<s\sum_{d\ge1}(4d^2)^{-1}+\pi(i)^2=s\pi^2/24+\pi(i)^2$, which with $E>s/2$ gives $s<\pi(i)^2/(1/2-\pi^2/24)<s_i$. So
some factor $\|A_{k_\rho}^{e_\rho}\|$ is at most $\zeta^{(i)}_s$. All other factors have norm at most $1$ apart from the
summable coupling factors, and there are at most $(s+1)^{s+1}$ exponent tuples. For $s<s_i$, $\gamma_s$ is an absolutely
convergent sum of bounded functionals. The last statement follows in the same way with $m$ in place of $s$: the blocks
on paths ending at a block $q\succ i$ are $\succ i$, which is all that \eqref{eq:wf1} and \eqref{eq:wf2} require, and the
exponent at the last block is included; the diagonal terms $A_q^mx_q$, $q\succ i$, have norm at most $\zeta^{(i)}_m\|x_q\|$
because $m\ge s_i\ge e(i,q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wellfounded}]
We show by induction on $\beta\le\Theta$ that $T_\beta$ realizes $P_\beta$.

\emph{Successor.} Let $P_{\beta+1}=P_\beta\cup\{p\}$ and $M\in\Lat T_{\beta+1}$ with $M\not\subseteq\HH_{P_\beta}$. By
induction $M\cap\HH_{P_\beta}=\HH_S$ with $S\in\cO(P_\beta)$; let $U=P_\beta\setminus S$. The space $M'=M\ominus\HH_S$ is
invariant under the compression $T'=\begin{psmallmatrix}T_U&C_U\\0&A_p\end{psmallmatrix}$ of $T$ to $\HH_U\oplus\HH_p$,
where $C_U=\sum_{q\in G_p\cap U}c_{qp}$ is the compression of the column of $p$, and $M'$ meets $\HH_U\oplus0$ only in $0$.

If $\delta(p)=1$, then $M'=\C(g\oplus1)$ with $T_Ug=-x_U$, where $x=\sum_{q\in G_p}c_{qp}(1)$. In the row of an infinite
block $q\in U$, all terms except $A_qg_q$ lie in $\C u_q$, so $g_q=0$. If $q\in G_p\cap U$, then $p$ is the only
one-dimensional block coupling into $q$, by ($\dagger$), so the row of $q$ reads $0=-c_{qp}(1)$, which is impossible. Hence
$G_p\cap U=\emptyset$, so ${\downarrow}^\circ p\subseteq S$; as $\Xi$ is a chain, $U$ contains no one-dimensional block,
so $g=0$ and $M=\HH_{S\cup\{p\}}$.

If $\delta(p)=\infty$, the closure of the projection of $M'$ to $\HH_p$ is $A_p$-invariant and nonzero, so $M'$ is the
graph of a closed operator $\Gamma:D\to\HH_U$ with dense $A_p$-invariant domain and $\Gamma A_pz-T_U\Gamma z=C_Uz$.

\emph{Step 1.} We show $\Gamma_i=0$ for every infinite block $i\in U$, by induction along $\prec$. Assume this for the
infinite blocks of $U$ before $i$, let $z\in D$, and divide $(\Gamma A_p^mz,A_p^mz)=T'^m(\Gamma z,z)$ by $\|A_i^m\|$ along
the subsequence chosen for $B_i'$. By Lemma~\ref{lem:wfpath} for the convex set $V=U\cup\{p\}$ (an up-set of
$P_{\beta+1}$) and $\zeta^{(i)}_m\le2^{-m}(m+2)^{-m-3}\|A_i^m\|$, the components in the blocks $\succ i$, including $p$, tend
to $0$; the infinite components before $i$ vanish; the $i$-component is $A_i^m\Gamma_iz+\sum_s\gamma_sA_i^{m-s}u_i$, of
norm at most $(\|\Gamma_iz\|+\|u_i\|\sum_s|\gamma_s|C^{(i)}_s)\|A_i^m\|$. For a one-dimensional block $k\prec i$ write
$w=(\Gamma z,z)$ and unroll the rows $(T'^mw)_k=\sum_qc_{kq}(T'^{m-1}w)_q$, the sum over the sources $q$ of $k$ in $V$,
along the one-dimensional sources (at most one at each step by ($\dagger$), and at most $|\Xi|$ steps). This writes $(T'^mw)_k$
through the components $(T'^{m-1-r}w)_q$, $r\le|\Xi|$, of infinite sources $q$, among them $p$ if $k\in G_p$. Sources
$q\prec i$ give $0$. The source $i$ gives at most $(C^{(i)}_{1+r}\|\Gamma_iz\|+\|u_i\|\sum_s|\gamma_s|C^{(i)}_{1+r+s})
\|A_i^m\|$, which is finite since $C^{(i)}_{1+r+s}\le\bar C^{(i)}_{s+|\Xi|+2}$. Sources $q\succ i$, including $p$, give
at most $c_i2^{-(m-1-r)}C^{(i)}_{1+r}\|A_i^m\|\|w\|$ by Lemma~\ref{lem:wfpath} at time $m-1-r$ and $\|A_i^{m-1-r}\|\le
C^{(i)}_{1+r}\|A_i^m\|$. The sums converge absolutely, since $\sum_q\|c_{kq}\|\le2^{-\pi(k)}/3$ by \eqref{eq:wf2}. So these
vectors are bounded, and a weak limit point $(y,0)$ lies in the graph, whence $y=0$. Its $i$-component gives
$W_i\Gamma_iz=-\sum_s\gamma_sW_{i,(s)}u_i$. The test vectors give $\gamma\equiv0$ and $\Gamma_iz=0$ as in the proof of
Theorem~\ref{thm:distributive}, where Lemma~\ref{lem:wfpath} and the choice of $\zeta^{(i)}_s$ now provide
$\sum_s|\gamma_s|C^{(i)}_s<\infty$ and $\sum_{s>m^{(i)}_n-2}|\gamma_s|C^{(i)}_s\|\psi_{i,n}\|\to0$ in place of
\eqref{eq:taui}; the finitely many $s<s_i$ do not matter.

\emph{Step 2.} Now $\Gamma$ has range in the finite-dimensional space $\HH_{\Xi\cap U}$, so it is bounded, $D=\HH_p$ and
$\Gamma w=\sum_{k\in\Xi\cap U}\ip w{g_k}e_k$. The row of $k$ reads $A_p^*g_k=w_{kk'}g_{k'}+[k\in G_p]v_{kp}$,
where $k'$ is the one-dimensional source of $k$ in $U$ (the term is absent if there is none), $w_{kk'}>0$ is the scalar of
$c_{kk'}$, and $v_{kp}$ is the vector of $c_{kp}$. Going down $\Xi\cap U$, we obtain $g_k=0$ for all $k$ from $v_{kp}\notin\ran A_p^*$ and the injectivity of $A_p^*$.
Hence $\Gamma=0$, so $M'=0\oplus\HH_p$, which forces $C_U=0$, i.e.\ $G_p\cap U=\emptyset$. Hence ${\downarrow}^\circ p\subseteq S$ and $M=\HH_{S\cup\{p\}}$.

\emph{Limit.} Let $\gamma$ be a limit and $M\in\Lat T_\gamma$. By induction $M\cap\HH_{P_\beta}=\HH_{S_\beta}$ with
$S_\beta\in\cO(P_\beta)$, compatibly in $\beta$; let $S=\bigcup_\beta S_\beta$, $U=P_\gamma\setminus S$,
$M'=M\ominus\HH_S$ and $T'=T_U$, the compression of $T$ to $\HH_U$. Then $M'$ is $T'$-invariant, and
$M'\cap\HH_{P_\beta}=0$ for all $\beta<\gamma$. Suppose some vector of $M'$ is nonzero on an infinite block, and let $i$
be the first such block. Fix $x\in M'$ with $x_i\ne0$ and divide $T'^mx$ by $\|A_i^m\|$ as above. The components $\succ i$
tend to $0$, those on infinite blocks $\prec i$ vanish, and those on one-dimensional blocks $\prec i$ stay bounded, so a
weak limit point lies in $M'\cap\HH_{P_\beta}$ for $\beta$ the successor of the index of $i$, hence is $0$; the test
vectors give $x_i=0$, a contradiction. Thus $M'\subseteq\HH_{\Xi\cap U}$, which lies in some $\HH_{P_\beta}$ with
$\beta<\gamma$, so $M'=0$ and $M=\HH_S$.
\end{proof}

\subsection*{An infinite chain of one-dimensional gaps}
Now let $\Xi=\delta^{-1}(1)=R\sqcup F$ with $R=\{r_0<r_1<\cdots\}$ of type $\omega$ and $F=\{f_1<\dots<f_k\}$ above $R$.
Let $\mathfrak U$ be the set of upper bounds of $R$ and $\min\mathfrak U$ its set of minimal elements, an antichain; every
element of $\mathfrak U$ lies above an element of $\min\mathfrak U$, and an element outside $\mathfrak U$ lies above only
finitely many $r_j$. At most $f_1$ belongs to both $\Xi$ and $\min\mathfrak U$: we are in case (C2) if $f_1\in\min\mathfrak
U$ and in case (C1) otherwise. We change the construction as follows.
\begin{enumerate}[label=(\roman*)]
\item Every infinite block $B_p'$ is also built under $(\mathrm S^*_{v_p})$, with a unit vector $v_p\in K_1\setminus\ran
T_1^*$ of $B_p'$ (Lemma~\ref{lem:W2star}); then $v_p\notin\ran A_p^*$, and $v_p$ is the vector of every coupling of the
third type out of $p$. Every coupling built from $v_p$ carries a positive scalar satisfying \eqref{eq:wf2}.
\item $G_{r_0}\subseteq{\downarrow}^\circ r_0$, $G_{r_j}=\{r_{j-1}\}\cup N'_{r_j}$ for $j\ge1$, and
$G_{f_a}=\{f_{a-1}\}\cup N'_{f_a}$ for $a\ge2$, as before. Let $N'_{f_1}\subseteq{\downarrow}^\circ f_1\setminus
\bigcup_j{\downarrow}r_j$; in case (C1), $G_{f_1}=N'_{f_1}$, which can generate ${\downarrow}^\circ f_1$ because some
infinite $a\in\min\mathfrak U$ lies below $f_1$; in case (C2), $G_{f_1}=N'_{f_1}\cup\{r_j:j\in J_1\}$ with $J_1$ infinite.
An infinite block $p\in\min\mathfrak U$ has $G_p\cap R=\{r_j:j\in J_p\}$ with $J_p$ infinite, and couples into $R$ by the
single map $h\mapsto\ip h{v_p}\sum_{j\in J_p}\varepsilon_{p,j}e_{r_j}$. An infinite block $p\in\mathfrak
U\setminus\min\mathfrak U$ has $G_p\cap R=\emptyset$, and if $F\cap{\downarrow}^\circ p\ne\emptyset$ then $G_p\cap
F\subseteq\{f_{c(p)}\}$, $f_{c(p)}=\max(F\cap{\downarrow}^\circ p)$, with coupling $\lambda_p\ip\cdot{v_p}$; such $G_p$
still generate ${\downarrow}^\circ p$, because $f_{c(p)}$, or an infinite element of $\min\mathfrak U$ below $p$,
dominates $R$.
\item The weights $w_j$ of the couplings $r_{j+1}\to r_j$, the scalars $\varepsilon_{p,j}$, and in case (C2) the
coefficients $\chi_j$ of $\chi=\sum_{j\in J_1}\chi_je_{r_j}$, the coupling of $f_1$ into $R$, are chosen last, all
positive, with the $w_j$ decreasing, subject to \eqref{eq:wf2} and, with $S_R$ the backward weighted shift on $\HH_R$,
\begin{align*}
&\|S_R^m\|\le2^{-m}\min\{\|A_q^m\|:\delta(q)=\infty,\ \pi(q)\le m\},\\
&\|S_R^b\|\le2^{-b}\min\bigl\{\bigl(\bar C^{(q)}_{2b+k+2}\,\mu_{q,b}\bigr)^{-1}:\delta(q)=\infty,\ \pi(q)\le b\bigr\},\\
&w_j\le\chi_j/(j+1)\quad(j\in J_1,\ \text{case (C2)}),
\end{align*}
where $\mu_{q,b}=1+\max\{\|\psi_{q,n}\|,\|\varphi_{q,n}\|:n\ge2,\ m^{(q)}_n\le b+k+3\}$ and $\varphi_{q,n}=\varphi_n^{(1)}$
for $B_q'$. Each is a positive upper bound on the next weight. In the definition of
$\zeta^{(i)}_s$ we use $\bar C^{(i)}_{2s+2k+3}$.
\end{enumerate}
Lemmas~\ref{lem:wfqn} and~\ref{lem:wfpath} remain valid, since (i) and (iii) only add upper bounds and the sets in (ii)
are still generating. Now every block receives
couplings from at most one one-dimensional block, except that in case (C2) the $r_j$, $j\in J_1$, receive couplings from
$r_{j+1}$ and $f_1$.

For an interval $Y$ of the chain $R\cup F$ let $T_Y=P_{\HH_Y}T|_{\HH_Y}$; only invariance of $2\times2$ block forms is
used below. Writing
$T_Y=\begin{psmallmatrix}S_Y&X\\0&N\end{psmallmatrix}$, with $S_Y$ the compression of $S_R$ and $N^k=0$, we get
$\|T_Y^a\|\le(1+k\|X\|)\|S_R^{a-k}\|$ for $a\ge k$.

\begin{lemma}\label{lem:Aprime}
Let $Y$ be an interval of $R\cup F$, $p$ an infinite block, and $0\ne c'\in\HH_Y$. No closed subspace
$G\subseteq\HH_Y\oplus\HH_p$ that meets $\HH_Y\oplus0$ only in $0$ and projects densely to $\HH_p$ is invariant under
$\begin{psmallmatrix}T_Y&c'\otimes v_p^*\\0&A_p\end{psmallmatrix}$.
\end{lemma}

\begin{proof}
Such a $G$ is the graph of a closed $\Gamma$ with dense $A_p$-invariant domain $D$ and
$\Gamma A_p^mz=T_Y^m\Gamma z+\sum_{a<m}\ip{A_p^{m-1-a}z}{v_p}T_Y^ac'$. Divide by $\|A_p^m\|$ along the subsequence of
$B_p'$. By the first condition in (iii) and $\|A_p^{m-k}\|\le C^{(p)}_k\|A_p^m\|$, $\|T_Y^m\|/\|A_p^m\|\to0$; by the
second, $\sum_aC^{(p)}_{a+1}\|T_Y^a\|<\infty$ (finitely many initial terms are finite). So, by dominated convergence,
$(\Lambda z,W_pz)\in G$ with $\Lambda z=\sum_a\ip{W_{p,(a+1)}z}{v_p}T_Y^ac'$, first for $z\in D$ and then for all $z$. Put
$z=\varphi_{p,n}$. By Lemma~\ref{lem:W2star}, $W_pz\to0$, and $\Lambda z\to\beta_p^{-1}c'$: the terms with
$a+1\le m^{(p)}_n-2$ differ from $\beta_p^{-1}\delta_{a0}c'$ by at most $4\cdot2^{-n}\beta_p^{-a-1}\|T_Y^a\|\|c'\|$, whose
sum is at most $4\cdot2^{-n}\|c'\|\sum_aC^{(p)}_{a+1}\|T_Y^a\|$ by Remark~\ref{rem:scaling}; once
$m^{(p)}_n-2\ge k+\pi(p)$, the remaining terms are at most
$C^{(p)}_{a+1}\|\varphi_{p,n}\|\|T_Y^a\|\|c'\|\le2^{-(a-k)}(1+k\|X\|)\|c'\|$ by (iii). Hence $(\beta_p^{-1}c',0)\in G$,
which is impossible.
\end{proof}

\begin{lemma}\label{lem:Rcomp}
Let $i$ be an infinite block, $V$ convex and $x\in\HH_V$ such that every $T_V^jx$ vanishes on the infinite blocks $\prec
i$. Along the subsequence of $B_i'$, the components of $T_V^mx$ in $R$ are $O(\|A_i^m\|)$.
\end{lemma}

\begin{proof}
The $R$-part of $T_V^mx$ is $S_R^mx_R+\sum_{a<m}S_R^a\eta_{m-1-a}$, where $\eta_r$ collects the couplings into $R$ applied
to the components of $T_V^rx$ at the blocks coupling into $R$. We have $\|S_R^mx_R\|\le2^{-m}\|A_i^m\|\|x\|$ by (iii). The
infinite blocks $\prec i$ contribute $0$. The block $i$ contributes at most
$\|S_R^a\|(C^{(i)}_{a+1}\|x_i\|+\|u_i\|\sum_s|\gamma_s|C^{(i)}_{a+1+s})\|A_i^m\|$; since $C^{(i)}_{a+1+s}\le\bar C^{(i)}_{2s+1}$
for $a\le s$ and $\le\bar C^{(i)}_{2a+1}$ for $a>s$, the definition of $\zeta^{(i)}$ and (iii) make the sum over $a$ finite.
Blocks $\succ i$ contribute inputs of norm at most $c\,2^{-(m-1-a)}C^{(i)}_{a+1}\|A_i^m\|\|x\|$ when $m-1-a\ge s_i$, by
Lemma~\ref{lem:wfpath} at time $m-1-a$, which (iii) makes summable against $\|S_R^a\|$; for $m-1-a<s_i$ we use
$\|S_R^a\|\le2^{-a}\|A_i^a\|\le2^{-a}\bar C^{(i)}_{s_i+1}\|A_i^m\|$. In case (C2), $f_1$ contributes, through at most $k$
rows of $F$, inputs of the same kinds with shifts at most $k+1$, for which $C^{(i)}_{a+1+s+k}\le\bar C^{(i)}_{2s+2k+3}$ if
$a\le s+k$ and $\le\bar C^{(i)}_{2a+k+2}$ if $a>s+k$, plus terms from $x_F$ at times below $k$, which (iii) bounds by
$2^{-a}\bar C^{(i)}_{k+1}\|A_i^m\|\|x\|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wellfounded} for $\delta^{-1}(1)$ of type $\omega+k$]
The induction is as before, with Lemma~\ref{lem:Rcomp} bounding the components on $R$ in Step~1 and in the limit step.
The components on $F$ are bounded as before: the shifts are at most $k+1$, $C^{(i)}_{1+r+s}\le\bar C^{(i)}_{2s+2k+3}$, and
a coupling of $p$ into $f_{c(p)}$ enters as a source $\succ i$. We describe the new parts.

\emph{Successor, $p$ infinite.} After Step~1, $\Gamma$ maps into $\HH_{(R\cup F)\cap U}$, so the rows of the infinite blocks
of $U$ only impose relations, and $M'$ is invariant under the compression of $T'$ to $\HH_{(R\cup F)\cap U}\oplus\HH_p$.

\emph{The part of $F$ not below $p$.} Let $f$ be an element of $F\cap U$ with $f\not<p$; it is incomparable to $p$, as $p$
is maximal in $P_{\beta+1}$, so $f\notin G_p$. The sources of $f$ in $U$ are infinite blocks, whose $\Gamma$-components
vanish, and its immediate successor $f^+$ in $F$ (if it exists and lies in $U$). So the row of $f$ reads
$\Gamma_f(A_pw)=w_{ff^+}\Gamma_{f^+}(w)$ when $f^+$ exists in $U$, and $\Gamma_f(A_pw)=0$ otherwise. Going down from the top of $F\cap U$, we find that the $r$-th such element satisfies $\Gamma_f=0$ on $A_p^rD$. Hence all these components vanish on $D''=A_p^kD$,
which is $A_p$-invariant and dense because $A_p$ has dense range. Let $G$ be the closure of $\{(\Gamma w,w):w\in D''\}$. It
is a closed $T'$-invariant subspace of $M'$, it meets $\HH_U\oplus0$ only in $0$, its projection to $\HH_p$ contains $D''$,
and it lies in $\HH_Y\oplus\HH_p$ for the interval $Y=(R\cap U)\cup(F\cap U\cap{\downarrow}^\circ p)$ of $R\cup F$.

\emph{The case $p\in\min\mathfrak U$.} Then $F\cap{\downarrow}^\circ p=\emptyset$, so $Y=R\cap U$ and
$G\subseteq\HH_Y\oplus\HH_p$. The couplings from outside $R$ into $R$ that act on $G$ are those of $p$, which by (ii) form
$c'\otimes v_p^*$ with $c'=P_{R\cap U}\sum_{j\in J_p}\varepsilon_{p,j}e_{r_j}$, and that of $f_1$ in case (C2) (if
$f_1\in U$), which vanishes on $G$ because $\Gamma_{f_1}=0$ on $D''$. So $G$ is invariant under
$\begin{psmallmatrix}S_Y&c'\otimes v_p^*\\0&A_p\end{psmallmatrix}$. If $R\cap U\ne\emptyset$, then $R\cap U$ is a final
segment of $R$, so $c'\ne0$ as $J_p$ is infinite and the $\varepsilon_{p,j}$ are positive, and Lemma~\ref{lem:Aprime} gives
a contradiction. So $R\cap U=\emptyset$, $\Gamma$ has finite rank, and Step~2 of the finite case applies.

\emph{The case $p\in\mathfrak U\setminus\min\mathfrak U$.} Here $Y=(R\cup\{f_1,\dots,f_{c(p)}\})\cap U$ if
$F\cap{\downarrow}^\circ p\ne\emptyset$, and $Y=R\cap U$ otherwise. By (ii), $G_p\cap R=\emptyset$; when
$F\cap{\downarrow}^\circ p\ne\emptyset$ we have $G_p\cap F\subseteq\{f_{c(p)}\}$, so the only coupling of $p$ into $Y$ is
$\lambda_p\ip\cdot{v_p}e_{f_{c(p)}}$, present if $f_{c(p)}\in G_p\cap U$, whereas when $F\cap{\downarrow}^\circ p=\emptyset$
we have $G_p\cap F=\emptyset$ and the upper-right block below is $0$. Hence $G\subseteq\HH_Y\oplus\HH_p$ is invariant under
$\begin{psmallmatrix}T_Y&[f_{c(p)}\in G_p\cap U]\lambda_pe_{f_{c(p)}}\otimes v_p^*\\0&A_p\end{psmallmatrix}$. If
$F\cap{\downarrow}^\circ p\ne\emptyset$ and $f_{c(p)}\in G_p\cap U$, Lemma~\ref{lem:Aprime} with $c'=\lambda_pe_{f_{c(p)}}$
gives a contradiction. Otherwise (in particular when $F\cap{\downarrow}^\circ p=\emptyset$), $\Gamma A_p=T_Y\Gamma$ on
$D''$, so $\Gamma A_p^mz=T_Y^m\Gamma z$. Dividing $(\Gamma A_p^mz,A_p^mz)$ by $\|A_p^m\|$ along the subsequence of $B_p'$
and using $\|T_Y^m\|/\|A_p^m\|\to0$ (first step of the proof of Lemma~\ref{lem:Aprime}) gives $(0,W_pz)\in G$ for
$z\in D''$. As $W_p$ has dense range, $W_pD''$ is dense, so $0\oplus\HH_p\subseteq M'$. Then $T'(0,h)=(C_Uh,A_ph)\in M'$
forces $C_U=0$, i.e.\ $G_p\cap U=\emptyset$, so ${\downarrow}^\circ p\subseteq S$ and $M=\HH_{S\cup\{p\}}$.

\emph{The case $p\notin\mathfrak U$.} Then $F\cap{\downarrow}^\circ p=\emptyset$, $Y=R\cap U$, and $G_p\cap R$ is finite. By
(i), the couplings of $p$ into $R$ all use the vector $v_p$, so together they form the single map $c'\otimes v_p^*$ with
$c'=P_{R\cap U}\sum_{r_j\in G_p}\lambda_je_{r_j}$, where $\lambda_j>0$ is the scalar of $c_{r_jp}$. As in the case
$p\in\min\mathfrak U$, $G\subseteq\HH_Y\oplus\HH_p$ is invariant under
$\begin{psmallmatrix}S_Y&c'\otimes v_p^*\\0&A_p\end{psmallmatrix}$, and Lemma~\ref{lem:Aprime} shows $c'=0$, i.e.\
$G_p\cap R\cap U=\emptyset$. Then $\Gamma A_p=S_Y\Gamma$ on $D''$, and we conclude as in the previous case.

\emph{Successor, $p$ one-dimensional.} If $p\ne f_1$, or $p=f_1$ in case (C1), every $q\in G_p$ has $p$ as its only
one-dimensional source in $P_{\beta+1}$, and the argument for finite $\delta^{-1}(1)$ applies. Let $p=f_1$ in case (C2), so
$M'=\C(g\oplus1)$ with $T_Ug=-x_U$, where $x=\chi+\sum_{q\in N'_{f_1}}c_{qf_1}(1)$. The rows of the infinite blocks of $U$
give $g=0$ on them, and, as before, $N'_{f_1}\cap U=\emptyset$. If $R\cap U\ne\emptyset$, the row of $r_j\in U$ reads
$w_jg_{r_{j+1}}=-\chi_j$ if $j\in J_1$ and $w_jg_{r_{j+1}}=0$ otherwise. By (iii), $|g_{r_{j+1}}|\ge j+1$ for the infinitely
many $j\in J_1$ with $r_j\in U$, so $g\notin\ell^2$. Hence $R\cap U=\emptyset$; then $U$ contains no one-dimensional block,
$g=0$, and $M=\HH_{S\cup\{f_1\}}$.

\emph{Limit.} After the infinite components are removed, $M'\subseteq\HH_{(R\cup F)\cap U}$ is $T'$-invariant, hence
invariant under $T_{(R\cup F)\cap U}$.
\begin{itemize}
\item If $R\cap U$ is finite, then $(R\cup F)\cap U$ is finite and $M'$ is finite-dimensional, so it lies in some
$\HH_{P_\beta}$ with $\beta<\gamma$, and $M'=0$.
\item If $R\cap U$ is infinite and $F\cap P_\gamma=\emptyset$ (i.e.\ $k=0$ or $f_1\notin P_\gamma$), then
$M'\subseteq\HH_{R\cap U}$.
\item In case (C1) with $R\cap U$ infinite and $f_1\in P_\gamma$, we have $f_1\in U$ and $G_{f_1}\cap U\ne\emptyset$, since
otherwise $R\subseteq{\downarrow}^\circ f_1\subseteq S$. The rows of the infinite blocks in $G_{f_1}\cap U$, whose only
one-dimensional source is $f_1$, give $x_{f_1}=0$ for $x\in M'$, and then the rows of $F$, going up, give $x_F=0$. So again
$M'\subseteq\HH_{R\cap U}$.
\end{itemize}
In the last two cases $R\cap U$ is an infinite final segment of $R$ and $M'$ is invariant under the weighted backward shift
$S_{R\cap U}$, so by Donoghue's theorem a nonzero $M'$ contains $e_{\min(R\cap U)}$, which lies in some $\HH_{P_\beta}$
with $\beta<\gamma$; hence $M'=0$. In the remaining case, namely case (C2) with $R\cap U$ infinite and $f_1\in P_\gamma$ (so
$R\subseteq P_\gamma$ and $f_1\in U$), the same argument gives $M'\cap\HH_{R\cap U}=0$. So $M'$ is the graph of a linear map
on its projection to the finite-dimensional space $\HH_{F\cap U}$, and is finite-dimensional. As $T'$ is quasinilpotent, a
nonzero $M'$ contains a vector $x\ne0$ with $T'x=0$. The rows of $F$ give $x_{f_{a+1}}=0$ for all $a\ge1$ with $f_{a+1}\in
U$, so $x_F=x_{f_1}e_{f_1}$, and the rows of $R$ give $S_{R\cap U}x_R=-x_{f_1}P_{R\cap U}\chi$. By (iii),
$\sum_j|\chi_j/w_j|^2=\infty$ over $j\in J_1$ with $r_j\in U$, so $P_{R\cap U}\chi\notin\ran S_{R\cap U}$, and
$x_{f_1}=0$. Then $x\in M'\cap\HH_{R\cap U}=0$, contradicting $x\ne0$. So $M'=0$ in all cases.
\end{proof}
\subsection{Arbitrary chains of one-dimensional gaps}\label{ss:runblock}

The order type condition in Theorem~\ref{thm:wellfounded} enters only through the operator on the one-dimensional
blocks: for $\delta^{-1}(1)$ of type $\omega+k$ we used Donoghue's weighted shift. A unicellular operator with prescribed
well-ordered lattice and fast decay of powers removes the condition. Lemma~\ref{lem:runblock} below is the well-ordered case of a claim of Z.~He,
that every maximal nest on a separable Hilbert space is $\Lat T$ for a compact quasinilpotent $T$, made in a preprint
\cite{He26} that Zenodo removed on 18 December 2026. That preprint has not been refereed and is no longer available, so
we give a proof, following its construction: the Green operator of a canonical system whose Hamiltonian has rank one and whose
singular intervals are the prescribed gaps. The proof uses \cite[Definition~1, Definition~2, Proposition~1, Theorem~3, Examples~1(3), Corollary~2 and \S5.1(3)]{AB25}
and the Krein--de~Branges formula; the proof of \cite[Theorem~3]{AB25} is sketched there by reference to \cite{Rom14}. We do
not use \cite[Corollary~4]{AB25}, which is stated on $L^2((0,\ell);\mathbf H)$ and holds only on the space
$\mathcal H_{\mathbf H}$ below when $\mathbf H$ has singular intervals.

\begin{theorem}\label{thm:wfiff}
Let $P$ be a countable well-founded poset and $\delta:P\to\{1,\infty\}$. A quasinilpotent operator on $\ell^2$ realizing
$P$ with $\dim\HH_p=\delta(p)$ exists if and only if $\delta^{-1}(1)$ is a chain and either $P$ is infinite or
$\delta^{-1}(\infty)\ne\emptyset$. The same holds when every nonempty subset of $P$ has a maximal element.
\end{theorem}

\begin{lemma}\label{lem:runblock}
Let $\alpha\ge1$ be a countable ordinal and $(\kappa_\gamma)_{\gamma<\alpha}$, $(\rho_n)_{n\ge1}$ positive. There are
$0<m_\gamma\le\kappa_\gamma$ and a compact quasinilpotent operator $\mathfrak W$ on $\ell^2(\alpha)$ with basis $(e_\gamma)$ such that
\begin{enumerate}[label=(W\arabic*)]
\item $\mathfrak W e_\gamma=\sum_{\gamma'<\gamma}\mathfrak W_{\gamma'\gamma}e_{\gamma'}$ with $\mathfrak W_{\gamma'\gamma}=\sqrt{m_{\gamma'}m_\gamma}\,
\sin(\theta_\gamma-\theta_{\gamma'})$ and $0<\theta_\gamma-\theta_{\gamma'}<1/4$;
\item $\Lat \mathfrak W=\{\HH_{<\beta}:\beta\le\alpha\}$, where $\HH_{<\beta}$ is the closed span of $\{e_\gamma:\gamma<\beta\}$; hence
the compression of $\mathfrak W$ to $\HH_{<\beta'}\ominus\HH_{<\beta}$ has as its lattice the subspaces $\HH_{<\beta''}\ominus
\HH_{<\beta}$, $\beta\le\beta''\le\beta'$;
\item $\|\mathfrak W_Y^n\|\le\|\mathfrak W^n\|\le\rho_n$ for every $n\ge1$ and every compression $\mathfrak W_Y$ of $\mathfrak W$ to such an interval.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c(\beta)=\sum_{\gamma<\beta}m_\gamma$, $L=c(\alpha)$, and $I_\gamma=(c(\gamma),c(\gamma)+m_\gamma)$; the set
$\Sigma=c([0,\alpha])$ is countable and closed, and the $I_\gamma$ are the components of $(0,L)\setminus\Sigma$. On $(0,L+1)$ let
$\mathbf H(t)=e_{\theta(t)}e_{\theta(t)}^T$, $e_\theta=(\cos\theta,\sin\theta)^T$, where $\theta(t)=h(t)/(4(L+1))$, with
$h(t)$ the midpoint of $I_\gamma$ for $t\in I_\gamma$ and $h(t)=t$ otherwise. In the sense of \cite[Definition~2]{AB25}, the singular intervals of $\mathbf H$ are exactly the $I_\gamma$: gaps carry distinct
directions, $\Sigma$ has empty interior, and $\theta$ increases strictly on $(L,L+1)$. The directions lie in $(0,1/4)$, so
there is no initial singular interval of direction $\pi/2$, and there is no terminal singular interval. Let
$\mathcal H_{\mathbf H}$ be the space of $f\in L^2((0,L+1);\mathbf H)$ with $\mathbf Hf$ constant a.e.\ on each singular
interval, $\mathcal V f(t)=-\Omega\int_0^t\mathbf H(r)f(r)\,dr$ with $\Omega=\begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix}$, and
$\mathcal D$ the generalized differentiation operator of \cite{AB25} on $\mathcal H_{\mathbf H}$. The pair $(\mathcal D,\mathcal V)$ is admissible. Indeed, $\mathcal D$ is densely defined and closed and has a
self-adjoint restriction by \cite[Theorem~3]{AB25}, and $\ker\mathcal D=\C(1,0)^T$ because $\mathcal Df=0$ forces $f$ to be
constant with $\ip{f(0)}{(0,1)^T}=0$. Moreover, the self-adjoint restrictions have compact resolvent since
$(A-i)^{-1}-\mathcal V(I-i\mathcal V)^{-1}$ has rank at most one, and $\mathcal V$ is compact and quasinilpotent with
$\mathcal D\mathcal V=I$ by \cite[Proposition~1]{AB25}. For canonical systems
the shift parameter is $0$, by \cite[Examples~1, item~3)]{AB25}, and the exponential type is
$\int\sqrt{\det\mathbf H}=0$ by the Krein--de~Branges formula. So $\mathcal V$ is unicellular on $\mathcal H_{\mathbf H}$, by
\cite[Corollary~2 and \S5.1, item~3)]{AB25}.

In the coordinate $u=e_\theta^Tf$, $\mathcal H_{\mathbf H}$ is identified isometrically with the space $\KK$ of
$u\in L^2(0,L+1)$ that are constant on each $I_\gamma$, and $(\mathcal Vu)(t)=-\int_0^t\sin(\theta(t)-\theta(r))u(r)\,dr$. For
$s\in \Sigma'=\Sigma\cup[L,L+1]$ let $\KK_s$ be the functions in $\KK$ vanishing on $(s,L+1)$. Their orthogonal complements are
$\mathcal V$-invariant, so each $\KK_s$ is $\mathcal V^*$-invariant. The $\KK_s$ form a maximal nest in $\KK$: if a closed subspace $N$ is
comparable with every $\KK_s$, let $a$ be the supremum of the $s$ with $\KK_s\subseteq N$ and $b$ the infimum of those
with $N\subseteq\KK_s$; by strong continuity $\KK_a\subseteq N\subseteq\KK_b$, and if $a<b$ then $(a,b)$ is some $I_\gamma$
and $\KK_b\ominus\KK_a$ is spanned by its indicator. As $\Lat \mathcal V^*$ is a chain containing this maximal nest,
$\Lat \mathcal V^*=\{\KK_s:s\in\Sigma'\}$. Let $\mathfrak W=-\mathcal V^*|_{\KK_L}$; then $\Lat \mathfrak W=\{\KK_s:s\in\Sigma\}$. The vectors
$\varphi_\gamma=m_\gamma^{-1/2}1_{I_\gamma}$ form an orthonormal basis of $\KK_L$, with $\KK_{c(\beta)}$ the closed span of
$\{\varphi_\gamma:\gamma<\beta\}$, and a direct computation gives $\ip{\mathfrak W\varphi_\gamma}{\varphi_{\gamma'}}=
\sqrt{m_{\gamma'}m_\gamma}\sin(\theta_\gamma-\theta_{\gamma'})$ for $\gamma'<\gamma$ and $0$ otherwise, where
$\theta_\gamma$ is the constant value of $\theta$ on $I_\gamma$. With $e_\gamma\leftrightarrow\varphi_\gamma$ this gives
(W1) and (W2); $\mathfrak W$ is compact, and $\|\mathfrak W^n\|\le\|\mathcal V^n\|$.

For (W3), let $\sigma_k$ be the $k$-th elementary symmetric function of the masses. Expanding over chains and using
$|\mathfrak W_{ab}|\le\sqrt{m_am_b}$ gives
\[
|(\mathfrak W^n)_{\gamma'\gamma}|\le\sqrt{m_{\gamma'}m_\gamma}\;\sigma_{n-1}(m),\qquad\text{so}\qquad\|\mathfrak W^n\|\le L\,\sigma_{n-1}(m).
\]
Enumerate $\alpha$ as $\gamma_1,\gamma_2,\dots$ and write $\mu_j=m_{\gamma_j}$. If $\mu_{j+1}\le\mu_j/2$ for all $j$, then
$\sigma_k(m)\le2^k\mu_1\cdots\mu_k$. Choose
\[
\mu_1\le\min\bigl(\kappa_{\gamma_1},\tfrac{\rho_1}2,\tfrac{\sqrt{\rho_2}}2\bigr),\qquad
\mu_j\le\min\Bigl(\kappa_{\gamma_j},\ \frac{\mu_{j-1}}2,\ \frac{\rho_{j+1}}{2^{j+1}\mu_1^2\mu_2\cdots\mu_{j-1}}\Bigr)\quad(j\ge2).
\]
Then $L\le2\mu_1$, $\|\mathfrak W\|\le\rho_1$, and $\|\mathfrak W^n\|\le2^n\mu_1^2\mu_2\cdots\mu_{n-1}\le\rho_n$ for $n\ge2$. Compressions to
intervals are multiplicative, so $\|\mathfrak W_Y^n\|\le\|\mathfrak W^n\|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wfiff}]
Necessity follows from the argument at the beginning of Section~\ref{sec:countable}, and for
finite $\delta^{-1}(1)$ sufficiency is Theorem~\ref{thm:wellfounded}. Let $\Xi=\delta^{-1}(1)=\{\xi_\gamma:\gamma<\alpha\}$ be infinite. We modify the
construction of Section~\ref{sec:wellfounded} as follows. Every infinite block is built under $(\mathrm S_{u_p})$ and
$(\mathrm S^*_{v_p})$ as in (i) above. The couplings between one-dimensional blocks are the entries of the operator $\mathfrak W$ of
Lemma~\ref{lem:runblock}: $c_{\xi_{\gamma'}\xi_\gamma}=\mathfrak W_{\gamma'\gamma}$. A one-dimensional block $q=\xi_\gamma$ couples into
infinite blocks only inside $N_q={\downarrow}^\circ q\setminus\bigcup_{\gamma'<\gamma}{\downarrow}\xi_{\gamma'}$; these sets
are pairwise disjoint, so every infinite block receives couplings from at most one one-dimensional block. An infinite block
$p$ with $I_p=\Xi\cap{\downarrow}^\circ p$ couples into $\Xi$ either not at all, if every element of $I_p$ lies below an
element of ${\downarrow}^\circ p\setminus\Xi$, or by a single map $h\mapsto\ip h{v_p}c_p$ with $c_p=\sum_{\gamma\in
J_p}\varepsilon_{p,\gamma}e_{\xi_\gamma}$, $\varepsilon_{p,\gamma}>0$, $J_p$ cofinal in $I_p$. The masses and the
$\varepsilon_{p,\gamma}$ are chosen last: by Lemma~\ref{lem:runblock} with
$\kappa_\gamma=(8^{-\pi(\xi_\gamma)}w_{\xi_\gamma})^2$, where $w_q=\min(1,\min\{\zeta^{(i)}_{K\pi(q)}:i\prec q,\ \delta(i)=\infty,\
\pi(i)<\pi(q)\})$, the entries of $\mathfrak W$ satisfy \eqref{eq:wf2}; and by (W3), $\mathfrak W$ satisfies the two decay conditions in (iii)
above with $k=0$. In the definition of $\zeta^{(i)}_s$ we use $\bar C^{(i)}_{2s+2}$. Lemmas~\ref{lem:wfqn} and~\ref{lem:wfpath}
hold as before, and Lemmas~\ref{lem:Aprime} and~\ref{lem:Rcomp} hold with $\mathfrak W$ and its compressions in place of $T_Y$ and
$S_R$, with the same proofs; there is no set $F$.

The induction is that of Section~\ref{sec:wellfounded}, with Lemma~\ref{lem:Rcomp} bounding the components on $\Xi$. Let
$p$ be added at a successor step.

If $\delta(p)=\infty$, then after Step~1 the graph $M'$ lies in $\HH_{\Xi\cap U}\oplus\HH_p$ and is invariant under the
compression $\begin{psmallmatrix}\mathfrak W_{\Xi\cap U}&P_Uc_p\otimes v_p^*\\0&A_p\end{psmallmatrix}$. If $P_Uc_p\ne0$,
Lemma~\ref{lem:Aprime} gives a contradiction. Otherwise $\Gamma A_p=\mathfrak W_{\Xi\cap U}\Gamma$, and dividing by $\|A_p^m\|$ gives
$(0,W_pz)\in M'$ for $z\in D$, so $0\oplus\HH_p\subseteq M'$. Hence $C_U=0$, which gives $G_p\subseteq S$, therefore ${\downarrow}^\circ p\subseteq S$,
and thus $M=\HH_{S\cup\{p\}}$.

If $p=\xi_\eta$, then $M'=\C(g\oplus1)$ with $T_Ug=-x_U$. As before $g$ vanishes on the infinite blocks of $U$, and
$N_p\cap G_p\cap U=\emptyset$. On $\Xi$ the equation reads $\mathfrak W_{\Xi\cap U}g_\Xi=-P_U\mathfrak W e_\eta$. Let $Y=(\Xi\cap U\cap\{\xi_\gamma:
\gamma<\eta\})\cup\{\xi_\eta\}$, an interval of $\Xi$, and $y=g_\Xi+e_{\xi_\eta}$; then $\mathfrak W_Yy=0$, so $\C y$ is invariant
under $\mathfrak W_Y$ and by (W2) equals $\C e_{\min Y}$. As the coefficient of $e_{\xi_\eta}$ is $1$, $\min Y=\xi_\eta$, i.e.\ no
one-dimensional block of $U$ lies below $p$. Hence ${\downarrow}^\circ p\subseteq S$, so $U$ contains no one-dimensional block; therefore $g=0$ and
$M=\HH_{S\cup\{p\}}$.

At a limit, after the infinite components are removed, $M'\subseteq\HH_{\Xi\cap U}$ is invariant under
$\mathfrak W_{\Xi\cap U}$; by (W2) a nonzero $M'$ contains $e_{\min(\Xi\cap U)}$, which lies in some $\HH_{P_\beta}$ with
$\beta<\gamma$. So $M'=0$.
\end{proof}
\section{Limits of the methods}\label{sec:limits}

Propositions~\ref{prop:split} and~\ref{prop:certificate} are proved; the rest of this section is heuristic.

\subsection{Commuting couplings split}

\begin{proposition}\label{prop:split}
Let $B$ be an injective operator on a space $\HH\ne0$ and $0\ne c\ne1$. Then $\Gamma=((c-1)B)^{-1}$, defined on
$\ran B$, is closed, $cB\ran B\subseteq\ran B$, and $\Gamma(cBy)-B\Gamma y=y$ for $y\in\ran B$. Hence the graph of $\Gamma$
is a closed invariant subspace of $\begin{psmallmatrix}B&I\\0&cB\end{psmallmatrix}$ different from $0$, $\HH\oplus0$ and
$\HH\oplus\HH$.
\end{proposition}

\begin{proof}
$\Gamma$ is the inverse of an injective bounded operator, hence closed. For $y\in\ran B$,
$\Gamma(cBy)=\frac c{c-1}y$ and $B\Gamma y=\frac1{c-1}y$. Hence $\begin{psmallmatrix}B&I\\0&cB\end{psmallmatrix}(\Gamma y,y)=(B\Gamma y+y,cBy)=(\Gamma(cBy),cBy)$ lies in the graph. The graph
contains no nonzero vector of $\HH\oplus0$, and it is nonzero.
\end{proof}

So $\cJ_2(A)$ has a chain lattice (Theorem~\ref{thm:chains}) while $\begin{psmallmatrix}A&I\\0&2A\end{psmallmatrix}$ does
not. More generally, for couplings commuting with the diagonal one can often write down closed solutions of the Sylvester
equation, as $\Gamma=X(g(B)-f(B))^{-1}$ for $\begin{psmallmatrix}f(B)&X\\0&g(B)\end{psmallmatrix}$ with $X$ commuting with $B$.
Within a commuting family, comparable gaps therefore need equal diagonal operators, and connected posets
force all of them to be equal. This is why commuting constructions only give chains and, by spectral separation, products of chains.

\subsection{Normalized polynomial sequences produce bounded intertwiners}

Our proofs exclude a graph by applying a normalized sequence of polynomials in $T$ to it. The following proposition shows that
any such sequence of polynomials produces a bounded intertwiner between the diagonal blocks.

\begin{proposition}\label{prop:certificate}
Let $T=\begin{psmallmatrix}B_1&X\\0&B_2\end{psmallmatrix}$ and write $q(T)=\begin{psmallmatrix}q(B_1)&\Delta_q\\0&q(B_2)\end{psmallmatrix}$
for polynomials $q$. If $q_k(B_1)\to0$ and $q_k(B_2)\to0$ strongly and $\Delta_{q_k}\to W$ in the WOT, then $B_1W=WB_2$.
\end{proposition}

\begin{proof}
Comparing the $(1,2)$ entries of $Tq(T)=q(T)T$ gives $B_1\Delta_q+Xq(B_2)=q(B_1)X+\Delta_qB_2$. Apply this to $q_k$ and pass
to the limit.
\end{proof}

For a poset with incomparable elements $b,c$ above a common element $a$, all gaps infinite-dimensional, an argument of
this type needs nonzero bounded intertwiners from the operator on the gap of $a$ to those on the gaps of $b$ and $c$,
while the operators on the gaps of $b$ and $c$ must admit no nonzero closed, densely defined
operator $\Gamma$ with invariant domain intertwining them (that is, no extra invariant graph). Unitary copies of one operator fail
(the unitary intertwines), and rescaling as in Proposition~\ref{prop:disjoint} separates $b$ from $c$ but then one of the
couplings to $a$ is dominated. The constructions of Section~\ref{sec:hetero} are not of this type: there the normalized
powers of the dominant gap converge to an injective operator $W$, not to $0$, and the extra graphs are excluded with test
vectors instead of intertwiners.

\subsection{The configuration \texorpdfstring{$\infty\lessdot1\lessdot\infty$}{infinity-1-infinity}}\label{ss:cpath}
Consider $T=\begin{psmallmatrix}A&x&0\\0&0&v^*\\0&0&A\end{psmallmatrix}$ on $\HH\oplus\C\oplus\HH$, with $x\notin\ran A$ and
$v\notin\ran A^*$. The three-element chains in the compressions to $\HH\oplus\C$ and to $\C\oplus\HH$ hold by
Remark~\ref{rem:mixed2}. Whether $\Lat T$ is the four-element chain with gaps $(\infty,1,\infty)$ comes down to excluding
closed graphs $\{(\widetilde\Gamma w,w):w\in D(\widetilde\Gamma)\}$ of operators $\widetilde\Gamma$ from a dense subspace of
$\C\oplus\HH$ into the first summand. With $T_2=\begin{psmallmatrix}0&v^*\\0&A\end{psmallmatrix}$ on $\C\oplus\HH$, so that
$T_2^m(s,z)=(\ip{A^{m-1}z}v,A^mz)$ for $m\ge1$, invariance and iteration give, for $w=(s,z)\in D(\widetilde\Gamma)$,
\[
\widetilde\Gamma(T_2^mw)=A^m\widetilde\Gamma w+sA^{m-1}x+R_mz,\qquad R_m=\sum_{a+b=m-2}A^ax\otimes A^{*b}v .
\]
Unlike in Proposition~\ref{prop:jordan}, the dominant term $R_m$ is a convolution of powers, and $\|A^a\|\,\|A^b\|$ can be
much larger than $\|A^{a+b}\|$. In the construction of \cite{A5}, our analysis of one level indicates that the dominant part of $R_m$ lies in
the middle slots of each block, where the multipliers satisfy $|u_j|\le\tau$, while the terms seen by vectors embedded
from lower levels, which live in the end slots, are smaller by a positive power of $\tau$, so that
$\ip{R_m\xi}{\zeta}/\|R_m\|\to0$ for fixed $\xi,\zeta$: the mass of $R_m$ escapes to middle slots of ever higher levels,
and no weak limit rules out the graphs. The same phenomenon appears for two incomparable elements above a common
infinite-dimensional gap. A different tower, in which the middle slots do not carry the dominant part of these
convolutions, would be needed.
Small middle multipliers, however, are exactly what the splitting step of \cite{A5} uses. With different operators on the
two infinite gaps the obstruction disappears: Theorem~\ref{thm:distributive} realizes the chain with gaps
$(\infty,1,\infty)$ with operators whose powers decay at different rates, so that the convolution is dominated by its terms
with small powers of the faster-decaying operator, and the test vectors of Section~\ref{sec:hetero} identify its
coefficients. Whether $\Lat T$ is a chain for the operator $T$ above, with the same operator $A$ on both infinite gaps,
remains open.

\subsection{Infinite chains}\label{ss:infinite}
A natural candidate for the chain $\omega+1$ with infinite-dimensional gaps is $A\otimes I+I\otimes N$ with $N$ a
Donoghue weighted shift. (With $N$ the backward shift this fails at once, since $N$ has eigenvectors $k_\lambda$ and
$\HH\otimes\C k_\lambda$ is invariant.) Iterating the graph equation as in \eqref{eq:iterate} gives terms
$\binom m{s+1}W'_sA^{m-1-s}z_{2+s}$ for all $s\ge0$, where $W'_s$ collects the weights of $N$. Relative to the $s=0$ term,
the $s$-th term carries a factor of order $m^s$, so for fixed weights the dominant index $s(m)$ tends to infinity and the
dominant vector is built from tail coordinates $z_{2+s(m)}$, which tend weakly to zero for fixed $z$. The argument of
Proposition~\ref{prop:jordan}, which isolates the top coordinate, does not extend. Theorem~\ref{thm:countable} instead attains $\omega+1$ with infinite-dimensional gaps by a quasinilpotent operator built
from heterogeneous blocks rather than a tensor product.
\section{Open problems}\label{sec:open}

Question~\ref{q:gaps} asks whether the constraints of Theorem~\ref{thm:nec} suffice for quasinilpotent realizations, with
its smallest open cases listed there. We collect further questions.

\begin{question}
Is the admissible assignment on the $14$-element twisted doubling $H_2$ of Example~\ref{ex:H2} realized by a quasinilpotent
operator? Which admissible assignments on finite
lattices are not obtained by iterating doublings and twisted doublings?
\end{question}

\begin{question}
Which countable posets $P$ that are neither well-founded nor dually well-founded, for instance $\mathbb Z$ or
$\mathbb Q$, admit quasinilpotent realizations of $\cO(P)$, with all gaps infinite-dimensional or with prescribed gap
dimensions?
\end{question}

\begin{question}
Which gap dimensions occur for operators that are not quasinilpotent? For distributive lattices, incomparable elements
with one-dimensional gaps have different eigenvalues (Corollary~\ref{cor:nec}(e)), and spectral conditions enter as well:
if $\lambda\notin\sigma(B)$, then $\begin{psmallmatrix}B&x\\0&\lambda\end{psmallmatrix}$ has the eigenvector
$((\lambda-B)^{-1}x,1)$, so its lattice is never a three-element chain.
\end{question}

\begin{question}
Is $\Lat(A\otimes I+I\otimes N)=\{\HH\otimes V:V\in\Lat N\}$ for a Donoghue shift $N$?
\end{question}

\begin{question}\label{q:persistent}
Which transitive operators $B$ on $\ell^2$ have persistent powers, or at least satisfy $\Lat\cJ_2(B)=\{0,\HH\oplus0,\HH\oplus
\HH\}$? Does every transitive operator on $\ell^2$ satisfy this?
\end{question}

\begin{question}
Do the constructions of this paper have analogues on Banach spaces, for instance for Read's operators on $\ell^1$
\cite{Rea85}, where Lemma~\ref{lem:hotel} and the Hilbert-space adjoint arguments are not available?
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}